\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[left=1in,right=1in,top=.94in,bottom=.94in]{geometry}
\usepackage{needspace,placeins,booktabs,enumitem}
\usepackage{algorithm,algpseudocode}
\usepackage[dvipsnames]{xcolor}
\usepackage{tcolorbox}
\usepackage[square,numbers]{natbib}
\IfFileExists{alphaurlnat.bst}{\bibliographystyle{alphaurlnat}}{\bibliographystyle{../alphaurlnat}}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\hypersetup{pdftitle={Computing Fair and Efficient Allocations of Divisible Chores and Mixed Manna},pdfauthor={Nisarg Shah}}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtcolorbox[auto counter,crefname={open question}{open questions},Crefname={Open Question}{Open Questions}]{openquestion}[1][]{
  title={Open Question~\thetcbcounter},
  colback=MidnightBlue!2!white,colframe=MidnightBlue!55!black,
  colbacktitle=MidnightBlue!7!white,coltitle=black,fonttitle=\bfseries,
  boxrule=.45pt,titlerule=.3pt,arc=1.5pt,
  left=9pt,right=9pt,top=5pt,bottom=5pt,toptitle=3pt,bottomtitle=3pt,
  before skip=9pt,after skip=9pt,#1
}
\renewcommand{\ge}{\geqslant}

\renewcommand{\le}{\leqslant}

\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf{1}}
\makeatletter
\let\@date\@empty
\renewcommand{\@maketitle}{\begin{center}\vspace*{.4em}{\LARGE\@title\par}\vspace{.8em}{\large\normalfont\begin{tabular}[t]{c}\@author\end{tabular}\par}\end{center}\vspace{.5em}}
\makeatother
\title{Computing Fair and Efficient Allocations of Divisible Chores and Mixed Manna}
\author{Nisarg Shah\\University of Toronto}
\begin{document}
\maketitle

\begin{abstract}
We compute an envy-free, Pareto optimal allocation in the core of divisible chores with linear costs in strongly polynomial time. We can simultaneously approximate a competitive equilibrium with equal incomes (CEEI) to arbitrary accuracy in earnings while keeping all three guarantees exact. For mixed manna we obtain the same guarantees in polynomial time with the weak core, and the ordinary core whenever the instance is negative, null or admits strictly positive utilities for all agents. In contrast, computing a CEEI is CLS-complete, exactly for both chores and mixed manna, and for chores even approximately when the allowed error in earnings is given in binary. With unequal entitlements, two weaker guarantees are already CLS-complete to achieve for chores. The first asks for weighted envy-freeness and Pareto optimality. The second asks for the weighted core alone. Even with equal entitlements and only two distinct costs, checking core membership is strongly coNP-complete. Maximizing the product of costs on the Pareto frontier is NP-hard even to approximate.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} These results were generated by \mbox{GPT-6.3 Astra}. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}\label{sec:intro}
How difficult is it to divide work fairly and efficiently? We consider $n$ agents with linear utilities over $m$ divisible items. An allocation is \emph{envy-free} (EF) if every agent weakly prefers her own bundle to every other agent's bundle~\citep{Fol67,Var74}. It is \emph{Pareto optimal} (PO) if no reallocation makes some agent better off without making another worse off.

For divisible goods, a \emph{competitive equilibrium with equal incomes} (CEEI) achieves both guarantees~\citep{Var74} and can be computed in strongly polynomial time~\citep{Orl10}. Each agent receives the same budget and buys a preferred bundle at prices that clear the market. For divisible chores, each agent must earn the same amount at minimum cost. A CEEI still exists~\citep{SS75,Mas92} and is EF and PO~\citep{BMSY17}. We show that computing a CEEI for chores is CLS-complete.

What if a group of agents would prefer to divide its share of the work on its own? An allocation is in the \emph{core} from equal division~\citep{Tho11} if no coalition $S$ can redistribute $|S|/n$ of every item among its members so that all are weakly better off and at least one is strictly better off. A singleton can insist on its proportional share, and the grand coalition can insist on PO. At a CEEI for chores, any coalition must earn exactly as much in total on its share of the work as it currently earns. A Pareto improvement for its members would require them to earn strictly less in total. Thus a CEEI also gives the core.

Approximation schemes for chores can make earnings arbitrarily close to equal while maintaining individual optimality at the posted prices~\citep{BCM22,CGMM22,CKMN24,Mur26}. This yields PO and approximate EF. \citet{GMQ22} give a polynomial-time algorithm for exact EF and PO when all costs belong to a common two-element set and ask whether this can be done in general. We ask whether one can simultaneously protect every coalition, even when the earnings are only approximately equal.

\subsection{Our Results}\label{sec:results}

\begin{theorem}[Divisible chores]\label{thm:main}
We can compute an allocation that is EF, PO and in the core in strongly polynomial time. For any $\varepsilon>0$, we can compute an $\varepsilon$-approximate CEEI satisfying all three guarantees exactly using $\operatorname{poly}(n,m,1/\varepsilon)$ arithmetic operations and comparisons.
\end{theorem}

The market clears and each agent minimizes her cost for her actual earnings, which lie between $1-\varepsilon$ and $1+\varepsilon$ times the average. The core guarantee implies PO. We state PO explicitly to facilitate comparison with mixed manna.

For a \emph{mixed manna}, the same item can be a good to one agent and a chore to another. Costs are then just negative utilities, so an agent's cost for an item that she likes is negative. The core can be empty, even for three agents and one item (\Cref{prop:empty}). Following \citet{BMSY17}, we consider the \emph{weak core}, where a coalition blocks only if every member improves strictly. An instance is \emph{positive} if every agent who likes some item can simultaneously receive positive utility while all other agents receive zero. It is \emph{negative} if every allocation gives some agent negative utility. The remaining instances are \emph{null}.

\begin{theorem}[Divisible mixed manna]\label{thm:mixed}
We can compute an EF and PO allocation in the weak core in polynomial time. The allocation belongs to the core in negative and null instances and whenever all agents can simultaneously receive strictly positive utility. Moreover,
\begin{enumerate}[label=(\roman*),leftmargin=2em,nosep]
\item in positive and null instances, we can compute an exact CEEI with these guarantees in strongly polynomial time,
\item in negative instances, we can compute an $\varepsilon$-approximate CEEI with all three exact guarantees in time polynomial in the input length and $1/\varepsilon$, and
\item in negative instances, we can compute an EF and $(1+\varepsilon)$-PO allocation using $\operatorname{poly}(n,m,1/\varepsilon)$ arithmetic operations and comparisons.
\end{enumerate}
\end{theorem}

Parts~(ii) and~(iii) are incomparable. In part~(ii), EF, PO and the core hold exactly and $\varepsilon$ bounds only the error in earnings, but the number of arithmetic operations depends on the bit length of the input. In part~(iii), $\varepsilon$ bounds the error in PO and we do not guarantee the core, but the number of arithmetic operations depends only on $n$, $m$ and $1/\varepsilon$. The algorithm is therefore strongly polynomial for every fixed $\varepsilon$. For exact EF and PO, a strongly polynomial algorithm remains open only in negative instances. The approximation in part~(iii) bounds the gain of \emph{each} agent. All agents have positive own costs, that is, negative utilities, and in every Pareto improvement each agent's original cost is at most $1+\varepsilon$ times her new cost. The strongly polynomial bounds for mixed manna use the linear and convex quadratic programming algorithms of \citet{OAI}.

\paragraph{Competitive equilibrium.}
\Cref{thm:main} computes an $\varepsilon$-approximate CEEI in time polynomial in $1/\varepsilon$. Can we make the dependence polynomial in $\log(1/\varepsilon)$, or even compute an exact CEEI?

\begin{theorem}[Competitive equilibrium with equal incomes]\label{thm:ceei}
For divisible chores, computing an $\varepsilon$-approximate CEEI is CLS-complete when $\varepsilon\in(0,1)$ is given in binary. Computing an exact CEEI is CLS-complete for divisible chores and for a divisible mixed manna. These results hold even if only the allocation, not the prices, is to be computed.
\end{theorem}

Hence, approximating a CEEI for chores in time polynomial in the input length and $\log(1/\varepsilon)$ is as hard as computing one exactly. Hardness holds already for $\varepsilon=2^{-k}$ with $k$ linear in the bit length of the costs, and for strictly positive costs with as many chores as agents. Known approximation schemes have a polynomial dependence on $1/\varepsilon$ instead. For example, the scheme of \citet{Mur26} for equilibria with limits on the earnings from each chore uses $O(1+n\log(mR)/\varepsilon^2)$ minimum-cost flow computations for positive costs, where $R=\max_i(\max_jc_{ij}/\min_jc_{ij})$. It computes an $\varepsilon$-approximate CEEI if we choose the limits so large that they never bind. By \Cref{thm:ceei}, the dependence on $1/\varepsilon$ cannot be improved to a polynomial in $\log(1/\varepsilon)$ unless every problem in CLS can be solved in polynomial time, although the exponent of $1/\varepsilon$ might be smaller.

For an exact CEEI of a mixed manna, the hard instances are negative, whereas \Cref{thm:mixed}(i) handles positive and null instances in strongly polynomial time. We prove \Cref{thm:ceei} in \Cref{sec:ceei}.

Following \citet{ABFSTZ26}, we define CLS as the class of total search problems that reduce in polynomial time to a canonical continuous local search problem, without requiring that solutions be verifiable in polynomial time. Completeness is under the same reductions. The solutions in \Cref{thm:ceei} can be verified in polynomial time, so the theorem also holds if CLS is restricted to problems with this property.

\paragraph{Equilibrium selection.}
\Cref{thm:ceei} concerns finding an arbitrary CEEI. One can instead ask for a specific one. We study a selection rule proposed by \citet{BMSY17}. In a negative instance, let $P^*$ be the maximum Nash product of costs, that is, of the negatives of the agents' utilities, on the part of the Pareto frontier where all utilities are nonpositive. Every maximizer is a CEEI profile~\citep{BMSY17}. The rule therefore selects an EF and PO allocation using only the geometry of the feasible utility profiles.

\begin{theorem}[Maximizing the Nash product of costs]\label{thm:product}
Given a rational $t$, deciding whether $P^*\ge t$ is NP-complete even for chores. Approximating $P^*$ is NP-hard within a factor of
\begin{enumerate}[label=(\roman*),leftmargin=2em,nosep]
\item $2^{(n+m)^{1-\delta}}$ for any fixed $0<\delta<1$, even for chores, and
\item $2^{q(n+m)}$ for any fixed nonnegative polynomial $q$, for mixed manna.
\end{enumerate}
\end{theorem}

Our chore instances use two distinct costs, and the instances for part~(ii) add one good that every agent likes.

An approximation algorithm may return \emph{any} PO allocation with nonnegative costs meeting the product guarantee. Even an exact CEEI can achieve only an arbitrarily small fraction of the optimal product. Thus the approximation in \Cref{thm:main} and that of \citet{Mur26} address a different question. We show in \Cref{sec:product} that for chores a factor of $m^n$ is achievable in strongly polynomial time, whereas even one good rules out such a bound unless $\mathrm{P}=\mathrm{NP}$.

\paragraph{Unequal entitlements.}
If agent $i$ has entitlement $B_i>0$, \emph{weighted envy-freeness} (WEF) compares bundles per unit of entitlement. In the \emph{weighted core}, each coalition controls its fraction of the total entitlement in every item. Equilibria with proportional earning requirements give both guarantees and PO for chores. Computing one lies in CLS~\citep{CGMM21,CGMM22}, and it is CLS-hard for unequal entitlements~\citep{LMTYZ26,KMN26} and, by \Cref{thm:ceei}, for equal ones. We show that for unequal entitlements, each of two weaker requirements is already hard on its own.

\begin{theorem}[Weighted envy-freeness]\label{thm:weighted}
Computing a WEF and PO allocation of a divisible mixed manna is CLS-complete, even for chores with strictly positive costs.
\end{theorem}

\begin{theorem}[Weighted core]\label{thm:weighted-core}
Under polynomial-time search reductions, computing an allocation in the weighted core for divisible chores is CLS-complete. Computing an allocation in the weighted weak core for divisible mixed manna is also CLS-complete. Both hardness results hold for chores with strictly positive costs.
\end{theorem}

Here it matters that our definition of CLS does not require solutions to be verifiable in polynomial time because, as we show next, verifying core membership is hard. In \Cref{sec:weighted-core} we give a refinement of core search whose solutions can be verified in polynomial time and which is CLS-complete under either convention. The upper bounds for chores hold even when we require WEF, PO and the weighted core together, and those for mixed manna when we require WEF, PO and the weighted weak core together.

\paragraph{Verification.}
Given an allocation, we can check EF by pairwise comparisons and PO by a linear program that minimizes total cost subject to making no agent worse off. Checking the core is harder, even under strong promises on the candidate.

\begin{theorem}[Verifying core membership]\label{thm:verify}
For divisible chores with equal entitlements, deciding whether a given allocation is in the core is strongly coNP-complete, as is deciding whether it is in the weak core. Both results hold when all costs are in $\{1,2\}$ and the allocation is integral, strictly envy-free and minimizes total cost. For any fixed integer $k\ge1$, the allocation can additionally be required to be part of an $n^{-k}$-approximate CEEI.
\end{theorem}

We prove \Cref{thm:verify} in \Cref{app:verify}. Even in the two-value setting where an exact CEEI can be found efficiently~\citep{GMQ22}, exact EF and PO together with very accurate earnings do not certify core membership.

\begin{table}[!htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Search problem & Goods & Chores & Mixed manna\\
\midrule
EF, PO and core together & Strongly poly. & Strongly poly. & Polynomial$^{*}$\\
Exact CEEI & Strongly poly. & CLS-complete & CLS-complete$^{\dagger}$\\
WEF and PO together & Strongly poly. & CLS-complete & CLS-complete\\
Weighted core alone & Strongly poly. & CLS-complete & CLS-complete$^{*}$\\
\bottomrule
\end{tabular*}
\caption{Divisible items with linear utilities. The first two rows use equal entitlements. For chores, the entry for an exact CEEI also holds for an $\varepsilon$-approximate CEEI with $\varepsilon$ given in binary. For goods each agent likes at least one item, and the entries follow from \citet{Orl10}. A star denotes the weak core for unrestricted mixed manna. In negative instances the same bounds hold for the ordinary core. A dagger indicates that hardness holds already for negative instances, whereas positive and null instances admit strongly polynomial algorithms.}\label{tab:comparison}
\end{table}

\Cref{tab:comparison} summarizes the search results.
\FloatBarrier

\subsection{Techniques}\label{sec:techniques}

For chores, a single price vector certifies that no coalition blocks an exact equilibrium. Our allocation need not be an equilibrium allocation, so we certify it with weights that depend on the coalition. These weights appear only in the analysis, and the algorithm never enumerates coalitions.

\paragraph{Reference prices.} We first choose a weight for each agent and set the price of each chore to the least weighted cost of any agent for it. These reference prices let us measure bundles in dollars. Every agent's weighted cost per dollar is at least one on every chore, with equality for at least one agent on each chore. We choose the weights so that, at two scales, every proper group of agents has a surplus of chores that some member can perform at a weighted cost per dollar close to one (\Cref{lem:prices}). We find such weights by repeatedly scaling down the weights of a violating group, and bound the number of updates by a potential that agrees up to normalization with the objective of the dual Eisenberg--Gale program for chores of \citet{CKMN24}. When every agent attains some reference price, the potential is also the negative of the scale-invariant price objective of \citet{CJS24} with equal budgets.

\paragraph{Varying the earnings.} We measure bundles at the reference prices and prescribe earnings close to one for each agent. A transportation problem with logarithmic costs gives us a Pareto optimal allocation with those earnings. The dual solution supplies a second set of prices supporting the allocation, by an argument of \citet{Mur26}. The difficulty is to choose the earnings so that the allocation is also fair.

\paragraph{A continuous update.} We obtain weights supporting the allocation by dividing each agent's reference weight by a factor. The set of possible factors can change abruptly when an agent starts to perform a tiny fraction of a chore. We therefore require support only for transfers above a cutoff. This requirement is a system of inequalities, each bounding one agent's factor by a multiple of another's. For each agent, we choose a solution that simultaneously maximizes the slack of every inequality in which her factor gives the upper bound. Averaging these solutions over the agents retains some of the slack of any other solution, and averaging over a short interval of cutoffs makes the result vary continuously with the prescribed earnings. We update the earnings by subtracting from this average the amount by which each agent's weighted cost exceeds her prescribed earnings, and show that the update is a contraction.

\paragraph{Why every coalition is protected.} At the fixed point, sort the agents by earnings at the true supporting prices. For a proposed coalition, we adjust the weights across precisely those gaps in the sorted order that give the coalition an advantage over its proportional share. The slack from averaging ensures that large transfers remain optimal. Small transfers may cease to be optimal, but the coalition's weighted cost falls below its proportional share of the total weighted cost by at least their entire loss of optimality. The same argument with a different choice of gaps proves EF.

\paragraph{Exact computation.} A transportation forest and the order of the transfers relative to one another and to the cutoffs specify an affine formula for the update. We solve for its fixed point by linear algebra. If this fails to solve the original problem, a few contraction steps permanently force an edge into the forest or reverse a pair in the order. This bounds the number of rounds independently of the input costs.

\paragraph{Mixed manna.} In positive instances, we maximize the product of the utilities of agents who like some item. Each iteration solves a quadratic approximation and uses the support of the resulting allocation to compute the next utility vector. We bound the number of iterations by showing that the largest error on an edge comes from a fixed list of polynomially many quantities and drops by a constant factor. In negative instances, we use signed prices and the greedy Frank--Wolfe step of \citet{CKMN24} to obtain reference prices. Finding these prices accounts for the dependence on the bit length. For approximate PO we instead impose EF directly in a linear program and use its dual multipliers to update the weights.

\paragraph{Hardness with equal incomes.} We reduce from computing a stationary point of a quadratic function on a box~\citep{FGHS24}. In the reduction of \citet{KMN26}, the coefficients of a diagonal quadratic function become the earning requirements, so equal incomes require equal coefficients. Splitting an agent with earning requirement $2^k$ into $2^k$ agents who each earn one does not help, since $k$ can be polynomial in the input length. We instead represent each variable by half the difference of two coordinates, and the square of a difference by a chain of shifted maxima and minima, as in the work of \citet{LMTYZ26}. The coordinates in the chain contribute squares of their own. We cancel their effect approximately by a second level of chains, which connect coordinates from chains with opposite signs. The remaining errors depend on the means of the original pairs of coordinates, and we show that both are small at \emph{every} stationary point. The coefficients of the squares are then integers of polynomial value, up to a common factor, so we can make them equal by copying coordinates. Finally, we reduce computing an exact CEEI to computing an approximate one. If the error in earnings is sufficiently small, then the set of pairs of agents and chores used by the approximate CEEI also supports an exact one, which we recover by linear programming. The required error depends only on the costs and has polynomial bit length.

\paragraph{Other hardness results.} Our reference price algorithm for chores increases a potential whose global maximum corresponds to the selection rule of \citet{BMSY17}. To prove that following this rule is hard, we introduce a chore for each edge of a graph, cheaper for its endpoints than for the other agents. We show that maximizing the potential amounts to choosing a dense set of vertices, and we choose costs that favor sets of a prescribed size. A single good can force many edges to have a high price simultaneously, amplifying the gap. For WEF and PO, we start from a market with unequal earning requirements and introduce a copy of each agent for each chore, slightly lowering the copy's cost for that chore. Pareto optimality makes the copy specialize in that chore whenever the original agent performs any of it. Comparing bundles with the copies then recovers the individual optimality conditions of the original market. To obtain hardness for the weighted core alone, we then split each entitlement into two lists of progressively smaller shares. Coalitions with half the total entitlement force the copies' costs to be proportional to their shares and recover the original envy comparisons. For the hardness of verifying core membership, we reduce from three-dimensional matching, with an agent for each triple. We choose the costs so that a blocking coalition must include an agent with low cost for every chore and must consist of exactly half of the agents. The triples in the coalition then form a perfect matching.

\subsection{Our Contributions}\label{sec:contributions}
\Cref{thm:main} answers the question of \citet{GMQ22}. The search for reference prices resembles the weight updates of \citet{QFLLC26}, who also use minimum weighted costs, approximately minimizing pairs, minimum cuts and multiplicative updates. We need a surplus condition at two scales and bound the number of updates independently of the costs. We certify PO by the duality argument of \citet{Mur26} for minimum-cost flows with logarithmic costs, and we use the minimum-mean cycle-canceling algorithm of \citet{GT89} to solve the transportation problems exactly. Our update averages over cutoffs on transfers. The resulting slack, the comparison-specific weights of \Cref{lem:comparison} and the exact fixed point algorithm allow us to impose EF and the core simultaneously. In negative instances of a mixed manna, we combine these steps with signed prices obtained by the greedy Frank--Wolfe step of \citet{CKMN24}.

\Cref{thm:ceei} strengthens the CLS-hardness results of \citet{LMTYZ26} and \citet{KMN26} for competitive equilibria in Fisher markets with linear chores. Both of their reductions use unequal earning requirements, and those of \citet{KMN26} take only the values $1$ and $2^k$, where $k$ can grow with the input. In our reduction, all earning requirements are equal, and hardness extends to approximate equilibria with an error given in binary. We take from \citet{LMTYZ26} the representation of a square by repeated shifted absolute values, and from \citet{KMN26} the reduction from a problem with difference constraints to a market. The second level of chains and the analysis of all stationary points of the resulting problem are new. To ensure that every equilibrium allocation is rational, we perturb the costs so that the bipartite graph of agents and the chores they perform is always a forest, using ideas of \citet{DGM16}, \citet{BMSY19} and \citet{BS24}. Other hardness results concern exchange markets~\citep{CGMM22} or infinite costs~\citep{CGMM22b}.

\Cref{thm:product} shows that a natural equilibrium selection rule is NP-hard with equal incomes and finite costs. \Cref{thm:weighted} shows that dropping the equilibrium requirement while keeping WEF and PO retains CLS-hardness. \Cref{thm:weighted-core} establishes the same lower bound for core search without any envy constraints. \Cref{thm:verify} shows that verifying core membership is hard even for allocations that are EF and PO and have nearly equal earnings.

\subsection{Related Work}\label{sec:related}
\paragraph{Competitive equilibrium for chores.} Existence of a CEEI for a mixed manna, including chores, can be derived from equilibrium existence results for possibly satiated preferences~\citep{SS75,Mas92}. \citet{BMSY17} showed that CEEI allocations are EF and PO. \citet{BS24} compute a CEEI for chores in strongly polynomial time when the number of agents or the number of chores is fixed. \citet{BCM22} give a fully polynomial-time approximation scheme for CEEI, which they extend to mixed manna and, when the ratio of the largest to the smallest earning requirement is polynomially bounded, to unequal incomes. \citet{CGMM22} give a combinatorial algorithm that computes a $(1-\varepsilon)$-approximate CEEI in time polynomial in $n$, $m$, $1/\varepsilon$ and $\log D_{\max}$, where $D_{\max}$ bounds the magnitude of the costs, and show that computing a $(1-1/\mathrm{poly}(n))$-approximate competitive equilibrium in the exchange model is PPAD-hard, using instances in which some costs are infinite. When some costs may be infinite, deciding whether a competitive equilibrium exists is strongly NP-hard, even with equal incomes~\citep{CGMM22b}. \citet{CKMN24} introduce a dual of the Eisenberg--Gale program for chores whose KKT points correspond to competitive equilibria, and obtain a greedy Frank--Wolfe method that computes an approximate CEEI with exact individual optimality and market clearing in polynomially many iterations. \citet{CJS24} give an unconstrained difference-of-convex formulation whose stationary points are competitive equilibria. \citet{Mur26} gives a fully polynomial-time approximation scheme for earning-restricted equilibria, which with earning limits that never bind yields approximate CEEI. Computing a competitive equilibrium of a Fisher market with linear chores lies in CLS, as observed by \citet{CGMM22} using the PPAD membership result of \citet{CGMM21}. \citet{LMTYZ26} and \citet{KMN26} show that it is CLS-hard when earning requirements can differ, and \citet{KMN26} compute one in strongly polynomial time when the cost matrix is positive and has rank at most two. For linear costs and equal incomes, \citet{CKMN25} show that the competitive equilibria maximizing the product of costs are locally stable under a continuous-time t\^atonnement dynamic.

\paragraph{The core.} The core from equal division is a classical solution concept for dividing goods~\citep{Tho11}. With more than two agents, an allocation in the core need not be EF~\citep{Kol72,FK74}. For a mixed manna, \citet{BMSY17} showed that CEEI allocations are in the weak core but need not be in the core. Verifying core membership is also hard in other settings. In linear production games it is coNP-complete with transferable utilities~\citep{FZCD02}, and so is verifying membership in the weak core with nontransferable utilities~\citep{MMT25,MMT26}. For divisible public goods with linear utilities, an allocation in the core can be computed in strongly polynomial time, whereas verifying core membership is strongly coNP-complete~\citep{PublicCore26}.

\paragraph{Mixed manna.} \citet{BMSY17} showed that CEEI allocations of a mixed manna are EF, PO and in the weak core, and characterized the CEEI utility profiles separately in positive, null and negative instances. \citet{CGMM21} give a Lemke-type algorithm for competitive equilibria of a mixed manna with separable piecewise-linear concave utilities, which implies membership in PPAD under their connectivity conditions. \citet{GM20} determine the case of an instance by linear programming, formulate positive instances as a convex program and null instances as a linear program, and compute competitive equilibria of negative instances in polynomial time when the number of agents or the number of items is constant. In instances where chores dominate the agents' utilities, competitive equilibria can also be computed in polynomial time when the number of chores is constant~\citep{GMHS23}. \citet{BCM22} extend their approximation scheme to a mixed manna, and observe that the positive case reduces to the Eisenberg--Gale convex program.

\paragraph{Indivisible items.} For indivisible chores, the standard relaxation of EF is envy-freeness up to one chore (EF1), which requires that any envy of an agent can be eliminated by removing one chore from her own bundle. An allocation is \emph{fractionally Pareto optimal} (fPO) if no Pareto improvement exists even when the items can be divided. \citet{EPS22} and \citet{GMQ22} compute EF1 and fPO allocations in polynomial time when all costs lie in a common two-element set. For additive costs, \citet{Mah26} showed that EF1 and fPO allocations always exist, also for weighted EF1. Computing an EF1 and fPO allocation belongs to PPAD~\citep{CSV26} and is PPAD-hard~\citep{ChoresPPAD26}. The latter work extends membership to weighted EF1, which was introduced by \citet{CISZ21} for goods and studied by \citet{WZZ25} for chores. For mixed manna, EF1 and fPO can be incompatible~\citep{MS26}, and computing an fPO allocation that satisfies EF$[1,1]$~\citep{SHS23} or IXEF1~\citep{Frontier26}, which combines the IEF1 and XEF1 criteria of \citet{BV26}, is PPAD-complete~\citep{CSV26,Frontier26,ChoresPPAD26}. For goods, EF1 and fPO allocations can be computed in strongly polynomial time~\citep{Goods26}.

\paragraph{Replacing divisible items by copies.} \citet{CSV26} prove hardness for balanced allocations of indivisible items by replacing each divisible item with polynomially many indivisible copies. Combining the copies in a balanced allocation that is EF1, and fPO among balanced allocations, gives a PO fractional matching with an inverse-polynomial error in EF, and finding one is PPAD-hard by a result of \citet{TV25}. This approach does not give hardness for unconstrained chores, since \Cref{thm:main} computes an exactly EF and PO allocation in strongly polynomial time. It also cannot guarantee an $\varepsilon$-approximate CEEI for any $\varepsilon<1/6$, even with arbitrarily many copies. Consider two agents with cost vectors $(1,2)$ and $(2,1)$ and $Q\ge8$ copies of each chore. Give agent~1 all copies of the first chore and $r=\lfloor Q/8\rfloor$ copies of the second, and agent~2 all other copies. This allocation is EF, since $Q+2r\le2(Q-r)$ and $Q-r\le2Q+r$, and fPO, since it minimizes the weighted cost for the weights $(1,2)$. After dividing all quantities by $Q$, any prices at which agent~1 performs both chores satisfy $p_2=2p_1$. If they sum to two, agent~1 earns $\frac23(1+2r/Q)\le\frac56$ for every $Q$. The hardness proof for EF1 and fPO allocations of chores~\citep{ChoresPPAD26} instead encodes a circuit in the weights that certify fPO.

\section{Model}\label{sec:model}

There are $n$ agents and $m$ divisible items, each of unit supply. An \emph{allocation} $x$ consists of fractions $x_{ij}\ge0$ with $\sum_i x_{ij}=1$ for each item $j$. Agent $i$ receives the bundle $x_i=(x_{i1},\ldots,x_{im})$. Her utility for a bundle $y$ is $v_i(y)=\sum_j v_{ij}y_j$. Her \emph{cost} is the negative of her utility, that is, $c_{ij}=-v_{ij}$ and $c_i(y)=-v_i(y)$. For chores, all costs $c_{ij}$ are nonnegative, and we state everything in terms of costs. For mixed manna, each $v_{ij}$ may have either sign or be zero. We still use $c_{ij}=-v_{ij}$, but costs are then just negative utilities. An agent has a negative cost for every item that she likes, and a negative own cost means that her utility is positive.

An allocation $x$ is \emph{envy-free} (EF) if $c_i(x_i)\le c_i(x_k)$ for all $i,k$. Given positive rational entitlements $B_i$, it is \emph{weighted envy-free} (WEF) if $c_i(x_i)/B_i\le c_i(x_k)/B_k$ for all $i,k$. A \emph{Pareto improvement} over $x$ is an allocation $y$ with $c_i(y_i)\le c_i(x_i)$ for all $i$ and strict inequality for at least one $i$. An allocation is \emph{Pareto optimal} (PO) if it admits no Pareto improvement. For allocations with positive own costs, we say $x$ is \emph{$(1+\varepsilon)$-PO} if no allocation reduces every agent's cost to strictly less than $c_i(x_i)/(1+\varepsilon)$. Our algorithm bounds each agent's improvement separately, as in \Cref{eq:mixed-individual}.

\paragraph{Coalitional deviations.}
Set $b_i=B_i/\sum_k B_k$ and $b(S)=\sum_{i\in S}b_i$, with $b_i=1/n$ for equal entitlements. A nonempty coalition $S$ \emph{blocks} $x$ if there are bundles $y_i\ge0$ for $i\in S$ with
\[
 \sum_{i\in S}y_{ij}=b(S)\quad(j\in[m]),\qquad
 c_i(y_i)\le c_i(x_i)\quad(i\in S),
\]
and at least one strict inequality. The \emph{core} excludes all such blocks. The \emph{weak core} excludes only blocks in which every member improves strictly. We use the qualifier \emph{weighted} when entitlements are part of the input. Requiring equality in the supply constraints ensures that a coalition must take its share of every chore.

\paragraph{Goods and bads.}
Without loss of generality, we assume that $\max_i v_{ij}\ne0$ for every item $j$. If $\max_i v_{ij}=0$, we set $j$ aside and give it at the end to an agent who values it at zero. This leaves each agent's utility for her own bundle unchanged and can only decrease her utility for other bundles, preserving EF and WEF. Removing these items from any alternative allocation can only increase utilities, so our efficiency guarantees are preserved. The same deletion in a proposed coalition deviation preserves every strict gain and thus both core guarantees. In fact, every PO allocation assigns such items only to agents who value them at zero, so the Pareto frontier is unchanged.

At price zero, these items affect neither the maximum utility attainable at a given budget nor the minimum expenditure attaining it. If no items remain, zero prices and a zero budget give an exact CEEI. Henceforth, $m\ge1$ and each item is either a \emph{good}, valued positively by some agent, or a \emph{bad}, valued negatively by every agent. In particular, $c_{ij}>0$ for all $i,j$ in the case of chores.

\paragraph{Equilibria.}
Following \citet{BMSY17}, a \emph{competitive equilibrium with equal incomes} (CEEI) consists of an allocation, prices $\pi\in\R^m$ and a common budget $b\in\{-1,0,1\}$. Each $x_i$ maximizes $v_i(y)$ over bundles $y\ge0$ with $\pi\cdot y\le b$, and minimizes expenditure among maximizers. For chores, we reverse the signs of prices and budgets. At \emph{earnings prices} $p=-\pi$, each agent earns one and minimizes cost subject to earning at least one. Thus she performs only chores minimizing $c_{ij}/p_j$. In an \emph{$\varepsilon$-approximate CEEI} for chores, we retain this ratio condition and require $\sum_j p_j=n$ and $1-\varepsilon\le p\cdot x_i\le1+\varepsilon$ for all $i$~\citep{Mur26}. Closely related definitions appear in~\citep{CGMM22,CKMN24}. Every exact CEEI also counts as an $\varepsilon$-approximate CEEI. For negative mixed manna use signed earnings prices $p=-\pi$ with the same normalization and earnings bounds. Each agent must minimize cost subject to earning at least her actual net earnings, earning the most possible among minimizers.

\paragraph{Running time.}
We assume rational data encoded in binary. A strongly polynomial algorithm uses polynomially many arithmetic operations and comparisons in $n,m$, on numbers with bit lengths polynomial in the input length. For approximation algorithms, both bounds may also depend polynomially on $1/\varepsilon$. We may assume $\varepsilon\le1$ by replacing larger values with one. A \emph{weakly polynomial} algorithm uses polynomially many such operations in the input length, on numbers of polynomial bit length. All our algorithms are deterministic.

\paragraph{Notation.} We write $[n]=\{1,\ldots,n\}$, $\one$ for the all-ones vector whose dimension is given by the context, and $u\cdot v$ for the inner product of two vectors. For a vector, $\norm{\cdot}$ is the maximum norm and $\|\cdot\|_1$ is the sum of the absolute values of its entries. For a matrix, $\|\cdot\|_1$ is the sum of the absolute values of all its entries. For an $n\times m$ matrix such as $z$, we write $z_i$ for its $i$th row.

\section{Divisible Chores}\label{sec:chores}

We prove \Cref{thm:main}. With one agent, her costs scaled to sum to one are equilibrium prices. Henceforth $n\ge2$. We give one algorithm with accuracy parameter $0<\varepsilon\le1$. Setting $\varepsilon=1$ gives the strongly polynomial bound for the exact fairness and efficiency guarantees.

\subsection{Reference prices}\label{sec:prices}
Write $N=n+m$ and $M=nm$. Set
\[
\begin{aligned}
 \delta&=\frac{\varepsilon}{10^{10}N^{12}},&
 \eta&=\frac{\delta}{10^8N^{10}},&
 \rho&=\frac{\eta}{64N},\\
 \theta&=\frac{\delta\rho}{10^6N^4},&
 \tau&=2N\eta,&
 \lambda&=\frac{\rho}{256\tau}=\frac{1}{32768N^2}.
\end{aligned}
\]
For positive weights $w_1,\ldots,w_n$, the \emph{reference price} of chore $j$ is $p_j=\min_i w_ic_{ij}$, where we scale all weights so that $\sum_jp_j=n$. For $s>0$ and $S\subseteq[n]$, define
\[
   a_{ij}=\frac{w_ic_{ij}}{p_j},\qquad
   J_s(S)=\{j\in[m]:a_{ij}\le1+s\text{ for some }i\in S\}.
\]
Thus $a_{ij}\ge1$, and every column of $a$ has an entry equal to one. For a set $J$ of chores, write $p(J)=\sum_{j\in J}p_j$.

\begin{lemma}\label{lem:prices}
Using $\operatorname{poly}(n,m,1/\varepsilon)$ arithmetic operations and comparisons, we can find weights satisfying
\[
    p(J_s(S))\ge |S|+s/32
       \qquad(\varnothing\ne S\subsetneq[n],\ s\in\{\theta,\eta\}).
\]
\end{lemma}

We give the algorithm and its analysis in \Cref{app:prices}. The two scales play different roles. At the smaller scale $\theta$, the max-flow min-cut theorem gives a flow $z^\theta$ with row sums one and column sums $p_j$ that uses only pairs with $a_{ij}\le1+\theta$. At the larger scale $\eta$, the surplus allows the row sums to vary (see the proof of \Cref{lem:support}).

\subsection{Transportation with logarithmic costs}\label{sec:transport}
Fix weights as in \Cref{lem:prices}, with prices $p$ and ratios $a$. For a normalized earnings vector $t$ with $\sum_i t_i=n$ and $\norm{t-\one}\le\rho$, solve
\begin{equation}\label{eq:transport}
  \min_z\ \sum_{i,j} z_{ij}\log a_{ij}
  \qquad\text{subject to}\qquad
  \sum_j z_{ij}=t_i,\quad \sum_i z_{ij}=p_j,\quad z_{ij}\ge0 .
\end{equation}
Here $z_{ij}$ is the amount that agent $i$ earns from chore $j$ at the reference prices. Among optima, minimize $\sum_{i,j}2^{r(i,j)}z_{ij}$, where $r(i,j)=(i-1)m+j-1$. We implement both optimizations exactly in strongly polynomial time by comparing products of rationals (\Cref{app:flow}).

We want to vary the earnings independently. In this section $b$ denotes a vector of prescribed earnings and $B$ denotes their mean, rather than entitlements. For any $b$ in the box $D=[1-\rho/4,1+\rho/4]^n$, put
\[
  B=B(b)=\frac1n\sum_i b_i,\qquad t=b/B .
\]
Then $\norm{t-\one}\le\rho$. Write $z(b)$ for the selected optimum at $t$, and put
\[
  y_{ij}(b)=Bz_{ij}(b), \qquad x_{ij}(b)=\frac{y_{ij}(b)}{Bp_j}.
\]
Thus $y$ has row sums $b_i$ and column sums $Bp_j$, and $x$ is an allocation. Agent $i$'s weighted cost, scaled by $B$, exceeds her prescribed earnings by
\begin{equation}\label{eq:excess}
  E_i(b)=Bw_ic_i(x_i)-b_i=\sum_j(a_{ij}-1)y_{ij}\ge0 .
\end{equation}
In \Cref{sec:mixed-negative} we reuse the rest of this section for items with negative prices and list the necessary changes there. For this purpose we write absolute values such as $|y_{ij}|$ and $|a_{ij}-1|$, which are redundant for chores.

\begin{lemma}\label{lem:transport}
The selected optimum is unique and its support is a forest. For $b,b'\in D$ and $\Delta=\norm{b-b'}$,
\[
 \|z(b)-z(b')\|_1\le n\|b/B-b'/B'\|_1\le4N^2\Delta,
 \qquad B'=B(b').
\]
\end{lemma}
\begin{proof}
On any simple cycle, the largest secondary cost exceeds the sum of the others. A cycle in the support thus admits a change in one direction strictly improving the ordered objective. Orient positive entries of $z(b)-z(b')$ from agents to items and negative entries from items to agents, with absolute values as flows. A directed cycle would permit opposite changes at the two optima, one of which improves the ordered objective. Hence the difference is acyclic. Its only imbalances are at agents, so it decomposes into paths of length at most $2n$ carrying total flow $\|b/B-b'/B'\|_1/2$. This gives uniqueness and the first bound. For the second use $|B-B'|\le\Delta$, $\sum_i b'_i=nB'$ and $B\ge1/2$.
\end{proof}

\begin{lemma}\label{lem:support}
There is a vector $u^*\in[1,1+\tau]^n$ such that
\begin{equation}\label{eq:support}
  y_{ij}\ne0\quad\Longrightarrow\quad
  \frac{w_ic_{ij}}{u_i^*}=\min_k\frac{w_kc_{kj}}{u_k^*}
  \quad\text{and}\quad |a_{ij}-1|\le\tau .
\end{equation}
Moreover,
\begin{equation}\label{eq:small-excess}
 \sum_i E_i(b)\le8(n\theta+N^2\rho\eta)\le\frac{\delta\rho}{10^4 N}.
\end{equation}
In particular, $|a_{ij}-1|\le\rho/(10^4 N)$ whenever $|y_{ij}|\ge\delta$.
\end{lemma}
\begin{proof}
Take optimal dual potentials $\xi_i,\zeta_j$ for \Cref{eq:transport}, so $\xi_i+\zeta_j\le\log a_{ij}$, with equality on the support. Shift them so that $\min_i\xi_i=0$. An entry of ratio one in each column gives $\zeta_j\le0$.

Draw an arc $i\to k$ if $k$ holds some chore $j$ with $a_{ij}\le1+\eta$. Every nonempty proper set $S$ has an outgoing arc. Otherwise its members receive all of $J_\eta(S)$, whereas
\[
  \sum_{i\in S}t_i\le |S|+n\rho<|S|+\eta/32\le p(J_\eta(S)).
\]
On an arc $i\to k$ we have $\xi_i-\xi_k\le\log(1+\eta)\le\eta$. Following a simple path to an agent of potential zero gives $0\le\xi_i\le N\eta$. Thus $u_i^*=\exp(\xi_i)\le1+\tau$, and exponentiating the dual inequalities gives \Cref{eq:support}.

Test the dual against $z^\theta$ from \Cref{sec:prices}. This gives $\sum_i\xi_i+\sum_jp_j\zeta_j\le n\theta$. Since $a-1\le2\log a$ for $1\le a\le2$, complementary slackness gives
\[
 \sum_i E_i\le 2B\sum_{i,j}z_{ij}\log a_{ij}
 \le 2B\left(n\theta+\sum_i(t_i-1)\xi_i\right)
 \le 4(n\theta+N^2\rho\eta).
\]
The parameter choices imply \Cref{eq:small-excess}. Each summand of each excess is nonnegative, giving the last claim.
\end{proof}

Large payments will matter only through the fact that they exceed a cutoff. For each pair $e=ij$ write $f_e(b)=\min\{4\delta,|y_e(b)|\}$. We use the following estimates.
\begin{lemma}\label{lem:variation}
For $\Delta=\norm{b-b'}$ we have
\[
 \|f(b)-f(b')\|_1\le20N^2\Delta,\qquad
 \norm{E(b)-E(b')}\le20N^2\tau\Delta .
\]
\end{lemma}
\begin{proof}
First change $z(b)$ to $z(b')$ at fixed $B$. This costs at most $8N^2\Delta$ in flow norm by \Cref{lem:transport}, with an extra factor $\tau$ for $E$ by \Cref{eq:support} on the union of the supports. Next change $B$ to $B'$ at fixed $z(b')$. Each clipped entry changes by at most $8\delta\Delta$, since the smaller scale is at least $1/2$ and the clipping threshold is $4\delta$. The change in the excess vector is at most $2\Delta\sum_i E_i(b')$ by linearity in the scale. Summing and using \Cref{eq:small-excess} proves the bounds.
\end{proof}

\subsection{Choosing the earnings}\label{sec:update}
If we could arrange $b_i+E_i=u_i^*$ for every $i$, then at the supporting weights $w_i/u_i^*$ all agents would have the same weighted cost. The difficulty is that the set of supporting weights can change discontinuously with the support of $y$. We require support only on sufficiently large transfers, and average over the choice of a cutoff.

For $\ell\in[\delta,2\delta]$ let $A_\ell(b)=\{e:|y_e(b)|\ge\ell\}$. For $A=A_\ell(b)$ impose $1\le u_i\le1+\tau$ and require each $ij\in A$ to minimize $w_kc_{kj}/u_k$ over $k$. Each comparison can be written as
\begin{equation}\label{eq:comparison}
 u_v\le R u_l .
\end{equation}
For a chore, take $(l,v,R)=(i,k,a_{kj}/a_{ij})$. The same $u^*$ from \Cref{lem:support} works for every cutoff. Also $1/R\le1+2\rho/(10^4N)$ by the last part of that lemma. We need only these two properties of the comparison systems.

\paragraph{Choosing weights with slack.}
Regard \Cref{eq:comparison} as an arc $v\to l$ of factor $1/R$ propagating lower bounds. Feasibility rules out a cycle of product greater than one. Let $C_{hl}$ be the greatest product on a path from $l$ to $h$, including the empty path and taking zero if there is no path. Paths of length at most $n-1$ suffice, so all products are computable by dynamic programming. Propagating the lower bounds of one gives the componentwise least solution $u^0_h=\max_l C_{hl}$. In particular,
\[
 1\le u^0_h\le(1+2\rho/(10^4N))^{n-1}\le1+\rho/1000 .
\]

For each $l$, maximize $u_l$ and take the componentwise least completion, denoted $u^{(l)}$. Indeed, fixing $u_l=x\ge u_l^0$ gives least coordinates $\max\{u^0_h,C_{hl}x\}$ as long as these are at most $1+\tau$. Thus the largest $x$ is $\min_{h:C_{hl}>0}(1+\tau)/C_{hl}$. This choice simultaneously maximizes every slack $R u_l-u_v$ with this $l$. The arc $v\to l$ gives $C_{vl}\le R$, so $Rx-\max\{u^0_v,C_{vl}x\}$ is nondecreasing.

Set
\begin{equation}\label{eq:update}
 U(A)=(1-\lambda)u^0+\frac{\lambda}{n}\sum_l u^{(l)},\qquad
 U(b)=\frac1\delta\int_\delta^{2\delta}U(A_\ell(b))\,d\ell,\qquad F(b)=U(b)-E(b).
\end{equation}
We call $U(A)$ the \emph{center} for $A$. The integral is a finite sum computed exactly by sorting the $f_e(b)$ and the two cutoffs. Every edge with $|y_e|\ge2\delta$ belongs to every system. For each of its comparisons all summands have nonnegative slack, and $u^{(l)}$ maximizes the slack. Hence
\begin{equation}\label{eq:slack}
 R U_l(b)-U_v(b)\ge\frac{\lambda}{n}(R u_l^*-u_v^*).
\end{equation}

\begin{lemma}\label{lem:contract}
$F$ maps $D$ into $\{b:\norm{b-\one}\le\rho/32\}$ and is a contraction with factor at most $1/4$ in maximum norm. It has a unique fixed point $b^*$ in $D$.
\end{lemma}
\begin{proof}
We have $1\le U_i(A)\le1+\rho/1000+\lambda\tau\le1+\rho/64$. Use \Cref{eq:small-excess} for the image bound. The sets in the two integrals at $b,b'$ differ on intervals of total length at most $\|f(b)-f(b')\|_1$. On these intervals each coordinate of the centers differs by at most $\tau$. By \Cref{lem:variation},
\[
 \norm{F(b)-F(b')}\le20N^2(\tau/\delta+\tau)\norm{b-b'}\le \tfrac14\norm{b-b'} .
\]
The contraction mapping theorem gives the result.
\end{proof}

\subsection{Protecting all coalitions and eliminating envy}\label{sec:protect}
In this subsection evaluate $B,y,x,E,U$ and $u^*$ at $b^*$. The fixed point equation and \Cref{eq:excess} give $Bw_ic_i(x_i)=U_i$. The following lemma bounds a linear combination of the agents' weighted costs by the loss from using $x$ instead of a minimum-cost allocation at the same weights.

\begin{lemma}\label{lem:comparison}
Suppose $h\in\R^n$ satisfies $\sum_i h_i=0$ and every nonzero subset sum of $h$ has magnitude at least $1/n$. There are positive weights $\omega_i$, possibly depending on $h$, such that, with $r'_i=\omega_i c_i(x_i)$ and $P=\sum_j\min_i\omega_i c_{ij}$,
\begin{equation}\label{eq:certificate}
  h\cdot r'\le -\left(\sum_i r'_i-P\right).
\end{equation}
\end{lemma}
\begin{proof}
At the supporting weights $Bw_i/u_i^*$ the weighted costs are $r_i=U_i/u_i^*\in[1/2,2]$. Relabel agents in nondecreasing order of $r_i$. For $a<n$ put
\[
 g_a=r_{a+1}-r_a,\qquad H_a=\sum_{i>a}h_i,\qquad
 D_+=\sum_{a:H_a>0}g_a,\qquad \nu=\frac{\lambda}{8n}.
\]
Starting at $r'_n=r_n$, work backwards with
\[
 r'_{a+1}-r'_a=
 \begin{cases}
 -\nu g_a & H_a>0,\\
 g_a & H_a\le0.
 \end{cases}
\]
Then $r_i\le r'_i\le r_i+2D_+$. Put $\gamma_i=r'_i/U_i$ and $\omega_i=B w_i\gamma_i$, so that indeed $\omega_i c_i(x_i)=r'_i$.

\paragraph{Large transfers remain optimal.}
For any comparison \eqref{eq:comparison} on an edge of magnitude at least $2\delta$, the new reciprocal multipliers are $U_i/r'_i$. We must show
\[
  r'_l/r'_v\le Q,\qquad Q=R U_l/U_v\ge1 .
\]
If $r_l\ge r_v$, the difference $r'_l-r'_v$ is at most $r_l-r_v$ and $r'_v\ge r_v$, so $r'_l/r'_v\le r_l/r_v\le Q$ by feasibility of $u^*$. If $r_l<r_v$, summing the new gaps gives $r'_l-r'_v\le \nu(r_v-r_l)$. By \Cref{eq:slack},
\[
 Q-1\ge\frac{\lambda}{n}\frac{u_v^*}{U_v}
              \left(Q\frac{r_v}{r_l}-1\right)
      \ge\frac{\lambda}{4n}(r_v-r_l).
\]
Thus $r'_l/r'_v\le1+2\nu(r_v-r_l)\le Q$ in this case as well.

\paragraph{Bounding the loss on small transfers.}
Write $m_j=\min_i a_{ij}\gamma_i$, so that $Bp_jm_j=\min_i\omega_i c_{ij}$. Each ratio $a_{ij}/u_i^*$ has been multiplied by $r'_i/r_i\in[1,1+4D_+]$, so its minimum over $i$ increases by at most the same factor. On an edge with $y_{ij}\ne0$ the old ratio equals the old minimum and is at most two. Thus $|a_{ij}\gamma_i-m_j|\le8D_+$ on that edge. Only transfers of magnitude below $2\delta$ can incur a loss. Consequently
\[
 0\le L=\sum_i r'_i-P
       =\sum_{i,j}y_{ij}(a_{ij}\gamma_i-m_j)\le16M\delta D_+ .
\]
By summation by parts,
\[
 h\cdot r'=\sum_{a<n} H_a(r'_{a+1}-r'_a)
       \le -\nu D_+/n\le -L .
\]
Indeed, each term is nonpositive, every positive $H_a$ is at least $1/n$, and $\nu/n\ge16M\delta$. This also covers $D_+=0$.
\end{proof}

\begin{proposition}\label{prop:guarantees}
The allocation at $b^*$ is in the core, EF and PO.
\end{proposition}
\begin{proof}
For a nonempty coalition $S$, put $\sigma=|S|/n$ and $h=\one_S-\sigma\one$. This vector satisfies the hypotheses of \Cref{lem:comparison}. For its weights,
\[
 \sum_{i\in S}r'_i\le \sigma\sum_i r'_i-L=\sigma P-(1-\sigma)L\le \sigma P .
\]
Every redistribution of a $\sigma$ fraction of each item has weighted cost at least $\sigma P$. Positive weights therefore exclude a block. Taking $S=[n]$ gives PO.

For distinct $i,k$ use $h=e_i-e_k$, where $e_i$ denotes the $i$th unit vector. Transferring all of $k$'s bundle to $i$ in addition to her own bundle is feasible. Hence
\[
 \sum_j r'_j-r'_k+r'_i\le P\le\sum_j r'_j-r'_k+\omega_i c_i(x_k).
\]
Canceling terms gives $c_i(x_i)\le c_i(x_k)$.
\end{proof}

\subsection{Computing the fixed point exactly}\label{sec:exact}
Iteration contracts the distance to $b^*$ geometrically, but we need to reach $b^*$ exactly with an operation count independent of the separation between input values. We alternate a small number of iterations with solving a linear system.

\paragraph{An affine formula at the current point.}
At $b\in D$ record the forest $T=\supp y(b)$ and the nondecreasing order of the $M$ clipped magnitudes $f_e(b)$ and the two constants $\delta,2\delta$, breaking ties by a fixed order. For an edge $e=ij\in T$, delete $e$ and write $I_e,J_e$ for the agents and items in the resulting component containing $i$. For $q\in\R^n$ put
\[
 Y_e(q)=\sum_{i\in I_e}q_i-\frac{\sum_iq_i}{n}\,p(J_e)
 \quad(e\in T),\qquad Y_e(q)=0\quad(e\notin T).
\]
Conservation gives $Y(b)=y(b)$. Use $Y$ in \Cref{eq:excess} to form the linear expression for $E$. For the integral in \Cref{eq:update}, keep the recorded order. Between the two constants use $Y_e(q)$ for the endpoint corresponding to $e$. For each consecutive pair of endpoints multiply the width of its interval by $U(A)/\delta$, where $A$ consists of all edges following the left endpoint in the recorded order. Every such suffix uses only edges of magnitude at least $\delta$ at $b$, so its center is defined. Include intervals of zero width at $b$, and retain the formula even where widths become negative. This defines an affine map $F^b$ on $\R^n$ with $F^b(b)=F(b)$.

\begin{lemma}\label{lem:affine}
$F^b$ is a contraction with factor at most $1/4$.
\end{lemma}
\begin{proof}
For $e\in T$, the sum of the absolute coefficients of $Y_e$ is at most $n+|p(J_e)|\le5n+2|y_e(b)|$, by evaluating the cut at $b$ and using $B\ge1/2$. In particular, this sum is at most $6n$ for an endpoint between the cutoffs. The widths sum identically to $\delta$, so subtracting $\one$ from every center leaves the linear part unchanged. Each variable endpoint appears at most twice. The integral term therefore has Lipschitz constant at most $12nM\tau/\delta$. For the excess term, multiply the coefficient bounds by $|a_{ij}-1|$ and sum over the support. By \Cref{lem:support} the result is at most $5nM\tau+2\sum_i E_i(b)$. The two bounds sum to less than $1/4$.
\end{proof}

Compute the fixed point $\widehat b$ of $F^b$ by linear algebra. For $q\in D$ let $r(q)=\norm{F(q)-q}$ be the \emph{residual} of $q$, and let $K$ be the least integer with $4^K\ge2048N^2$. We call each iteration of the while loop in \Cref{alg:main} a \emph{round}. The algorithm uses only $F$ and the recorded formula. In particular, the weights of \Cref{lem:comparison} need never be computed.

\begin{algorithm}[!htbp]
\caption{An EF and PO allocation in the core of divisible chores}\label{alg:main}
\small
\begin{algorithmic}[1]
\Statex \textbf{Stage 1 (reference prices).}
\State Compute $w,p,a$ as in \Cref{lem:prices}.
\Statex \textbf{Stage 2 (fixed point).}
\State $b\gets\one$
\While{$r(b)>0$}
\State Record the forest and order at $b$. Solve $\widehat b=F^b(\widehat b)$.
\If{$\widehat b\in D$ and $r(\widehat b)<r(b)$}
\State $b\gets\widehat b$
\EndIf
\State Apply $b\gets F(b)$ successively $K$ times.
\EndWhile
\Statex \textbf{Stage 3 (output).}
\State \Return $x(b)$
\end{algorithmic}
\end{algorithm}

\paragraph{Measuring disagreement with the solution.}
For the analysis only, evaluate all recorded entries at $b^*$, using the true $f_e(b^*)$ and the two constants. Let $G$ be the maximum of zero and the numbers in the following two families.
\begin{itemize}[nosep]
\item $f_e(b^*)$ for any $e\notin T$,
\item $\alpha(b^*)-\beta(b^*)$ for any two entries $\alpha,\beta$ with $\alpha$ before $\beta$ in the recorded order.
\end{itemize}
By \Cref{lem:variation} and the diameter of $D$, an edge absent at $b$ or recorded between the cutoffs has magnitude below $3\delta$ throughout $D$. Its clipped value therefore equals its actual magnitude.

\begin{lemma}\label{lem:formula-error}
$\norm{F^b(b^*)-F(b^*)}\le G$.
\end{lemma}
\begin{proof}
At $b^*$ every recorded cut formula errs by at most $MG$, since every other crossing edge is outside $T$. There are fewer than $N$ forest edges and at most $M$ other edges, giving $\|Y(b^*)-y(b^*)\|_1\le2N^3G$. Substituting the true flows for the affine ones changes the excess term by at most $2N^3\tau G$, by \Cref{eq:support} on both supports. It changes the integral expression by at most $4N^3\tau G/\delta$, again subtracting $\one$ from the centers.

The resulting endpoints can be out of order. Clip the true magnitudes at $b^*$ to $[\delta,2\delta]$. Set entries recorded before $\delta$ to $\delta$ and those after $2\delta$ to $2\delta$. For the recorded interior entries take the running maximum of the clipped interior entries, starting at $\delta$. This produces a list respecting the recorded order. Each correction from a clipped value is at most $G$, as witnessed by an inversion with a threshold or an earlier entry. For an interior endpoint the bound also holds relative to its raw magnitude. Indeed, if this magnitude lies below $\delta$, either $\delta$ or an earlier entry witnesses the entire increase, and if it exceeds $2\delta$ the upper cutoff witnesses the decrease.

Changing the recorded widths accordingly costs at most $2M\tau G/\delta$. On the corrected list the expression is the exact step integral for that list. The corrected and true sets of edges differ on intervals of total length at most $MG$, costing at most $M\tau G/\delta$ more. All four error bounds sum to at most $G$ by our choice of parameters.
\end{proof}

\begin{lemma}\label{lem:progress}
\Cref{alg:main} terminates after at most $M+2(M+2)^2+1$ rounds.
\end{lemma}
\begin{proof}
The two contraction bounds and \Cref{lem:formula-error} give
\[
 \tfrac34\norm{q-b^*}\le r(q)\le\tfrac54\norm{q-b^*},\qquad
 r(F(q))\le r(q)/4,\qquad \norm{\widehat b-b^*}\le4G/3 .
\]
The point selected before the $K$ iterations has residual at most $4G$. This follows immediately if $\widehat b\in D$. Otherwise $\norm{\widehat b-b^*}\ge7\rho/32$ since $\norm{b^*-\one}\le\rho/32$, while $r(b)\le9\rho/32$. Hence $G=0$ solves the problem. For $G>0$, at the start of every later round the distance to $b^*$ is at most
\[
 \frac43\,\frac{4G}{4^K}<\frac{G}{300N^2},
\]
since the residual never increases. By \Cref{lem:variation} each recorded entry then differs from its value at $b^*$ by less than $G/15$. An absent edge witnessing $G$ must remain present, or an ordered pair witnessing $G$ must stay strictly reversed. Each witness is thus used at most once. Counting edges and ordered pairs proves the bound.
\end{proof}

\paragraph{Bit lengths.}
Each affine formula uses only the fixed input to the transportation problems, a forest and a sorting order. Its coefficients are obtained by sums and products of polynomially many rational numbers of polynomial bit length, including the path products defining the centers. Solving the linear system therefore gives a polynomial bit bound~\citep{Edm67} independent of the current iterate. Each true evaluation uses such an affine formula at its argument. A common denominator grows by at most the product of the denominators of the coefficients, so bit lengths grow additively over polynomially many evaluations. The iterates stay bounded, and \Cref{app:flow} bounds intermediate flow computations. Together with \Cref{app:prices} this gives $\operatorname{poly}(n,m,1/\varepsilon)$ arithmetic operations and comparisons with the bit bounds in \Cref{sec:model}.

\subsection{Approximating equal earnings}\label{sec:near}
\begin{proof}[Completion of the proof of \Cref{thm:main}]
By \Cref{lem:progress,prop:guarantees}, the algorithm computes an EF and PO allocation in the core. Use the original supporting weights $Bw_i/u_i^*$ from \Cref{eq:support} at the fixed point. At earnings prices $\pi_j=\min_i Bw_ic_{ij}/u_i^*$ each agent minimizes her cost for her actual earnings, since
\[
 \pi\cdot q\le (Bw_i/u_i^*)c_i(q)\quad(q\ge0),\qquad
 \pi\cdot x_i=U_i/u_i^*\in[(1+\tau)^{-1},1+\tau].
\]
Thus after normalizing the prices to sum to $n$, earnings lie in $[(1+\tau)^{-2},(1+\tau)^2]\subseteq[1-\varepsilon,1+\varepsilon]$.

We can compute these prices exactly, as \citet{Mur26} does for optimal flows. For every holder $k$ of $j$ impose $\xi_i-\xi_k\le\log(a_{ij}/a_{kj})$ for each competitor $i$. Shortest paths from a new source with zero-length arcs to all agents give feasible potentials, which we shift to have minimum zero. Indeed, these are the dual constraints after substituting $\zeta_j=\log a_{kj}-\xi_k$, and they force equality for all holders. Exponentiated path lengths are products of at most $n$ rational ratios and can be compared directly. This proves the approximation guarantee. Taking $\varepsilon=1$ yields the strongly polynomial bound for computing the allocation alone.
\end{proof}

\section{Mixed Manna}\label{sec:mixed}

We prove \Cref{thm:mixed}. As in \Cref{sec:model}, costs are just negative utilities, that is, $c_{ij}=-v_{ij}$, and agent $i$ has a negative cost for every item that she likes. We use utilities in positive instances, where every agent who likes some item can receive positive utility, and costs in negative instances, where the argument follows the one for chores.

Let $I$ consist of the agents who like at least one good. As in \citet{BMSY17}, the instance is \emph{positive} if some allocation gives positive utility to all agents in $I$ and zero to the rest. It is \emph{null} if it is not positive and some allocation gives everyone zero utility. It is \emph{negative} if every allocation gives some agent negative utility. These cases are exhaustive~\citep{BMSY17} and can be distinguished by linear programming~\citep{GM20,BCM22}. We use the strongly polynomial algorithms for linear and convex quadratic programming of \citet{OAI}.

In a null instance find an allocation with all utilities zero by linear programming~\citep{GM20}. It is a CEEI allocation~\citep{BMSY17}. To obtain prices, maximize total utility subject to nonnegative individual utilities. Its optimum is zero by Pareto optimality of the zero profile. The multipliers of the individual bounds, each increased by one, yield weights $\beta_i>0$ for which the zero profile maximizes weighted welfare. At prices $p_j=\max_i\beta_i v_{ij}$, each agent spends zero, and any bundle of nonpositive price gives her nonpositive utility. A bundle giving her zero utility has a price of at least zero. These are the optimality and minimum expenditure conditions for a CEEI with common budget zero.

These prices also certify core membership. Their sum is zero, and for each agent the price of any bundle is at least its utility times her positive weight. A blocking redistribution would have strictly positive total price, although the coalition's supply has price zero.

In a positive instance the distinction between the core and the weak core is essential. \citet{BMSY17} show that competitive allocations can fail the stronger requirement, using an instance in which two agents like the only item equally and a third dislikes it. In fact, the core of their instance is empty.

\begin{proposition}\label{prop:empty}
There is a positive instance with three agents and one item in which the core is empty.
\end{proposition}
\begin{proof}
Let the utilities of the three agents for the item be $1,1,-1$. Giving half of the item to each of the first two agents gives utilities $(1/2,1/2,0)$, so the instance is positive. In any allocation, some $i\in\{1,2\}$ receives at most half of the item, and agent 3 has utility at most zero. Coalition $\{i,3\}$ can give its entire two-thirds share of the item to $i$. This gives $i$ utility $2/3>1/2$ and agent 3 utility zero.
\end{proof}

To see why the weak core is achievable, consider a positive equilibrium in which the agents in $I$ each spend one and the others receive empty bundles. An agent outside $I$ attains her maximum utility of zero, so an all-strict block requires $S\subseteq I$. Any weak improvement for a member has a price of at least one by minimum expenditure, and a strict improvement has a higher price. Yet the coalition's supply has price $|S||I|/n\le |S|$. This excludes even an ordinary block by $S\subseteq I$. In particular it proves the ordinary core when $I=[n]$. The next subsection computes such an equilibrium.

\subsection{Positive instances}\label{sec:mixed-positive}

By \citet{BMSY17}, CEEI allocations maximize the product of the utilities of the agents in $I$ among allocations giving them positive utility and everyone else zero utility. \citet{GM20} formulate this problem as a convex program. We can give agents outside $I$ empty bundles, since any shares they hold at zero utility can be given to agents who like the respective goods. In this subsection, $n=|I|$ and $N=n+m$.

If $n=1$, give all items to the sole agent in $I$ and set prices proportional to her values with sum one. The other agents can attain utility zero at minimum expenditure zero. Henceforth $n\ge2$. A quadratic approximation to the logarithm of the Nash welfare gives us an allocation close to equilibrium in utility space. We then use only its support to compute the next utility vector. The key to the iteration bound is that, with consistent tie-breaking, small changes in utilities entail small transfers, even when the values of the goods and bads nearly cancel.

\paragraph{Normalization.}
Let \(P\) be the polytope of utility vectors of allocations. For each \(i\), divide her values by the maximum of her utility over \(P\cap\R^n_{\ge0}\), computed by linear programming. These maxima are positive by assumption. We continue to write \(v\) and \(P\) for the normalized values and polytope.

Let \(u^*\) maximize \(\sum_i\log u_i\) over strictly positive \(u\in P\). The maximum exists by compactness and the behavior of the logarithm at zero, and strict concavity gives uniqueness. Write \(\beta_i=1/u_i^*\). First-order optimality gives
\[
  \beta\cdot y\le \beta\cdot u^*=n\qquad(y\in P).
\]
This holds even for \(y\) with a negative coordinate, by considering a sufficiently short segment from \(u^*\) toward \(y\). Testing the inequality at the individual maximizers used in the normalization gives \(1/n\le u_i^*\le1\).

Put \(p_j^*=\max_i\beta_i v_{ij}\). In any allocation realizing \(u^*\), each item goes only to agents attaining this maximum, since the allocation maximizes the weighted sum of utilities. Thus each agent's bundle has price one at \(p^*\), and every bundle of price at most one gives her utility at most \(u_i^*\). An optimal bundle must have price at least one, so these are CEEI prices. They also work for the agents outside \(I\). Each such agent attains her maximum utility of zero with an empty bundle. Any bundle giving her zero utility consists of items she values at zero, all at nonnegative prices, and hence has a nonnegative price.

\paragraph{Initialization.}
We first find \(u\) with \(\norm{u-u^*}\le N^{-25}\). For this purpose, let \(K=P\cap[1/n,1]^n\), and write \(\Pi_K\) for Euclidean projection onto \(K\), computed by convex quadratic programming. Start at any point in \(K\), found by linear programming. On \(K\) the map
\[
   u\longmapsto \Pi_K\bigl((u_i+1/(n^2u_i))_{i=1}^n\bigr)
\]
fixes \(u^*\) by first-order optimality. It contracts Euclidean distance by a factor at most \(1-1/n^2\), since the scalar derivatives before projection lie in \([0,1-1/n^2]\) and projection is nonexpansive.

Before projecting, round each coordinate down to a multiple of \(N^{-32}\) by binary search in \([0,2]\). The Euclidean error introduced in one step is at most \(\sqrt n N^{-32}\). The accumulated error is at most \(n^{5/2}N^{-32}\). After \(32n^2\lceil\log_2 N\rceil\) steps the contribution of the initial error is at most \(\sqrt n N^{-32}\), giving the desired bound.

\paragraph{The update.}
For a positive vector \(u\), compute the unique maximizer \(y\) over the full polytope \(P\) of the quadratic Taylor approximation to the logarithm of the Nash welfare at \(u\), omitting the constant term. Write \(g\) for its gradient at \(y\), so
\begin{equation}\label{eq:positive-newton}
   y=\arg\max_{t\in P}\sum_i\left(\frac{2t_i}{u_i}-\frac{t_i^2}{2u_i^2}\right),
   \qquad g_i=\frac2{u_i}-\frac{y_i}{u_i^2}.
\end{equation}
If \(y=u\), first-order optimality gives \(u=u^*\), and we return an allocation realizing it and the corresponding prices. Otherwise take the lexicographically first allocation \(x\) realizing \(y\), in a fixed order of the pairs \((i,j)\). Since \(y\) maximizes \(g\cdot t\) over \(P\), each edge of \(T=\supp x\) satisfies
\[
   g_i v_{ij}=p_j,\qquad p_j=\max_k g_kv_{kj}.
\]
We will show that \(g\) and \(y\) are strictly positive throughout. In particular, every agent has an incident edge, and every item has a nonzero price of the same sign as its equilibrium price.

For each connected component of the bipartite graph \(T\), let \(C\) be its agents and \(J\) its items. Replace \(u\) by the vector \(z\) given by
\begin{equation}\label{eq:positive-update}
  z_i=\frac{\sum_{k\in C}g_ky_k}{|C|g_i}
     =\frac{\sum_{j\in J}p_j}{|C|g_i}\qquad(i\in C).
\end{equation}
This makes the weighted utilities equal within each component. The new vector need not be feasible. Its coordinates depend only on \(T\) and the input values, since the equalities on \(T\) determine all weights and prices in a component up to a common factor.

\begin{lemma}\label{lem:positive-newton}
If \(e=\norm{u-u^*}\le N^{-25}\), then \(y>0\), \(1/2\le g_i\le2N\), and
\[
 \norm{y-u^*}\le16N^4e^2,\qquad
 \norm{g-\beta}\le68N^6e^2,\qquad
 \norm{z-u^*}\le50N^4e^2.
\]
\end{lemma}
\begin{proof}
We have \(1/(2N)\le u_i\le2\). Let \(g^0\) denote the gradient of the quadratic in \Cref{eq:positive-newton} at \(u^*\). Then
\[
  g_i^0-\beta_i=-\frac{(u_i-u_i^*)^2}{u_i^2u_i^*},
  \qquad \norm{g^0-\beta}\le4N^3e^2 .
\]
Optimality of \(y\) and \(u^*\) gives \((g-\beta)\cdot(y-u^*)\ge0\). Consequently
\[
   \tfrac14\|y-u^*\|_2^2
   \le\sum_i\frac{(y_i-u_i^*)^2}{u_i^2}
   \le (g^0-\beta)\cdot(y-u^*).
\]
This proves the first bound by Cauchy--Schwarz, since \(\|g^0-\beta\|_2\le\sqrt n\norm{g^0-\beta}\). The second follows from \(\norm{g-g^0}\le4N^2\norm{y-u^*}\). In particular \(y>0\) and \(1/2\le g_i\le2N\).

Finally, \(\norm{y-u}\le2e\) and
\[
    g_i y_i=1-\frac{(y_i-u_i)^2}{u_i^2}\in[1-16N^2e^2,1].
\]
Thus \Cref{eq:positive-update} gives \(\norm{z-y}\le32N^2e^2\), proving the last bound.
\end{proof}

\paragraph{Changes in the allocation.}
Let \(x^*\) be the lexicographically first allocation realizing \(u^*\), in the same order used for \(x\). Neither \(u^*\) nor \(x^*\) is needed by the algorithm.

\begin{lemma}\label{lem:positive-transfers}
Under the hypotheses of \Cref{lem:positive-newton},
\[
    \sum_{i,j}|v_{ij}|\,|x_{ij}-x_{ij}^*|
      \le 8N^2\|y-u^*\|_1 .
\]
\end{lemma}
\begin{proof}
For each item, pair the decreases in its allocation from \(x\) to \(x^*\) with the increases. Consider an amount transferred from agent \(i\) to agent \(k\). For a good, draw an arc \(i\to k\). For a bad, draw an arc \(k\to i\). In both cases the tail loses utility and the head gains utility. Weight the loss and gain by the respective entries of \(g\). The gain is at most the loss since \(i\) maximizes \(g_i v_{ij}\) for this item \(j\).

The ratios \(R_i=\beta_i/g_i\) are nondecreasing along every arc. Indeed, \(g_i v_{ij}\ge g_k v_{kj}\) and \(\beta_i v_{ij}\le\beta_k v_{kj}\), and the two holders' values have the same nonzero sign. On a directed cycle the ratios would all be equal, so both inequalities would be equalities on every transfer. Send a sufficiently small common amount of weighted utility around the cycle, dividing by the absolute weighted value of each item to obtain the fraction transferred. This change preserves all utilities, and the opposite change is feasible at \(x^*\). The change is nonzero since each cell only increases or only decreases in the pairing. One of the changes contradicts lexicographic minimality.

In the resulting acyclic graph, the total outgoing loss at \(i\) is at most the incoming gain plus \(g_i|y_i-u_i^*|\). In a topological order, the sum of the losses on arcs leaving any prefix is therefore at most \(\sum_i g_i|y_i-u_i^*|\). Summing over prefixes bounds the total loss by \(n\) times this quantity. The total gain is no larger. Dividing their sum by \(\min_i g_i\) and using \(\max_i g_i/\min_i g_i\le4N\) proves the claim.
\end{proof}

\paragraph{A bound independent of precision.}
For a support \(T\) chosen by the algorithm, define
\[
 \Psi(T)=\max\left(
    \bigl\{|v_{ij}|x^*_{ij}:(i,j)\notin T\bigr\}
    \ \cup\
    \left\{\frac{|p_j^*-\beta_i v_{ij}|}{|\beta_i v_{ij}|}:(i,j)\in T\right\}
 \right).
\]
The first set measures the utility carried by missing edges. The second measures the relative gap from optimality of the edges we use. The denominators are nonzero on \(T\).

\begin{lemma}\label{lem:positive-progress}
Under the hypotheses of \Cref{lem:positive-newton}, with \(\Psi=\Psi(T)\),
\[
    \Psi\le400N^7e^2,\qquad \norm{z-u^*}\le60N^5\Psi .
\]
\end{lemma}
\begin{proof}
The first set in the definition of \(\Psi\) is bounded by \(128N^7e^2\) by \Cref{lem:positive-newton,lem:positive-transfers}. For the second, put \(\delta=\norm{g-\beta}\le1/2\). Since \(\beta_i\ge1\), the ratio \(g_i/\beta_i\) lies in \([1-\delta,1+\delta]\). The same holds for \(p_j/p_j^*\) by taking maxima, with the order of the bounds reversed before dividing by a negative price. On \(T\) we have \(g_iv_{ij}=p_j\), so the relative gap is at most \(2\delta/(1-\delta)\le4\delta\). This proves the first inequality.

For the converse, consider a component with agents \(C\) and items \(J\). On each of its edges,
\[
  |p_j^*/p_j-R_i|\le \Psi R_i,\qquad 1/(2N)\le R_i\le2N .
\]
Thus the ratios of any two agents sharing an item differ by at most \(4N\Psi\). Along simple paths in the component the difference is at most \(4N^2\Psi\). Taking reciprocals shows that the numbers \(g_i u_i^*=1/R_i\), for \(i\in C\), differ by at most \(16N^4\Psi\).

It remains to compare the sum of these numbers with \(\sum_{j\in J}p_j\). Starting from \(x^*\), reassign the amount on each edge \((i,j)\notin T\) to any holder of \(j\) in \(T\). The absolute weighted utility removed per edge is at most \(2N\Psi\). For a good, the new holder \(k\) satisfies \(\beta_k v_{kj}\le\beta_i v_{ij}\) whenever \(x_{ij}^*>0\), so the absolute weighted utility added is at most \(2N^2\Psi\). For a bad, \(g_k v_{kj}\ge g_i v_{ij}\), giving the same bound. The resulting allocation uses only \(T\), and hence its weighted utility in the component is exactly \(\sum_{j\in J}p_j\). Summing over at most \(N^2\) reassignments gives
\[
   \left|\sum_{i\in C}g_iu_i^*-\sum_{j\in J}p_j\right|\le4N^4\Psi .
\]
The bound on the spread of \(g_i u_i^*\) now gives \(|g_i z_i-g_i u_i^*|\le20N^4\Psi\) by \Cref{eq:positive-update}. Since \(g_i\ge1/2\), this implies the claimed bound.
\end{proof}

\paragraph{Termination and running time.}
By \Cref{lem:positive-newton}, every iterate stays within \(N^{-25}\) of \(u^*\). Write \(e'=\norm{z-u^*}\). If \(\Psi(T)=0\), then \(z=u^*\) by \Cref{lem:positive-progress}, so the next quadratic program detects optimality. Otherwise, if the next program does not terminate the algorithm, its support \(T'\) satisfies
\[
   \Psi(T')\le400N^7(e')^2
           \le24000N^{12}e'\Psi(T)<\Psi(T)/2 .
\]
Each \(\Psi(T)\) is one of at most \(2nm\) fixed numbers, one per pair for each of the two sets in its definition. Thus there are at most \(2nm\) iterations with positive \(\Psi(T)\).

All linear and quadratic programs over utility vectors use the allocation variables and the equations defining utilities. The rounded inputs to the projections have \(O(\log N)\) bits per coordinate. Each update \Cref{eq:positive-update} can be evaluated afresh from \(T\), setting one agent's weight in each component to one and propagating the equalities \(g_iv_{ij}=p_j\) along a spanning tree. This uses products of at most \(N\) input values or their reciprocals, followed by sums and divisions of polynomial bit length. Thus the inputs to every quadratic program have polynomial encoding length independently of the iteration number. To select the lexicographically first allocation, minimize the coordinates successively by linear programming. The successive optima are coordinates of a single vertex of the original polytope of allocations realizing \(y\), so the determinant bound gives polynomial bit lengths throughout. This proves the strongly polynomial bound.

\subsection{Negative instances}\label{sec:mixed-negative}

The case of a single agent is immediate. For \(n\ge2\), we adapt the algorithm for chores to signed prices. The search for reference prices is the only step whose operation count will depend on the bit length of the input.

\paragraph{Reference prices.} Use the parameters of \Cref{sec:prices}. For weights $w\ge0$, write $H(w)=\sum_j\min_i w_i c_{ij}$, the minimum weighted cost of an allocation. By strict separation of the convex set of cost profiles of allocations from the nonpositive orthant, some $w\ge0$ satisfies $H(w)>0$. Every such $w$ is strictly positive, since $w_i=0$ would give $H(w)\le0$. Normalize so that $H(w)=n$, and define $p_j$ and $a_{ij}$ as in \Cref{sec:prices}. Prices are positive on bads and negative on goods. Agent $i$ is a \emph{neighbor} of a bad $j$ if $a_{ij}\le1+\eta$, and of a good $j$ if $a_{ij}\ge1/(1+\eta)$. For a set $S$ of agents, let $J(S)$ consist of the bads with a neighbor in $S$ and the goods all of whose neighbors are in $S$.

Call a pair \(ij\) \emph{tight} if \(w_ic_{ij}=p_j\). We seek weights such that $p(J(S))\ge |S|+\eta/32$ for every nonempty proper set $S$ of agents, together with an allocation $x^0$ supported on pairs with $a_{ij}=1$ whose earnings $b_i^0=\sum_jp_jx_{ij}^0$ satisfy $\norm{b^0-\one}\le\rho$. The allocation $x^0$ replaces the smaller scale $\theta$ of \Cref{lem:prices}, since the total absolute price can be much larger than $n$.

Initialize the weights by maximizing $H(w)$ over $w\ge0$ with $\sum_iw_i=n$, and then normalize. At each iteration, choose an optimal vertex $y$ of the program
\[
    \min_{y\ge0}\ \sum_i y_i/w_i \qquad\text{subject to}\qquad H(y)\ge n.
\]
Both optimization problems are linear programs after introducing item variables. For example, $H(y)\ge n$ can be expressed by $s_j\le y_i c_{ij}$ for all $i,j$ and $\sum_j s_j\ge n$. By scaling, $H(y)=n$, and feasibility of $w$ shows that the optimal value $\nu$ satisfies $\nu\le n$. By linear programming duality, there is an allocation $x^0$ on minimizing pairs at $y$ with $1/w_i=(\nu/n)c_i(x_i^0)$ for all $i$. Indeed, for each item, the dual multipliers of the constraints $s_j\le y_ic_{ij}$ sum to the multiplier $\nu/n$ of the constraint $\sum_js_j\ge n$, so dividing them by $\nu/n$ gives this allocation. At the prices defined by $y$, its earnings are $b_i^0=ny_i/(\nu w_i)$. This step adapts the greedy Frank--Wolfe step of \citet{CKMN24}, here with prices that are negative on goods.

Replacing $w$ by $y$ increases the potential $\Phi$ of \Cref{app:prices}, in which the sum of prices is now $H$, by
\[
 n\log(n/\nu)-\sum_i\log b_i^0
 \ \ge\ \frac{1}{2n^2}\sum_i(b_i^0-1)^2,
\]
since $\sum_i b_i^0=n$ and the second derivative of $-\log t$ is at least $1/n^2$ on $(0,n]$. If $\norm{b^0-\one}>\rho$, we start the next iteration. Otherwise, we test the surplus condition as in \Cref{app:prices}, adding for each good $j$ an arc of capacity $-p_j$ from the source to $j$ and arcs from $j$ to its neighbors. Give all arcs between agents and items a capacity greater than the sum of the capacities of the arcs at the source and the sink. For agent set $S$ on the source side, the minimum cut value is $n-|S|+p(J(S))-\sum_{j:p_j<0}p_j$.

If the test succeeds, we keep the updated weights and $x^0$. Otherwise, we divide the weights of the agents in a violating set $S$ by $1+\eta$ and normalize. Before normalization, only the bads in $J(S)$ can fall in price, each by at most a fraction $\eta/(1+\eta)$. The prices of goods can only increase, and on the goods in $J(S)$ their absolute values fall by exactly this fraction. Thus the potential increases by at least $\eta^2/32$, by the calculation in \Cref{app:prices}.

Let $C_{\max}=\max_{i,j}|c_{ij}|$. Since $H(w)\le mC_{\max}\min_i w_i$, the potential is at most $n\log(mC_{\max})$. By the inequality of arithmetic and geometric means, its initial value is at least $n\log H_0$, where $H_0>0$ is the optimal value of the initial linear program. The bound on the bit length of $H_0$ therefore bounds the number of iterations by a polynomial in the input length. Each iteration returns a vertex of a fixed polyhedron followed by at most one update on a subset, so the bit lengths stay polynomial.

\paragraph{Signed transportation.}
Use \Cref{eq:transport} with the same normalized rows $t=b/B$ for $b\in D$ and signed column sums $p_j$. On goods require $z_{ij}\le0$ and omit pairs with $c_{ij}\ge0$. These pairs cannot minimize weighted cost for any positive weights. On every retained pair of a good we have $0<a_{ij}\le1$. To initialize a feasible flow, assign each good to an agent who likes it, then distribute the bads to meet the row sums. In \Cref{app:flow} reverse the arcs for goods and negate both of their costs, using capacity $|p_j|$ on the arcs of item $j$. The proof of \Cref{lem:transport} applies to signed differences, since a directed cycle still permits opposite feasible changes. Set omitted entries of $y,z,x,f$ to zero and omit them from all sums involving logarithms.

We verify \Cref{lem:support} for these prices. The dual inequalities on goods become $\xi_i+\zeta_j\ge\log a_{ij}$ on retained pairs, with equality on the support. Keep the arcs for bads and add $i\to k$ when $i$ holds a good of which $k$ is a neighbor. If a nonempty proper set $S$ has no outgoing arc, it holds all the bads in $J(S)$ and no goods outside $J(S)$. Thus $\sum_{i\in S}t_i\ge p(J(S))>|S|+n\rho$, a contradiction. On a new arc $\xi_i-\xi_k\le\log a_{ij}-\log a_{kj}\le\eta$. Again $0\le\xi_i\le N\eta$. The reversed inequalities on goods give the same minimum in \Cref{eq:support} since $p_j<0$. A ratio-one entry gives $\zeta_j\ge-N\eta$ on goods, hence $a_{ij}\ge e^{-N\eta}\ge1-\tau$ on their used edges.

Every summand of \Cref{eq:excess} is still nonnegative. For goods, $(a_{ij}-1)y_{ij}\le y_{ij}\log a_{ij}$ since $y_{ij}\le0$. Test the dual against $z^0_{ij}=p_jx^0_{ij}$, whose logarithmic objective is zero. We obtain
\[
 \sum_i E_i\le2B\sum_{i,j}z_{ij}\log a_{ij}
   \le 2B\sum_i(t_i-b_i^0)\xi_i
   \le8N^2\rho\eta .
\]
This proves \Cref{eq:small-excess} and hence \Cref{lem:variation} for signed flows.

\paragraph{The update and the guarantees.}
For a good $j$ held by $i$, compare to each retained competitor $k$ by taking $(l,v,R)=(k,i,a_{ij}/a_{kj})$ in \Cref{eq:comparison}. If $|y_{ij}|\ge\delta$, then $1/R\le 1/(1-\rho/(10^4N))\le1+2\rho/(10^4N)$, and the same $u^*$ is feasible. With the stated conventions for signed flows, \Cref{sec:update,sec:protect,sec:exact} then require two changes. For a good $j$ in the proof of \Cref{lem:comparison}, take $m_j=\max_i a_{ij}\gamma_i$ over the retained pairs. We still have $Bp_jm_j=\min_i\omega_i c_{ij}$ since $p_j<0$, and the same argument applies to this maximum. In \Cref{sec:exact}, use $-Y_e(q)$ instead of $Y_e(q)$ for the endpoint of an edge $e$ at a good. All bounds in these sections hold for prices of either sign, without any bound on the sum of the absolute prices. This gives EF, PO and the core. To compute the prices of \Cref{sec:near}, reverse the potential inequalities on goods, or equivalently use $\xi_k-\xi_i\le\log(a_{kj}/a_{ij})$ for a holder $k$ and a retained competitor $i$. The proof by weighted cost applies to signed payments and still gives positive net earnings within the required tolerance. The operation count for finding reference prices is polynomial in the input length and $1/\varepsilon$. All subsequent steps use $\operatorname{poly}(n,m,1/\varepsilon)$ operations. This proves the negative case of the first assertion and part~(ii) of \Cref{thm:mixed}.

\subsection{Approximate efficiency in negative instances}\label{sec:mixed-apx}

We now give a different algorithm for the last part of \Cref{thm:mixed}. It finds an EF allocation \(x\) with positive individual costs such that every Pareto improvement \(y\) satisfies
\begin{equation}\label{eq:mixed-individual}
       c_i(x_i)\le(1+\varepsilon)c_i(y_i)\qquad(i\in[n]).
\end{equation}
We keep EF as a constraint in a linear program and use its dual multipliers to adjust the welfare weights. The difficulty is to bound the number of updates independently of the range of the input values. We first state two lemmas, proved in \Cref{app:mixed-bounds}, that let us count the updates using the payments at the initial weights.

\paragraph{Earnings and weights.}
At \(w>0\), an allocation \(z\) on tight pairs has net earnings \(b_i=w_i c_i(z_i)\). Call \(w\) normalized if \(H(w)=n\). Set
\[
 \begin{gathered}
 Q=100N,\quad \delta=Q^{-20},\quad \gamma=\frac{\varepsilon\delta}{4n},
 \quad h=\gamma Q^{-40},\quad \xi=h^6,\\
 T=(8N)^8(1+\lceil\log_2(1/h)\rceil)^2,\quad
 \kappa=\xi(16T)^{-n}.
 \end{gathered}
\]
The integer in the definition of \(T\) can be found by repeated doubling.

\begin{lemma}\label{lem:mixed-prep}
Given normalized weights \(w\) and a tight allocation with nonnegative earnings, we can find weights \(0<\widehat w\le w\) and a tight allocation at \(\widehat w\) with \(n-\xi\le H(\widehat w)\le n\) and all earnings at least \(\kappa\). This takes \(\mathrm{poly}(n,m,1+\log(1/h))\) arithmetic operations and comparisons.
\end{lemma}

We initialize by maximizing \(H(w)\) over the nonnegative weights summing to \(n\). As above, duality gives a tight allocation, now with all costs equal to the positive optimum divided by \(n\). Normalize, apply \Cref{lem:mixed-prep}, and normalize again. Denote these initial weights by \(w^0\), and the resulting tight allocation by \(z^0\). Each iteration starts with normalized weights \(w\) and a tight allocation \(z\) with all earnings at least \(\kappa\).

\begin{lemma}\label{lem:mixed-intervals}
Fix any finite sequence of iterates starting at \(w^0\). Write \(R_*=\max_{w,i}(\log(w_i/w^0_i))_+\), where \(t_+=\max\{0,t\}\). For each agent, all her weights lie in the union of at most \(L=(nm+1)(N+nm)\) intervals, each with ratio of upper to lower endpoint at most \(4(N+2nm)ne^{R_*}/\kappa\).
\end{lemma}

\paragraph{The linear program.}
Write \(\widetilde c_{ij}=w_i c_{ij}\) for the weighted costs, and \(p_j=\min_i \widetilde c_{ij}\). We minimize
\begin{equation}\label{eq:mixed-ef-lp}
       \sum_i \widetilde c_i\cdot x_i+\tfrac12\sum_i(\delta-\widetilde c_i\cdot x_i)_+
             \qquad\text{over all EF allocations }x .
\end{equation}
Equal division is feasible. The second term discourages very small individual weighted costs. Linearize each positive part by an upper bound variable constrained to be nonnegative. The dual maximizes \(\sum_j q_j+\delta\sum_i\nu_i\) subject to
\[
   q_j\le(1+o_k-\nu_k)\widetilde c_{kj}-\sum_i\lambda_{ik}\widetilde c_{ij}
        ,\qquad
   o_k=\sum_i\lambda_{ki},\quad\lambda_{ik}\ge0,\quad
   \lambda_{ii}=0,\quad 0\le\nu_k\le\tfrac12 .
\]
The constraints hold for every agent and item. Here \(q_j\) is unrestricted, \(\lambda_{ik}\) is the multiplier of \(\widetilde c_i\cdot x_i\le \widetilde c_i\cdot x_k\), and \(\nu_i\) is the multiplier for the shortfall of agent \(i\). Among the dual optima minimize \(\sum_i o_i\). Put
\[
    r_i=o_i-\sum_k\lambda_{ki}-\nu_i,\qquad
    R=\max_i|r_i|,\qquad S=\sum_i\nu_i=-\sum_i r_i\le nR.
\]
The positive entries of \(\lambda\) form an acyclic digraph. Indeed, the matrix multiplying \(\widetilde c\) on the right of the dual inequalities has positive diagonal, off-diagonal entries \(-\lambda_{ik}\) in row \(k\), column \(i\), and column sums \(1-\nu_i\). On a directed cycle mix each row with its predecessor's row using the same small positive fraction. This preserves the column sums and the dual inequalities. The only new positive contribution off the diagonal occurs at an already strictly negative entry. Every affected diagonal decreases, contradicting minimality of \(\sum_i o_i\). A prefix of a topological order has no incoming flow and hence has outgoing flow at most \(nR+S\). Taking the prefix ending at \(i\) gives \(o_i\le2nR\).

On a tight pair \(kj\) the dual inequality gives \(q_j\le(1+r_k)p_j\), for either sign of \(p_j\). Average over the holders of each item in \(z\), writing \(t_j=p_j+\sum_k r_kp_j z_{kj}\). Since \Cref{eq:mixed-ef-lp} has value at least \(H(w)=n\), and the nonnegative earnings at \(z\) sum to \(n\),
\[
 n-\delta S\le\sum_jq_j\le\sum_jt_j\le n+nR,
 \qquad 0\le t_j-q_j\le2nR .
\]

\paragraph{Stopping test.}
If \(R\le\gamma\), return an optimal primal solution \(x\). Since each \(\nu_i\le n\gamma<1/2\), complementary slackness forces all shortfall variables to vanish. Thus \(\widetilde c_i\cdot x_i\ge\delta\) for every \(i\), and \(\sum_i \widetilde c_i\cdot x_i\le n+2n\gamma\). In any Pareto improvement \(y\), the decrease in each weighted cost is at most \(2n\gamma\), since their sum cannot fall below \(n\). Therefore \(c_i(y_i)\ge(1-\varepsilon/2)c_i(x_i)\), proving \Cref{eq:mixed-individual}.

\paragraph{Changing the weights.}
Otherwise put \(s=h/R,\ u_i=sr_i,\ y_i=(1+u_i)w_i\). Thus \(\norm{u}=h\), \(\sum_i u_i=-sS\), and \(s(1+o_k-\nu_k)\le h(1/\gamma+2n)\le1-h\). Since \(\widetilde c_{ij}\ge p_j\), we have
\[
  s(q_j-p_j)\le u_kp_j+s(1+o_k-\nu_k)(\widetilde c_{kj}-p_j)
                     \le (1+u_k)\widetilde c_{kj}-p_j .
\]
Minimizing over \(k\) and summing gives \(H(y)\ge n-\delta sS\). Testing \(y\) on \(z\) gives \(H(y)\le n(1+h)\). Write \(g=\Phi(y)-\Phi(w)\), where \(\Phi(w)=n\log H(w)-\sum_i\log w_i\). Then
\begin{equation}\label{eq:mixed-gain}
 (1-2\delta)sS+h^2/3\le g\le4nh,\qquad
             \bigl(-\log(H(y)/n)\bigr)_+\le4\delta g/n .
\end{equation}
Indeed, \(-\sum_i\log(1+u_i)\ge sS+\sum_i u_i^2/3\) and \(sS\le nh\).

Round \(1+u_i\) upwards to a dyadic \(\ell_i\) within \(\xi/(4n)\) by bisection in \([0,2]\). Maximize \(H(a)\) subject to \(0\le a_i\le\ell_iw_i\). The optimum is at least \(H(y)\), and the cap multipliers are the nonnegative costs of a tight allocation by duality. Normalize \(a\), apply \Cref{lem:mixed-prep}, and normalize again to obtain the next weights \(w'\) and tight allocation. Since \(a_i\le(1+\xi/n)y_i\), the maximization loses at most \(\xi\) in potential relative to \(y\), and preparation loses at most \(2\xi\). The potential is invariant under normalization. By \Cref{eq:mixed-gain},
\begin{equation}\label{eq:mixed-motion}
 \Phi(w')-\Phi(w)\ge g/2,\qquad
 w'_i\le w_i(1+u_i)e^\alpha,\qquad
 \alpha=4\delta g/n+4\xi/n\le 10\delta g/n .
\end{equation}
Here the three sources of possible upward motion beyond \(1+u_i\) are rounding, normalization of \(a\), and normalization after preparation.

\paragraph{Bounding increases relative to the initial weights.}
Set \(a_i=w_i/w^0_i\) and \(X_i=(\log a_i)_+\). For any \(k\), choose a bad \(j\) from which \(k\) earned at least \(\kappa/m\) in \(z^0\), possible since her initial net earnings were at least \(\kappa\). Thus \(w^0_i c_{ij}\ge w^0_k c_{kj}\ge\kappa/m\) for every \(i\). At the current weights the same bad satisfies
\[
   -R \widetilde c_{kj}-2nR\le(1-R)p_j-2nR\le q_j
                       \le(1+2nR)\widetilde c_{kj}-\lambda_{ik}\widetilde c_{ij}.
\]
The lower bound follows from \(q_j\ge t_j-2nR\) and \(0<p_j\le \widetilde c_{kj}\). The upper bound drops only nonpositive terms on this bad. Dividing by \(R w^0_k c_{kj}\) gives
\[
  \frac{\lambda_{ik}}{R}a_i\le(1/\gamma+2n+1)a_k+2nm/\kappa
    \le C\max\{1,a_k\},\qquad C=1/\gamma+2n+1+2nm/\kappa .
\]
Writing \(l=\lambda_{ik}/R\), for \(l>0\) we obtain \(l(X_i-X_k)\le l\log(C/l)\le2n\log C+1\), since \(l\le2n\). Sum over all ordered pairs and drop the nonpositive term \(-s\sum_i\nu_i X_i\) to obtain
\begin{equation}\label{eq:mixed-dot}
             X\cdot u\le h n^2(2n\log C+1).
\end{equation}

\paragraph{Counting iterations.}
In any finite run of \(M\) updates, write \(G\) for the sum of the gains \(g\), and define \(R_*\) as in \Cref{lem:mixed-intervals}, including the last weights. Put \(A=1+\log(16(N+2nm)n/\kappa)\). We claim that
\begin{equation}\label{eq:mixed-count}
              Mh^2/3\le G\le Q^{10}(A+R_*).
\end{equation}
The first inequality is \Cref{eq:mixed-gain}. For the second, extend the intervals in \Cref{lem:mixed-intervals} upwards by a factor of four and merge overlapping intervals. The sum of the logarithms of their endpoint ratios for each agent is at most \(L(A+R_*)\). A coordinate grows by at most a factor of two per step by \Cref{eq:mixed-motion}. Thus any change of merged interval is downwards, since each observed value in a merged interval is at most one quarter of its upper endpoint. There are at most \(nL\) such steps, each contributing at most \(4nh\) to \(G\). In each of the at most \(nL+1\) remaining runs, normalization implies that the total potential change is at most \(nL(A+R_*)\). Using \Cref{eq:mixed-motion} and \(L=(nm+1)(N+nm)\) gives the claim.

Initially \(X=0\). By \Cref{eq:mixed-motion} the next vector satisfies \(X'_i\le(X_i+u_i+\alpha)_+\). Squaring, using \(\alpha\le h\), and summing up to a time attaining \(R_*\) gives, by \Cref{eq:mixed-dot},
\[
 R_*^2\le \bigl(2hn^2(2n\log C+1)+4nh^2\bigr)M+20\delta R_*G .
\]
If \(R_*>A\) then \(G\le2Q^{10}R_*\) by \Cref{eq:mixed-count}, so the last term is at most \(R_*^2/4\). Substituting \(M\le3G/h^2\) bounds \(R_*\) by a polynomial in \(N,1/h,\log C\). The same bound follows for \(M\) in both cases since \(A\) and \(\log C\) are polynomially bounded in \(N,1+\log(1/h)\). Thus the algorithm terminates within the required number of operations. All logarithms of weights or costs are used only for the analysis.

\paragraph{Encoding lengths.}
Use optimal vertices in the initialization and in the maximization under the rounded caps. The latter dual feasible region has a fixed input matrix and right hand side, so each new supporting allocation has polynomial bit length independently of the caps. The linear programs of \Cref{eq:mixed-ef-lp} and the dual tie-breaking use polynomially many bits in the current data, and only the rounded multipliers are retained. As shown in \Cref{app:mixed-bounds}, preparation increases the bit length of a common denominator of the weights by at most a polynomial in the original input length and \(1/\varepsilon\). The same holds for multiplication by the dyadic factors and maximization under the rounded caps, since a primal vertex is a linear function of the caps with coefficients given by minors of a fixed input matrix. If the current denominator is \(D\) and \(D_0\) clears the input costs, normalization of a vector \(a\) can use the integer \(DD_0H(a)\) as denominator. Here \(H(a)\le2n\) by testing on the preceding tight allocation. The weights grow by at most a constant factor per iteration, so numerator lengths stay polynomial as well. This completes the proof of \Cref{thm:mixed}.

\section{Competitive Equilibrium with Equal Incomes}\label{sec:ceei}

This section proves \Cref{thm:ceei}. \Cref{sec:ceei-membership} shows that computing an exact CEEI, with or without the prices, belongs to CLS. \Cref{sec:ceei-overview} gives an overview of the hardness proof for an exact CEEI of chores, and \crefrange{sec:ceei-recovery}{sec:ceei-market} contain its details. \Cref{sec:ceei-precision} reduces computing an exact CEEI of chores to computing an approximate one. This reduction can change the allocation, and \Cref{sec:not-ceei} shows that this is sometimes necessary.

\subsection{Membership in CLS}\label{sec:ceei-membership}

If all items are chores with strictly positive costs, membership follows from the corresponding result for Fisher markets~\citep{CGMM21,CGMM22,FGHS23}. For mixed manna, we first determine by linear programming whether the instance is positive, null or negative. \Cref{thm:mixed}(i) handles positive and null instances. For a negative instance, we use the reduction in \Cref{sec:mixed-cls} with equal entitlements. It is not enough that the resulting allocation is EF and PO. We also need the exact payments, which the last linear program in that reduction recovers.

Specifically, \Cref{eq:mixed-cls-goal} with $s=1$ and $B_i=1/n$ gives an allocation $x$, weights $w_i>0$ and signed earnings prices $p$ such that $p\cdot x_i=1/n$ for all $i$ and $p_j\le w_ic_{ij}$ for all $i,j$, with equality whenever $x_{ij}>0$. Set $\pi=-np$ and $b=-1$. For every bundle $y\ge0$ with $\pi\cdot y\le b$, we have
\[
 w_i c_i(y)\ge p\cdot y\ge 1/n=p\cdot x_i=w_i c_i(x_i).
\]
Thus $x_i$ maximizes agent $i$'s utility. Any other maximizer satisfies all of these inequalities with equality, so it has the same expenditure as $x_i$. Hence $x_i$ also minimizes expenditure among maximizers, and $(x,\pi,b)$ is a CEEI. We restore the items set aside in \Cref{sec:model} at price zero, with common budget zero if all items were set aside. All numbers have polynomial bit length. Discarding the prices and the budget gives membership when only the allocation is to be computed.

\paragraph{Verification.}
Whether a given rational allocation $x$ is a CEEI allocation can be decided in polynomial time, so both problems belong to CLS even under the convention that solutions must be verifiable in polynomial time. For each $b\in\{-1,0,1\}$, we test the following linear conditions on $\pi$, which adapt the characterization of competitive equilibria by \citet{BMSY17}. If the prices and the budget are given, we fix them. First, consider an agent $i$ with $v_{ij}\le0$ for all $j$ and $v_i(x_i)=0$. For her, we require $b\ge0$, $\pi\cdot x_i=0$ and $\pi_j\ge0$ whenever $v_{ij}=0$. The last condition is necessary, since at a negative price for such an item her expenditure would be unbounded below among maximizers. Under it, the least expenditure among bundles of utility zero is zero and attained by the empty bundle, so the conditions are necessary and sufficient. For every other agent $i$, we require a scalar $t_i>0$ with
\[
 \pi\cdot x_i=b,\qquad \pi_j\ge t_i v_{ij}\ \text{for all }j,\qquad
 x_{ij}>0\ \Longrightarrow\ \pi_j=t_i v_{ij}.
\]
These conditions imply that $x_i$ maximizes her utility and that every maximizer spends exactly $b$. Conversely, the dual of utility maximization minimizes $b\lambda_i$ subject to $\lambda_i\ge0$ and $\lambda_i\pi_j\ge v_{ij}$ for all $j$. If an optimal $\lambda_i$ were zero, then $v_{ij}\le0$ for all $j$ and the maximum utility would be zero, which is the previous case. Hence $\lambda_i>0$, and complementary slackness gives the conditions with $t_i=1/\lambda_i$. To test whether all $t_i$ can be positive, we maximize a common lower bound on them, capped at one.

\subsection{Overview of the hardness proof}\label{sec:ceei-overview}

We prove hardness for chores with strictly positive costs, so all our instances are negative. Under the definition for mixed manna, a common budget of zero or one would let every agent afford the empty bundle, which she strictly prefers to performing any chore. Hence the budget is $-1$, and a CEEI consists of an allocation and earnings prices at which each agent earns one and performs only chores with the least cost per dollar.

We reduce from computing a Karush--Kuhn--Tucker (KKT) point of a quadratic function on a box, which is CLS-complete~\citep{FGHS24}. The reduction has two steps.
\begin{enumerate}[leftmargin=2em,nosep]
\item We reduce to computing a stationary point of $-\frac12\sum_v z_v^2+\sum_v a_vz_v$ subject to upper bounds on differences of coordinates and the normalization $\sum_v z_v=0$ (\Cref{lem:ceei-equal}). All squares have the \emph{same} coefficient.
\item We encode these difference constraints by the relative costs of the chores in an instance with equal incomes (\Cref{lem:ceei-market}).
\end{enumerate}

The second step adapts a reduction of \citet{KMN26}, in which the coefficients of the squares become the earning requirements. Equal incomes therefore require equal coefficients, and achieving them is the main difficulty. For the first step, we build on the idea of \citet{LMTYZ26} to represent a square by repeatedly taking shifted absolute values. If $|d|\le s$ and $d'=|d|-s/2$, then $|d'|\le s/2$ and $d^2=(d'+s/2)^2$. Up to a constant, $d^2$ is thus a linear function of $d'$ plus the square of a quantity that is only half as large. After $L$ repetitions, the remaining square is of order $4^{-L}$ and can be ignored.

We implement each repetition by two new coordinates $u',v'$ with difference $d'$. These coordinates contribute negative multiples of $(u')^2+(v')^2$ of their own. This sum depends on the difference and on the mean of $u'$ and $v'$, and neither dependence is wanted. We cancel the dependence on the differences by a second level of chains, each of which connects coordinates from two chains whose inputs are negatives of each other, up to a small error. The means of these pairs are therefore small, and so is the remaining effect. The same errors determine how small the means are, and we bound both simultaneously. The square of each coordinate $z_v$ has the coefficient $-m_v/2$ for a positive integer $m_v$ of polynomial value, so we can replace $z_v$ by $m_v$ copies with coefficient $-1/2$.

\paragraph{Conventions.}
The symbols in \crefrange{sec:ceei-recovery}{sec:ceei-market} are defined there and are independent of those in \Cref{sec:chores,sec:mixed}. For a differentiable function $F$ and a polyhedron $P$, a point $z\in P$ is \emph{stationary} for minimizing $F$ over $P$ if $\nabla F(z)\cdot(z'-z)\ge0$ for every $z'\in P$. We write inequality constraints with $\le$. By Farkas' lemma~\citep{Schrijver86}, $z$ is stationary if and only if $\nabla F(z)$, a nonnegative combination of the normals of the active inequalities and a linear combination of the normals of the equalities sum to zero. We call the coefficients in these combinations \emph{multipliers}. The function $F$ need not be convex. For linear constraints, stationary points are exactly KKT points.

\subsection{Recovering exact solutions}\label{sec:ceei-recovery}

Both steps of the reduction recover an exact solution from an approximate one. They use the following standard bound.

\begin{lemma}[Rational gap]\label{lem:ceei-gap}
Consider a finite list of rational affine equalities and inequalities in $b$ real variables. Let $D$ be the product of the denominators of all their coefficients and constants, let $J\ge D$ be a positive integer that bounds the absolute values of these numbers after multiplication by $D$, and set
\begin{equation}\label{eq:ceei-gap}
 \gamma=\frac{1}{2(b+1)!\,J^{b+1}} .
\end{equation}
If some point violates every row of a system selected from the list by at most $\gamma$, then the system has an exact solution.
\end{lemma}
\begin{proof}
Replace each equality by two inequalities. Minimize $t\ge0$ subject to the selected rows, where each row may be violated by at most $t$. Write the constraints with the variables unrestricted in sign. Removing linearly dependent columns of their coefficient matrix does not change the set of attainable left sides. Afterwards, the feasible region contains no line, since $t$ is constant along a line and the remaining columns are independent. The linear program is feasible and bounded below, so it has an optimal vertex. After multiplying the rows by $D$, Cramer's rule shows that the value of $t$ at this vertex has denominator at most $(b+1)!\,J^{b+1}$. As the optimum is at most $\gamma$, it is zero.
\end{proof}

For a list of polynomial size, we take the least possible $J$. Then $\gamma$ has polynomial bit length, and an exact solution can be computed by linear programming in polynomial time~\citep{Schrijver86}. The gap depends only on the list, so we can fix it before we know which rows are selected.

\paragraph{The box problem.}
Substituting $x=(y+\one)/2$ in the quadratic, symmetrizing its matrix and scaling the objective by a positive rational, we may state the problem of \citet{FGHS24} as follows. Given a rational symmetric $n\times n$ matrix $Q$ with $n\ge1$ and a rational vector $c$, compute a stationary point for minimizing
\begin{equation}\label{eq:ceei-box}
 f(y)=\tfrac12\, y^\top Qy+c\cdot y\quad\text{over }y\in[-1,1]^n,
 \qquad\text{where }\sum_{i,j}|Q_{ij}|+\sum_i|c_i|\le1 .
\end{equation}
Write $g=Qy+c$ for the gradient of $f$ at $y$. A point $y\in[-1,1]^n$ is stationary if and only if, for each $i$, one of the systems $(y_i=-1,\,g_i\ge0)$, $(y_i=1,\,g_i\le0)$ and $(g_i=0)$ holds. Let $\rho$ be the gap in \Cref{eq:ceei-gap} for the list of all rows of these systems and of the box.

\begin{lemma}\label{lem:ceei-box}
Given a rational point $y\in[-1,1]^n$ such that
\begin{equation}\label{eq:ceei-weak}
 g\cdot(y'-y)\ge-\rho^2\quad\text{for every }y'\in[-1,1]^n,
\end{equation}
we can compute a stationary point of \Cref{eq:ceei-box} in polynomial time.
\end{lemma}
\begin{proof}
If $g_i>\rho$, changing only the $i$th coordinate to $-1$ in \Cref{eq:ceei-weak} gives $y_i+1\le\rho$, and we select the system $(y_i=-1,\,g_i\ge0)$. If $g_i<-\rho$, we similarly get $1-y_i\le\rho$ and select $(y_i=1,\,g_i\le0)$. Otherwise we select $(g_i=0)$. We also select all constraints of the box. The point $y$ violates each selected row by at most $\rho$, and \Cref{lem:ceei-gap} applies.
\end{proof}

\paragraph{Difference constraints.}
Our intermediate problems have variables $z_v$ with positive integer \emph{multiplicities} $m_v$. They ask for a stationary point for minimizing
\begin{equation}\label{eq:ceei-inter}
 F(z)=-\tfrac12\sum_v m_v z_v^2+\sum_v a_vz_v\quad\text{subject to}\quad
 z_j-z_i\le b_{ij}\text{ for some pairs }(i,j),\quad \sum_v m_v z_v=0,
\end{equation}
where the data are rational and $\sum_v a_v=0$. We use two inequalities to require that two coordinates be equal. At a stationary point, the multiplier of the normalization $\sum_v m_vz_v=0$ is zero. To see this, sum the stationarity conditions over all coordinates. The coefficients $a_v$ sum to zero, as do the entries of the normal of each difference constraint, and the terms $-m_vz_v$ sum to zero by the normalization. We can therefore ignore this multiplier.

If all multiplicities are polynomially bounded, we can replace them by one. We replace $z_v$ by $m_v$ coordinates that are constrained to be equal, and assign the coefficient $a_v$ and the original constraints on $z_v$ to one of them. This gives a bijection between the feasible points that preserves the objective, so stationary points correspond to stationary points.

\subsection{Representing a square by a chain}\label{sec:ceei-chain}

We now define the chains used at both levels of the construction. Fix a length $L\ge1$ and a radius $R>0$, and let $s_k=R2^{-k}$ for $0\le k\le L$. The input is a pair $(u_0,v_0)$ of variables with $|u_0-v_0|\le R$. For each $k=1,\ldots,L$, we add an \emph{output pair} $(u_k,v_k)$. Write $d_k=u_k-v_k$ and $\mu_k=(u_k+v_k)/2$ for the difference and the mean of the $k$th pair. We impose
\begin{equation}\label{eq:ceei-fold}
 u_k\ge\max\{u_{k-1},v_{k-1}\}-\tfrac{s_k}2,\quad
 v_k\le\min\{u_{k-1},v_{k-1}\}+\tfrac{s_k}2\quad(1\le k\le L),\qquad
 d_L\le 2s_L .
\end{equation}
The maximum and the minimum stand for four difference constraints for each $k$. We call the last constraint the \emph{cap}.

The \emph{ideal} outputs satisfy the first two constraints with equality for every $k$. Then $d_k=|d_{k-1}|-s_k$ and $\mu_k=\mu_{k-1}$, and $|d_k|\le s_k$ by induction. The map from one ideal pair to the next is $1$-Lipschitz in the maximum norm and does not change if we swap the inputs. If we replace the input $(u,v)$ by $(-u,-v)$, the output changes from $(u',v')$ to $(-v',-u')$.

For arbitrary feasible outputs, let $\ell_k=d_k+s_k-|d_{k-1}|$. This is the sum of the slacks in the first two constraints in \Cref{eq:ceei-fold}, so $\ell_k\ge0$ and in particular $d_k\ge-s_k$. From $|d_{k-1}|\le d_k+s_k$ and the cap, backward induction gives $|d_k|\le s_k+s_L$ for $1\le k\le L$. Summing the definition of $\ell_k$ over $k$, and using that each slack moves the mean by half its amount, we get
\begin{equation}\label{eq:ceei-spread}
 \sum_{k=1}^L \ell_k\le d_L+\sum_{k=1}^L s_k\le R+s_L,\qquad
 |\mu_k-\mu_0|\le\tfrac12\sum_{j=1}^k\ell_j .
\end{equation}

Given weights $\omega_0,\ldots,\omega_L>0$, the chain adds to the objective the linear terms
\begin{equation}\label{eq:ceei-lin}
 \sum_{k=1}^L \frac{\omega_{k-1}s_k}{2}\,d_k .
\end{equation}
These terms are motivated by the identity $d_{k-1}^2=(d_k+s_k)^2$ for ideal outputs. Multiplying it by $\omega_{k-1}/4$ gives the $k$th term of \Cref{eq:ceei-lin} and leaves a square of the next difference, up to a constant. The purpose of the chain is to act on its input as the function $\frac{\omega_0}4(u_0-v_0)^2$ would. The next lemma shows that it does so approximately at every stationary point, even if the outputs are not ideal.

Write $\chi=(1,-1)$. At a stationary point with given multipliers, the \emph{input contribution} of the chain is the vector of the two components on $(u_0,v_0)$ of its four constraints for $k=1$, weighted by their multipliers. The gradient of $\frac{\omega_0}4(u_0-v_0)^2$ on this pair is $\frac{\omega_0}2d_0\chi$.

\begin{lemma}[Chain]\label{lem:ceei-fold}
Consider a stationary point of a problem that contains the chain. For each $k\ge1$, write the sum of all gradient and multiplier contributions to the $k$th output pair, other than those of \Cref{eq:ceei-lin} and of the chain's own constraints, as
\[
 -\frac{\omega_k-\omega_{k-1}}2\, d_k\chi + e_k .
\]
Set $E=2\omega_Ls_L+\sum_{k=1}^L\|e_k\|_1$ and $\omega_*=\min_{0\le k<L}\omega_k$. Then the input contribution of the chain differs from $\frac{\omega_0}2d_0\chi$ by at most $E$ in $\|\cdot\|_1$. Moreover, $\ell_k\le 2E/\omega_*$ for every $k$, and each output pair differs from the ideal pair for the same input by at most $2LE/\omega_*$ in each coordinate.
\end{lemma}

\begin{proof}
For $k<L$, let $G_k$ be the contribution to the $k$th pair of the constraints in \Cref{eq:ceei-fold} that define the $(k+1)$st pair. Let $G_L$ be the multiplier of the cap times $\chi$. We show by backward induction that $G_k$ can be written as
\begin{equation}\label{eq:ceei-invariant}
 G_k=\frac{\omega_kd_k}2\chi+\lambda_k\chi+r_k,\quad\text{where}\quad
 \|r_k\|_1\le 2\omega_Ls_L+\sum_{j>k}\|e_j\|_1,\quad
 \lambda_k\ge0,\quad \lambda_k>0\ \Longrightarrow\ d_k>s_k .
\end{equation}
For $k=L$, let $\lambda_L$ be the multiplier of the cap and let $r_L=-\frac{\omega_Ld_L}2\chi$. The bound on $r_L$ follows from $-s_L\le d_L\le 2s_L$, and a positive multiplier requires $d_L=2s_L$.

\emph{One step.} Suppose that \Cref{eq:ceei-invariant} holds for some $k\ge1$. Together with \Cref{eq:ceei-lin}, all contributions to the $k$th pair other than those of the four constraints that define it sum to
\[
 (\alpha+\lambda_k)\chi+e,\qquad\text{where}\qquad
 \alpha=\frac{\omega_{k-1}}2(d_k+s_k)\quad\text{and}\quad e=(e',e'')=e_k+r_k .
\]
Let $\beta=\frac{\omega_{k-1}}2|d_{k-1}|$, so that $\alpha-\beta=\frac{\omega_{k-1}}2\ell_k\ge0$. Let $A$ be the sum of the two multipliers for the lower bounds on $u_k$ and let $B$ be that for the upper bounds on $v_k$. The four constraints contribute $(-A,B)$ to the $k$th pair, so stationarity gives
\[
 A=\alpha+\lambda_k+e',\qquad B=\alpha+\lambda_k-e''.
\]
If $d_{k-1}\ne0$, complementary slackness implies that they contribute $A$ to the larger and $-B$ to the smaller coordinate of the preceding pair, where the desired contributions are $\beta$ and $-\beta$. If $d_{k-1}=0$, the desired contributions are zero, and $A$ and $-B$ can each be split arbitrarily between the two coordinates. We distinguish two cases.

\emph{Case 1: neither $u_k$ nor $v_k$ has slack.} Then $\ell_k=0$ and $\alpha=\beta$. If $d_{k-1}\ne0$, the contribution to the preceding pair is the desired one, plus $\lambda_k$ on the larger and $-\lambda_k$ on the smaller coordinate, plus an error of norm at most $\|e\|_1$. If $\lambda_k>0$, then $|d_{k-1}|=d_k+s_k>2s_k=s_{k-1}$. Since $d_{k-1}\ge-s_{k-1}$, we get $d_{k-1}>s_{k-1}$. The larger coordinate is therefore the first one, and we can take $\lambda_{k-1}=\lambda_k$. If $d_{k-1}=0$, then $d_k=-s_k$, so $\alpha=\beta=\lambda_k=0$ and the contribution has norm at most $A+B\le\|e\|_1$. We take $\lambda_{k-1}=0$.

\emph{Case 2: $u_k$ or $v_k$ has slack.} We take $\lambda_{k-1}=0$. If $u_k$ has slack, then $A=0$ and hence $\alpha+\lambda_k=|e'|$. For $d_{k-1}\ne0$, the contribution differs from the desired one by
\[
 \beta+|B-\beta|\le \beta+(\alpha+\lambda_k-\beta)+|e''|=\|e\|_1 .
\]
For $d_{k-1}=0$, we have $\beta=0$, and the contribution has norm $B$, which satisfies the same bound. If $v_k$ has slack, then $B=0$ and $\alpha+\lambda_k=|e''|$, and the same argument with $A$ in place of $B$ gives the same bound. In both situations, $\frac{\omega_{k-1}}2\ell_k=\alpha-\beta\le\alpha+\lambda_k\le\|e\|_1\le E$.

Since $\|e\|_1\le\|e_k\|_1+\|r_k\|_1$, this proves \Cref{eq:ceei-invariant} for $k-1$. For $k=0$, we have $\lambda_0=0$, since $d_0\le R=s_0$. This gives the claim on the input contribution. The bound on $\ell_k$ is trivial in Case~1 and was shown in Case~2. Finally, each output pair differs by at most $\ell_k$ in each coordinate from the ideal output for the actual preceding pair. Since the ideal steps are $1$-Lipschitz, these errors add up to at most $\sum_k\ell_k\le2LE/\omega_*$.
\end{proof}

\subsection{Constructing a problem with equal coefficients}\label{sec:ceei-build}

The first step of the reduction is summarized by the following lemma, which we prove in this and the next subsection.

\begin{lemma}[Equal coefficients]\label{lem:ceei-equal}
Given an instance of \Cref{eq:ceei-box}, we can construct in polynomial time an instance of \Cref{eq:ceei-inter} with $m_v=1$ for all $v$ such that a stationary point of \Cref{eq:ceei-box} can be computed in polynomial time from every rational stationary point of the constructed instance. The feasible region of this instance is nonempty, and any two coordinates of a feasible point differ by at most $100$.
\end{lemma}

Let $q=n+1$, let $\rho$ be as in \Cref{sec:ceei-recovery}, and define
\begin{equation}\label{eq:ceei-params}
 \epsilon=2^{-L},\qquad V=64L^2,\qquad W=1024q^2L^2V,\qquad M=(q-1)W,
\end{equation}
where $L\ge1$ is the least integer with $320q^2W\epsilon\le\rho^2$. Since $W=65536q^2L^4$ and $\log(1/\rho)$ is polynomial in the input length, so is $L$. Here $\epsilon$ measures only the accuracy within the construction. The CEEI that we construct has exactly equal earnings.

\paragraph{Main variables.}
For each $0\le i\le n$, we use two variables $z_i^+$ and $z_i^-$ of multiplicity $M$. We write
\[
 z_i^\sigma=h_i+\sigma y_i\qquad(\sigma\in\{+1,-1\}),
\]
where $h_i$ and $y_i$ are shorthand for the mean and half the difference of the two variables. The values $y_1,\ldots,y_n$ represent the variables of the box problem, and the variables with $i=0$ serve as a reference. We impose $z_0^+=z_0^-$, so that $y_0=0$, and
\begin{equation}\label{eq:ceei-mainbox}
 |z_i^\sigma-z_0^+|\le1\qquad (1\le i\le n,\ \sigma\in\{+1,-1\}),
\end{equation}
which is equivalent to $|h_i-h_0|+|y_i|\le1$. We include the linear terms $\sum_{i=1}^n c_i y_i$ in the objective.

\paragraph{Primary chains.}
For all $0\le i<j\le n$ and all signs $\sigma,\tau$, we add a \emph{primary chain} with input $(z_i^\sigma,z_j^\tau)$, length $L$ and radius $2$. All its weights $\omega_0,\ldots,\omega_L$ are equal to
\begin{equation}\label{eq:ceei-weights}
 w_{ij}^{\sigma\tau}=
 \begin{cases}
 W-\sigma\tau Q_{ij}/2& \text{if } i>0,\\
 W+Q_{jj}/2& \text{if } i=0 ,
 \end{cases}
\end{equation}
and each of its output variables has multiplicity $V$. The weights lie in $[W/2,2W]$ and appear only in linear terms. By \Cref{lem:ceei-fold}, the chain is meant to act on its input as
\begin{equation}\label{eq:ceei-desired}
 \frac{w_{ij}^{\sigma\tau}}4(z_i^\sigma-z_j^\tau)^2
\end{equation}
would. We do not add \Cref{eq:ceei-desired} itself to the objective.

\paragraph{Secondary chains.}
We match the primary chain for $(i,j,\sigma,\tau)$ with that for $(i,j,-\sigma,-\tau)$. For each pair of matched chains and each $k=1,\ldots,L$, let $(u_k,v_k)$ and $(\tilde u_k,\tilde v_k)$ be their $k$th output pairs. We add two \emph{secondary chains} with inputs
\begin{equation}\label{eq:ceei-cross}
 (u_k,\tilde v_k)\qquad\text{and}\qquad (v_k,\tilde u_k),
\end{equation}
length $L$, radius $8$ and weights $\omega_j=V+j$ for $0\le j\le L$. Their output variables have multiplicity one. This completes the construction of an instance of \Cref{eq:ceei-inter}. All linear terms are multiples of differences of two variables, so $\sum_v a_v=0$.

\paragraph{Feasibility and boundedness.}
Setting all main variables to zero, using ideal outputs for the primary and then for the secondary chains, and translating all variables by a common constant to satisfy the normalization gives a feasible point. Now consider any feasible point. The two inputs of a primary chain differ by at most $2$, and their mean is within $1$ of $z_0^+$. By \Cref{eq:ceei-spread}, the mean of each output pair is within $3/2$ of the mean of the input, and each output is within $1$ of the mean of its pair. Thus every output of a primary chain is within $7/2$ of $z_0^+$, and the inputs of each secondary chain differ by at most $7$, which is less than the radius $8$. Similarly, the means of the output pairs of a secondary chain are within $6$ of the mean of its input, and each output is within $4$ of the mean of its pair. Hence all variables are within $27/2$ of $z_0^+$, and any two of them differ by at most $27$.

\paragraph{Size.}
There are $2q$ main variables, $O(q^2L)$ outputs of primary chains and $O(q^2L^2)$ outputs of secondary chains. After replacing multiplicities by copies as in \Cref{sec:ceei-recovery}, the number of variables is $O(qM+q^2LV+q^2L^2)$, which is polynomial in the input length. All coefficients and bounds have polynomial bit length.

\subsection{Analyzing every stationary point}\label{sec:ceei-proof}

To complete the proof of \Cref{lem:ceei-equal}, we show that the main variables of every stationary point satisfy \Cref{eq:ceei-weak}. Fix a stationary point of the constructed instance with its multipliers, and let $H=\max_{0\le i\le n}|h_i|$. Let $E_p$ be the largest value of $E$ in \Cref{lem:ceei-fold} over all primary chains.

\paragraph{Secondary chains.}
Consider a secondary chain with input $(a,a')$ of mean $\mu=(a+a')/2$, and let $E_s$ be its value of $E$ in \Cref{lem:ceei-fold}. The $k$th output pair has quadratic terms with gradient
\[
 (-u_k,-v_k)=-\tfrac12 d_k\chi-\mu_k(1,1).
\]
Since $\omega_k-\omega_{k-1}=1$, the lemma applies with $e_k=-\mu_k(1,1)$. The ideal outputs all have mean $\mu$, so the lemma also gives $|\mu_k|\le|\mu|+2LE_s/V$. As $s_L=8\epsilon$ and $L\le V$, it follows that
\[
 E_s\le32V\epsilon+2L\left(|\mu|+\frac{2LE_s}V\right)=32V\epsilon+2L|\mu|+\frac{E_s}{16},
 \qquad\text{and hence}\qquad E_s\le64V\epsilon+4L|\mu| .
\]
The input contribution of the chain is therefore within $E_s$ of $\frac V2(a-a')\chi$ in $\|\cdot\|_1$. The inputs are outputs of primary chains and have multiplicity $V$, so their own quadratic terms have gradient $(-Va,-Va')=-\frac V2(a-a')\chi-V\mu(1,1)$. The dependence on the difference cancels, and the sum is within $E_s$ of $-V\mu(1,1)$. By $4L\le V$, each of its components has absolute value at most
\begin{equation}\label{eq:ceei-resid}
 2V|\mu|+64V\epsilon .
\end{equation}
Every output variable of a primary chain is an input of exactly one secondary chain.

\paragraph{Primary chains.}
The weights of a primary chain are all equal, so \Cref{lem:ceei-fold} applies with $e_k$ consisting of the two sums just bounded for the variables of its $k$th output pair. Since $\omega_*\ge W/2$, each output differs from its ideal value by at most $4LE_p/W$.

We next bound the means $\mu$ of the inputs in \Cref{eq:ceei-cross}. Since $z_i^++z_i^-=2h_i$, the input of a primary chain differs by at most $2H$ in each coordinate from the negative of the input of the chain matched with it. By the properties of ideal steps in \Cref{sec:ceei-chain}, negating the input of a chain changes its ideal output from $(u_k,v_k)$ to $(-v_k,-u_k)$. Hence the ideal values of $u_k$ and $-\tilde v_k$ differ by at most $2H$, as do those of $v_k$ and $-\tilde u_k$. Accounting for the errors of the actual outputs, the mean of each pair in \Cref{eq:ceei-cross} satisfies
\begin{equation}\label{eq:ceei-means}
 |\mu|\le H+4LE_p/W .
\end{equation}
For a primary chain, $2\omega_Ls_L\le8W\epsilon$. Adding two terms bounded by \Cref{eq:ceei-resid} for each $k$, we obtain
\[
 E_p\le 8W\epsilon+4LV\left(H+\frac{4LE_p}W\right)+128LV\epsilon .
\]
Since $16L^2V/W\le1/2$ and $128LV\le2W$, this implies
\begin{equation}\label{eq:ceei-B}
 E_p\le 20W\epsilon+8LVH .
\end{equation}

There are $4\binom q2\le2q^2$ primary chains. By \Cref{lem:ceei-fold}, their input contributions to the $2q$ main variables sum to the gradient of the sum of the terms in \Cref{eq:ceei-desired} plus an error vector $r$ with
\begin{equation}\label{eq:ceei-D}
 \|r\|_1\le \Delta,\qquad\text{where}\qquad
 \Delta= 2q^2 E_p\le40q^2W\epsilon+16q^2LVH .
\end{equation}

\paragraph{The resulting function of the main variables.}
On the subspace $y_0=0$, the quadratic and linear terms of the main variables together with all terms in \Cref{eq:ceei-desired} sum to
\begin{equation}\label{eq:ceei-effective}
 P(h,y)= f(y)+W\left(\sum_{i=0}^n h_i^2-\Big(\sum_{i=0}^n h_i\Big)^2\right)
             +\tfrac12\sum_{i=1}^n Q_{ii}(h_i-h_0)^2 .
\end{equation}
To verify this, first replace all weights by $W$. The four terms in \Cref{eq:ceei-desired} for $i<j$ then sum to $W((h_i-h_j)^2+y_i^2+y_j^2)$. The quadratic terms of the main variables are $-M\sum_i(h_i^2+y_i^2)$. Since $M=(q-1)W$ and $\sum_{i<j}(h_i-h_j)^2=q\sum_i h_i^2-(\sum_i h_i)^2$, the terms in $y$ cancel and those in $h$ give the second term of \Cref{eq:ceei-effective}. The remaining parts of the weights in \Cref{eq:ceei-weights} contribute $Q_{ij}y_i y_j$ for $0<i<j$, and $\frac12Q_{jj}((h_j-h_0)^2+y_j^2)$ for $i=0$. Together with the linear terms $\sum_i c_iy_i$, they give the other two terms.

At the stationary point, the gradient of $P$ with respect to the main variables, the error $r$ and the multiplier contributions of the constraints among the main variables sum to zero. Hence for every $(h',y')$ with $y_0'=0$ that satisfies \Cref{eq:ceei-mainbox}, and for the corresponding values $z_i^{\prime\sigma}=h'_i+\sigma y'_i$, we have
\begin{equation}\label{eq:ceei-vi}
 \nabla P(h,y)\cdot(h'-h,y'-y)+r\cdot(z'-z)\ge0 .
\end{equation}
This does not require that the main variables can be moved in this direction while the outputs of the chains stay fixed.

\paragraph{Bounding the means.}
Let $S=\sum_i h_i$. Increasing or decreasing all $h_i$ by the same amount in \Cref{eq:ceei-vi} gives $2W(q-1)|S|\le \Delta$. Next, set $h'=0$ and $y'=y$, which is feasible since $|y_i|\le1$. Using $\sum_i|Q_{ii}|\le1$, $|S|\le qH$ and $q\le2(q-1)$, we get
\[
 2WH^2\le 2W\sum_i h_i^2
 \le 2WS^2+4H^2+\Delta H\le4H^2+3\Delta H .
\]
As $W\ge4$, this implies $H\le3\Delta/W$. Substituting into \Cref{eq:ceei-D} and using $48q^2LV/W\le1/2$ gives
\begin{equation}\label{eq:ceei-finalD}
 \Delta\le80q^2W\epsilon .
\end{equation}

\paragraph{Recovering a solution of the box problem.}
Let $\bar h=S/q$. In \Cref{eq:ceei-vi}, set $h'_i=\bar h$ for all $i$ and take any $y'\in[-1,1]^n$. The change in $h$ contributes
\[
 -2W\sum_i(h_i-\bar h)^2-\sum_{i=1}^n Q_{ii}(h_i-h_0)^2\le0 ,
\]
since $(h_i-h_0)^2\le2\sum_j(h_j-\bar h)^2$ and $\sum_i|Q_{ii}|\le1$. All $h_i$ are within $1$ of $h_0$, so $|h_i-\bar h|\le2$ and $\norm{z'-z}\le4$. The gradient of $P$ with respect to $y$ is $g=Qy+c$. Therefore, \Cref{eq:ceei-finalD} and the choice of $L$ give
\[
 g\cdot(y'-y)\ge-4\Delta\ge-320q^2W\epsilon\ge-\rho^2 .
\]
Thus $(y_1,\ldots,y_n)$ satisfies \Cref{eq:ceei-weak}, and \Cref{lem:ceei-box} yields a stationary point of \Cref{eq:ceei-box}. This completes the proof of \Cref{lem:ceei-equal}.

\subsection{From equal coefficients to equal incomes}\label{sec:ceei-market}

The second step of the reduction adapts the construction of \citet{KMN26} for difference constraints.

\begin{lemma}[Equal incomes]\label{lem:ceei-market}
Given an instance of \Cref{eq:ceei-inter} as in \Cref{lem:ceei-equal}, with $N$ variables, we can construct in polynomial time an instance with $N$ agents, $N$ chores and strictly positive rational costs such that a rational stationary point of \Cref{eq:ceei-inter} can be computed in polynomial time from every CEEI allocation of the constructed instance. All these allocations are rational and have polynomial bit length.
\end{lemma}

In this subsection, $d_{ij}$ denotes the cost of agent $i$ for chore $j$, and $X$ denotes an allocation. We normalize earnings prices so that they sum to $N$. As discussed in \Cref{sec:ceei-overview}, a CEEI consists of prices $p_j>0$ and an allocation $X$ with
\begin{equation}\label{eq:ceei-ce}
 \sum_i X_{ij}=1,\qquad \sum_j p_jX_{ij}=1,\qquad
 X_{ij}>0\ \Longrightarrow\ \frac{d_{ij}}{p_j}=\min_k\frac{d_{ik}}{p_k}
\end{equation}
for all $i,j$. The prices are positive, since no agent would perform a chore with a nonpositive price.

\paragraph{Eliminating the linear terms.}
We have $N\ge2$, and any two coordinates of a feasible point of \Cref{eq:ceei-inter} differ by at most $100$. We may therefore assume that there is exactly one constraint $z_j-z_i\le b_{ij}$ for every ordered pair $i\ne j$, by keeping the strongest one for each pair and adding $z_j-z_i\le100$ where none is given. This does not change the feasible region and hence preserves the stationary points. We substitute $v_i=z_i-a_i$. Since $\sum_i a_i=0$, the problem becomes, up to a constant in the objective, that of minimizing
\begin{equation}\label{eq:ceei-pure}
 -\tfrac12\sum_{i=1}^N v_i^2\quad\text{subject to}\quad \sum_i v_i=0,\quad
 v_j-v_i\le C_{ij}\ (i\ne j),\quad\text{where } C_{ij}=b_{ij}-a_j+a_i .
\end{equation}
For a set $T$ of ordered pairs of distinct indices, consider the linear system in $v$ and $\nu$ given by
\begin{align}
 &\sum_i v_i=0,\qquad v_j-v_i\le C_{ij}\ (i\ne j),\qquad
 v_j-v_i=C_{ij}\ ((i,j)\in T),\nonumber\\
 &\nu_{ij}\ge0\ (i\ne j),\qquad \nu_{ij}=0\ (i\ne j,\ (i,j)\notin T),\qquad
 v_i=\sum_{j\ne i}(\nu_{ji}-\nu_{ij})\ (1\le i\le N).\label{eq:ceei-support}
\end{align}
For every solution, $v$ is a stationary point of \Cref{eq:ceei-pure} with multipliers $\nu$. Let $\gamma$ be the gap in \Cref{eq:ceei-gap} for the list of all rows that occur in these systems for some $T$. This list has size $O(N^2)$. Set
\[
 C=\max\Big\{1,\max_{i\ne j}|C_{ij}|\Big\},\qquad
 \sigma=\gamma/4,\qquad \delta=\frac{\sigma}{128NC^2}.
\]
These numbers have polynomial bit length.

\paragraph{The instance.}
There are $N$ agents and $N$ chores. We set $d_{ii}=1$ for all $i$ and choose the other costs of the form
\begin{equation}\label{eq:ceei-market}
 d_{ij}=1+\delta(C_{ij}+\sigma+\theta_{ij}),\qquad\text{where}\qquad
 0\le\theta_{ij}\le\sigma/4\qquad(i\ne j).
\end{equation}
All costs are positive, since $|d_{ij}-1|\le2\delta C\le1/2$. A stationary point can be recovered for every choice of $\theta$ in this range. The following choice additionally ensures that every CEEI allocation is rational and has polynomial bit length. Like the perturbation of \citet{DGM16} for markets with goods, which uses powers of distinct primes, it breaks equalities between alternating products around cycles. Let $\bar d_{ij}=1+\delta(C_{ij}+\sigma)$, and number the $K=N(N-1)$ ordered pairs of distinct indices by distinct integers $t_{ij}\in\{1,\ldots,K\}$. Let $\Pi$ be the product of $K!$, $\lceil8/(\delta\sigma)\rceil$ and the numerators and denominators of all $\bar d_{ij}$, and set
\[
 d_{ij}=\bar d_{ij}\left(1+\frac1{\Pi t_{ij}}\right)\qquad(i\ne j).
\]
As $\bar d_{ij}<2$ and $\Pi\ge8/(\delta\sigma)$, this is of the form in \Cref{eq:ceei-market}. The bit length of $\Pi$ is polynomial. The integers $\Pi t+1$ for $1\le t\le K$ are coprime to $\Pi$, and hence to $1,\ldots,K$ and to the numerators and denominators of all $\bar d_{ij}$. They are also pairwise coprime, since a common prime factor of two of them would divide the difference of the two values of $t$ and thus $\Pi$.

\paragraph{Prices are close to one.}
Consider any CEEI allocation $X$ with prices $p$. We can compute $p$ from $X$, as shown by \citet{BMSY19} and \citet{BS24}. Indeed, by \Cref{eq:ceei-ce}, the total cost $D_i=\sum_j d_{ij}X_{ij}$ of agent $i$ is positive and equals $\min_jd_{ij}/p_j$. Thus $p_j\le d_{ij}/D_i$ for all $i$, with equality if agent $i$ performs a positive amount of chore $j$. This gives $p_j=\min_i d_{ij}/D_i$.

An agent who performs a chore with the lowest price weakly prefers it, per dollar earned, to a chore with the highest price. The ratio of the lowest to the highest price is therefore at least $(1-2\delta C)/(1+2\delta C)$. Since the average price is one and $2\delta C\le1/2$, we get $|p_i-1|\le8\delta C$ for every $i$. Hence $(C_{ij}+\sigma+\theta_{ij})p_i-C_{ij}$ differs from $\sigma+\theta_{ij}$ by at most $16\delta C^2\le\sigma/8$, and so
\begin{equation}\label{eq:ceei-margin}
 \frac{\sigma}{2}\ \le\
 (C_{ij}+\sigma+\theta_{ij})p_i-C_{ij}
 \ \le\ 2\sigma\qquad(i\ne j).
\end{equation}

\paragraph{Every agent performs her own chore.}
Let $f_{ij}=p_jX_{ij}$ be the amount that agent $i$ earns from chore $j$. Then $\sum_jf_{ij}=1$ for every $i$ and $\sum_if_{ij}=p_j$ for every $j$. Consider the directed graph on $[N]$ with an edge from $i$ to $j$ whenever $i\ne j$ and $f_{ij}>0$. For each edge, comparing chore $j$ with chore $i$ for agent $i$ gives $p_j\ge d_{ij}p_i$, and by \Cref{eq:ceei-margin},
\[
 \frac{p_j-p_i}{\delta}\ge (C_{ij}+\sigma+\theta_{ij})p_i\ge C_{ij}+\frac{\sigma}2 .
\]
This graph has no directed cycle. Summing over the edges of a cycle, the left sides would add up to zero, whereas the values $C_{ij}$ have a nonnegative sum because \Cref{eq:ceei-pure} is feasible.

The outflow $\sum_{j\ne i}f_{ij}$ of a vertex $i$ minus its inflow $\sum_{j\ne i}f_{ji}$ is $1-p_i$. Order the vertices topologically and consider the set of all vertices up to and including $i$. No edge enters this set, and all edges leaving $i$ leave the set. The outflow of $i$ is therefore at most the sum of $1-p_k$ over the vertices $k$ in this set, which is at most $8N\delta C<1$. Since agent $i$ earns one in total, $f_{ii}>0$.

\paragraph{Recovering a stationary point.}
As every agent $i$ performs chore $i$, we have $p_j\le d_{ij}p_i$ for all $j$, with equality whenever $f_{ij}>0$. Set
\[
 \widehat v_i=\frac{p_i-1}\delta,\qquad
 \widehat\nu_{ij}=\frac{f_{ij}}\delta\ (i\ne j),\qquad
 T=\{(i,j): i\ne j,\ f_{ij}>0\}.
\]
Then $\sum_i\widehat v_i=0$, and the second line of \Cref{eq:ceei-support} holds exactly, since the inflow minus the outflow of $i$ is $p_i-1$. By \Cref{eq:ceei-margin}, the constraints $v_j-v_i\le C_{ij}$ are violated by at most $2\sigma$, and the equalities for $T$ hold up to an error of at most $2\sigma$. Since $2\sigma<\gamma$, \Cref{lem:ceei-gap} shows that the system has an exact solution, which we compute by linear programming. Setting $z_i=v_i+a_i$ gives a stationary point of \Cref{eq:ceei-inter}.

\paragraph{Bit length.}
Consider the bipartite graph between agents and chores with an edge whenever $X_{ij}>0$. By \Cref{eq:ceei-ce}, $d_{ij}=D_ip_j$ on every edge. Suppose that this graph contains a cycle. Taking the edges of the cycle alternately, the product of the costs on every other edge equals the product on the remaining edges. The cycle contains an edge with $i\ne j$, since the edges with $i=j$ form a matching. By the choice of $\Pi$, a prime factor of $\Pi t_{ij}+1$ divides neither the numerator nor the denominator of any other cost on the cycle, so it appears on only one side of the equality. This is a contradiction, and hence the graph is a forest. More generally, the graph is a forest for every PO allocation unless such an equality holds~\citep{BMSY19,BS24}.

Within a tree of this forest, the ratio of any two prices is a product of at most $2N$ costs and inverses of costs. The prices in the tree sum to its number of agents, since each of these agents earns one. This determines all prices, which are thus rational and have polynomial bit length. The amounts $f_{ij}$ are then determined by removing leaves one at a time. Each of them is, up to its sign, the difference between a number of agents and a sum of prices. Hence they and the fractions $X_{ij}=f_{ij}/p_j$ are rational and have polynomial bit length. This completes the proof of \Cref{lem:ceei-market}.

\begin{proof}[Proof of \Cref{thm:ceei} for an exact CEEI]
Membership was shown in \Cref{sec:ceei-membership}. For hardness, we apply \Cref{lem:ceei-equal,lem:ceei-market} to an instance of \Cref{eq:ceei-box}. The constructed chores instance has a CEEI~\citep{SS75,Mas92}. From any CEEI allocation, \Cref{lem:ceei-market} gives a rational stationary point of the instance of \Cref{eq:ceei-inter}, and \Cref{lem:ceei-equal} gives a stationary point of \Cref{eq:ceei-box}. This uses only the allocation, so hardness holds whether or not the prices are to be computed. Since chores are a special case of mixed manna, it holds for both.

\end{proof}

\subsection{From an approximate to an exact CEEI}\label{sec:ceei-precision}

We now show that a sufficiently accurate approximate CEEI for chores reveals an exact one. Consider an instance with strictly positive costs $c_{ij}=a_{ij}/b_{ij}$, where $a_{ij}$ and $b_{ij}$ are positive integers. Set
\[
 \Delta=m(n+1)^m(m+1)^{2n}\prod_{i,j}(a_{ij}+b_{ij}),\qquad
 k=\lceil\log_2(2\Delta)\rceil,\qquad \varepsilon=2^{-k}.
\]
Both $\Delta$ and $k$ can be computed in polynomial time, and $k$ is linear in the bit length of the costs, since $m\log(n+1)+n\log(m+1)=O(nm)$.

\begin{lemma}[Recovering an exact CEEI]\label{lem:ceei-precision}
Given the allocation $\bar x$ of any $\varepsilon$-approximate CEEI of this instance, we can compute an exact CEEI in polynomial time.
\end{lemma}
\begin{proof}
We use only the set $S=\{(i,j):\bar x_{ij}>0\}$. Minimize $t$ over prices $p_j\ge0$, weights $w_i\ge0$, payments $f_{ij}\ge0$ and $0\le t\le1$ subject to
\begin{equation}\label{eq:ceei-precision}
\begin{aligned}
 p_j&\le c_{ij}w_i && ((i,j)\notin S),&
 p_j&=c_{ij}w_i && ((i,j)\in S),\\
 f_{ij}&=0 && ((i,j)\notin S),&
 \sum_i f_{ij}&=p_j && (j\in[m]),\\
 1-t&\le\sum_j f_{ij}\le1+t && (i\in[n]),&
 \sum_jp_j&=n .
\end{aligned}
\end{equation}

\emph{The optimum is at most $\varepsilon$.} At prices $p$ supporting $\bar x$, take $f_{ij}=p_j\bar x_{ij}$ and $w_i=\max_j p_j/c_{ij}$. Each agent performs only chores minimizing $c_{ij}/p_j$, which gives the equalities on $S$, and her earnings are within $\varepsilon$ of one.

\emph{There is an optimal vertex.} At every feasible point, some price is positive, so every $w_i$ is positive. Every chore $j$ has a pair $(i,j)\in S$, so $p_j=c_{ij}w_i>0$. Every agent $i$ has a pair $(i,j)\in S$, since her earnings in the approximate CEEI are at least $1-\varepsilon>0$, so $w_i=p_j/c_{ij}\le n/c_{ij}$. Hence the feasible region is bounded.

\emph{The optimum is zero.} Multiply each constraint relating $p_j$ and $w_i$ by $b_{ij}$, so that all coefficients and right sides are integers. A vertex is determined by a nonsingular square system of tight constraints. The absolute value of its determinant is at most the product of the $\ell_1$ norms of its rows. The constraints relating prices and weights contribute at most $\prod_{i,j}(a_{ij}+b_{ij})$ to this product, the $m$ constraints that equate payments and prices at most $(n+1)^m$, the $2n$ bounds on earnings at most $(m+1)^{2n}$, and the normalization of prices at most $m$. All other rows have norm one. Thus the determinant is at most $\Delta$ for every set $S$. By Cramer's rule, a positive optimum would be at least $1/\Delta>\varepsilon$, which is a contradiction.

We solve the linear program~\citep{Schrijver86} and obtain a rational solution of polynomial bit length with $t=0$. Set $x_{ij}=f_{ij}/p_j$. Then all chores are fully allocated, every agent earns exactly one, and she performs only chores $j$ with $(i,j)\in S$, which minimize her cost per dollar. Hence $(x,p)$ is an exact CEEI.
\end{proof}

\begin{proof}[Proof of \Cref{thm:ceei} for an approximate CEEI]
Every exact CEEI is an $\varepsilon$-approximate CEEI, so membership in CLS follows from that for an exact CEEI. The hardness proof for an exact CEEI uses only chores with strictly positive costs. By \Cref{lem:ceei-precision}, computing an exact CEEI of such an instance reduces to computing the allocation of an $\varepsilon$-approximate CEEI for the value of $\varepsilon$ given above, whose bit length is polynomial. Hence the latter is CLS-hard, whether or not the prices are to be computed.
\end{proof}

\paragraph{Verification.}
For chores with strictly positive costs and any rational $0<\varepsilon<1$, we can verify in polynomial time whether a given allocation $\bar x$ is that of an $\varepsilon$-approximate CEEI. We test whether \Cref{eq:ceei-precision} with $t=\varepsilon$ and the additional linear constraints $f_{ij}=p_j\bar x_{ij}$ is feasible, where we fix the prices if they are given. At every feasible point, all prices and weights are positive as in the proof of \Cref{lem:ceei-precision}, so feasibility means that supporting prices with the required earnings exist. If some agent has zero cost for a chore, we first set this chore aside as in \Cref{sec:model}, after checking that it is assigned only to agents with zero cost for it and that its price is zero if the prices are given. If no chore remains, we accept.

\subsection{The allocation may have to change}\label{sec:not-ceei}

The proof of \Cref{lem:ceei-precision} uses only pairs of agents and chores used by the approximate CEEI but may change the amounts. This can be necessary, however small the error is. For any accuracy parameter, the algorithm of \Cref{thm:main} can return an allocation that is not supported by any exact equilibrium prices. Here we use the notation of \Cref{sec:chores} again.

\begin{proposition}\label{prop:not-ceei}
For each accuracy parameter in \Cref{sec:prices}, there is an instance with two agents and two chores on which \Cref{alg:main} returns an allocation that is not a CEEI allocation.
\end{proposition}
\begin{proof}
Use the parameters of \Cref{sec:prices} with $N=4$. Let $s=1-\delta/2$ and $g=\theta/2$, and take costs
\[
 \begin{pmatrix} 1&s\\1&s(1+g)\end{pmatrix}.
\]
The first chore uniquely maximizes the product of costs since $s^2(1+g)<1$. Thus \Cref{app:prices} initializes equal weights and $p_1=2/(1+s)$, $p_2=2s/(1+s)$. Every agent is a neighbor of both chores at both scales, so there is no update. Only $a_{22}=1+g$ differs from one.

For all $b\in D$ the unique optimal scaled transport is
\[
 y_{22}=0,\quad y_{21}=b_2,\quad y_{12}=Bp_2,\quad
 y_{11}=Bp_1-b_2=B\frac{\delta}{4-\delta}+\frac{b_1-b_2}{2}.
\]
Indeed $|b_i-1|\le\rho/4$ and $\rho<\delta/100$ give $0<y_{11}<\delta$ and $y_{21},y_{12}>2\delta$. This flow has $y_{22}=0$, and $\log a_{22}$ is the only positive coefficient in the objective of \Cref{eq:transport}. Thus $E=0$ and every cutoff gives precisely the two large transfers. The constraints on $u$ reduce to
\[
 1\le u_1\le u_2\le(1+g)u_1,\qquad u_2\le 1+\tau .
\]
Writing $a=1+\tau$, we have $u^0=(1,1)$, $u^{(1)}=(a,a)$ and $u^{(2)}=(a/(1+g),a)$ since $g<\tau$. Thus $F$ is constant on $D$, and $b_2^*-b_1^*=\lambda ag/(2(1+g))>0$. Earnings at $p$ are $b_i^*/B(b^*)$. Agent 1 performs both chores, so every equilibrium price vector supporting this allocation must have price ratio $p_2/p_1=s$. No rescaling equalizes earnings.
\end{proof}

\section{Maximizing the Nash Product of Costs}\label{sec:product}

We prove \Cref{thm:product}. Write $D_i(x)=c_i(x_i)$ for agent $i$'s own cost. In a negative instance the selection rule of \citet{BMSY17} maximizes
\[
 P(x)=\prod_i D_i(x)\qquad\text{over PO allocations }x\text{ such that }D_i(x)\ge0\text{ for all }i.
\]
An $r$-approximation must return a feasible allocation with $P(x)\ge P^*/r$. We first illustrate the distinction between approximating earnings and approximating this objective.

\paragraph{An exact equilibrium with small product.}
Consider two agents with costs
\[
 \begin{pmatrix}1&M&1\\ M&1&1\end{pmatrix},\qquad M>2 .
\]
At prices $(2/3,2/3,2/3)$, give the first two chores to their respective cheaper agents and split the third equally. This is a CEEI with product $9/4$. In fact, with nonbinding earning limits, the algorithm of \citet{Mur26} returns it in the first iteration. Its initial payouts are uniform, and the unique optimal flow avoids both entries with $c_{ij}=M$. The shared chore forces all three supporting prices to coincide, so the payout update leaves every agent earning one.

Now take prices $2(M,1,1)/(M+2)$. Give agent~1 a fraction $(M+2)/(2M)$ of chore~1 and agent~2 everything else. Both earn one. Chore~1 minimizes agent~1's cost per dollar, and agent~2 is indifferent across all three. This CEEI has product $(M+2)^2/(4M)$, so the ratio between the two products is unbounded.

\subsection{A characterization by supporting weights}\label{sec:productweights}

For $w\ge0$ let $H(w)=\sum_j\min_i w_ic_{ij}$. The minimum weighted sum of costs over allocations is $H(w)$. Normalize this sum to one and consider
\[
 W=\min\left\{\prod_i w_i : w\ge0,\ H(w)\ge1\right\}.
\]

\begin{lemma}\label{lem:product-identity}
In a negative instance, $P^*=1/(n^nW)$. For rational inputs there exist a minimizing $w$ and a maximizing allocation with supporting prices, all of polynomial encoding length.
\end{lemma}
\begin{proof}
The polytope of feasible cost profiles is disjoint from the nonpositive orthant. Strict separation gives a nonnegative weight vector with $H(w)>0$, which we may scale to feasibility. Since $H(w)\le w_i\sum_j c_{ij}$ for each $i$, every coordinate of a feasible vector is bounded away from zero. Thus each product sublevel set is compact, and a minimizer $w$ exists. By scaling, $H(w)=1$.

Every PO allocation $x$ minimizes a positively weighted sum of costs. Indeed, minimize the sum of costs subject to the additional bounds $D_i(y)\le D_i(x)$ and take weights one plus the optimal dual multipliers of these bounds. If $P(x)>0$ and all $D_i(x)$ are nonnegative, we can normalize these supporting weights $z$ so that $H(z)=1$. The arithmetic--geometric mean inequality gives
\[
 P(x)\prod_i z_i\le \left(\frac{\sum_i z_i D_i(x)}n\right)^n=n^{-n}.
\]
This gives the upper bound, which also holds when $P(x)=0$.

For the reverse inequality, every feasible $z$ satisfies $\sum_i z_i/w_i\ge n$, again by the arithmetic--geometric mean inequality and minimality of $\prod_iw_i$. Hence $(w,p)$, with $p_j=\min_i w_i c_{ij}$, is optimal for the linear program
\[
 \min_{z\ge0,\,r\in\R^m}\ \sum_i z_i/w_i
 \quad\text{subject to}\quad r_j\le z_i c_{ij}\ \ (i,j),\qquad \sum_j r_j\ge1 .
\]
Its dual maximizes $t\ge0$ over $y\ge0$ with $\sum_i y_{ij}=t$ and $\sum_j c_{ij}y_{ij}\le1/w_i$. The optimum is $t=n$. Since $w_i>0$, complementary slackness gives $D_i(x)=1/(nw_i)$ for $x=y/n$, and $x_{ij}>0$ implies $w_ic_{ij}=p_j$. Thus $x$ is PO and attains the bound. The signed earnings prices $np$ give each agent net earnings one at minimum cost. The same conclusion holds for every maximizer by equality in the first arithmetic--geometric mean inequality.

Finally, consider the feasible polyhedron of the displayed LP. The optimal face of this LP is bounded, since the $z_i$ are bounded there and the $r_j$ have upper bounds and a lower bound on their sum. Every vertex of this face minimizes the product as well. Indeed, the ratios $z_i/w_i$ sum to $n$ there and their product is at least one, so they all equal one. The defining constraints of the polyhedron have polynomial encoding length independently of $w$. Cramer's rule gives the claimed bit bound for $w,p$, and then for a basic optimal dual solution.
\end{proof}

It follows that the threshold problem belongs to NP. A yes certificate can consist simply of a feasible $w$ of polynomial encoding length with $n^n t\prod_i w_i\le1$, where we may assume that the proposed threshold $t$ is positive. The lemma also gives an algorithm for finding an exact maximizer with a polynomial number of NP queries. Fix the polynomial bit bound on $w$ from \Cref{lem:product-identity}. For every feasible $w$ obeying this bound, $1/(n^n\prod_iw_i)$ has numerator and denominator of at most $b$ bits for a polynomially bounded $b$. Distinct such values differ by at least $2^{-2b}$. Binary search on $[0,2^b]$ with the threshold oracle isolates the optimum in an interval shorter than this gap. Using its lower endpoint as threshold, recover a bounded certificate one bit at a time by asking whether each proposed prefix has a completion. Every such certificate is optimal. The dual LP in the proof then recovers the allocation.

\subsection{Pure chores}\label{sec:product-chores}

We reduce from \textsc{Clique}~\citep{Karp72}. Take a graph with $b$ vertices and $m\ge1$ edges and a target $3\le t\le b$. For fixed $0<\delta<1$ let
\[
 K=\binom{t}{2},\qquad \alpha=\frac{2t-3}{2t+1},\qquad
 n=(16b^2)^{\lceil1/\delta\rceil},\qquad \xi=\alpha^n .
\]
Make one agent per vertex and add agents to reach $n$ in total. Each edge is a chore with cost $\xi$ for its two endpoints and one for everyone else. All costs have polynomial encoding length. We choose $\alpha$ so that, among complete subgraphs, the tradeoff between many internal edges and few vertices is best at exactly $t$ vertices.

By homogeneity and \Cref{lem:product-identity},
\begin{equation}\label{eq:product-ratio}
 n(P^*)^{1/n}=\max_{w>0}\frac{H(w)}{(\prod_i w_i)^{1/n}} .
\end{equation}
Normalize $\min_i w_i=1$. The price of an edge $uv$ is $\min\{1,\xi w_u,\xi w_v\}$. Truncating all weights at $1/\xi$ preserves the numerator and can only decrease the denominator. Now fix an ordering of the coordinates $z_i=\log w_i$ between $0$ and $\log(1/\xi)$, with the first coordinate in that order equal to zero. On this simplex the ratio is convex. Indeed, each edge contributes
\[
 \xi\exp\left(z_u-\frac1n\sum_i z_i\right)
\]
where $u$ is its earlier endpoint. Thus a maximum occurs at a vertex, with every weight either one or $1/\xi$. If $S$ is the set of agents with high weight, $s=|S|$, and $e(S)$ counts its internal edges, the ratio equals
\[
 \bigl(\xi m+(1-\xi)e(S)\bigr)\alpha^s .
\]
In a yes instance, taking $S$ to be a clique of size $t$ gives a value at least $K\alpha^t$.

For a no instance, put $f(s)=\binom{s}{2}\alpha^s$. For $s\ge2$, the ratio $f(s+1)/f(s)=\alpha(s+1)/(s-1)$ decreases with $s$. The two gaps at the peak are
\[
 f(t)-f(t-1)=\frac{(t-1)\alpha^{t-1}}{2t+1},
 \qquad f(t)-f(t+1)=\frac{t\alpha^t}{2t+1}.
\]
Both are at least $\alpha^t/4$. Consequently, if $s\ne t$, then $e(S)\alpha^s\le (K-1/4)\alpha^t$. If $s=t$, the absence of a clique gives $e(S)\le K-1$. Finally $1-\alpha\ge1/b$ and $n\ge16b^2$, so $m\alpha^{n-t}\le b^2e^{-15b}<1/16$. We have proved
\[
 n(P^*)^{1/n}\ \begin{cases}
 \ge K\alpha^t &\text{in a yes instance},\\
 \le (K-3/16)\alpha^t &\text{in a no instance}.
 \end{cases}
\]
Raising the two rational bounds after division by $n$ to the $n$th power gives rational thresholds of polynomial encoding length. The ratio of the product bounds exceeds
\[
 \exp(3n/(16K))>2^{(n+m)^{1-\delta}},
\]
since $K\le b^2/2$, $m\le n$ and $n^\delta\ge16b^2$. This proves NP-hardness of the threshold problem and part~(i) of \Cref{thm:product}. Even the geometric mean admits no fully polynomial-time approximation scheme unless $\mathrm{P}=\mathrm{NP}$, since the gap for the geometric mean is inverse polynomial.

\paragraph{A coarse approximation.}
The initialization in \Cref{app:prices} gives an $m^n$-approximation to $P^*$ for chores. Choose a chore $j$ maximizing $A=\prod_i c_{ij}$, set $w_i=1/c_{ij}$, split $j$ equally and assign every other chore to a minimum weighted cost agent. Every agent ties on $j$, so the allocation is PO and its product is at least $A/n^n$. For any positive $z$, the minimum weighted cost of each chore is at most its geometric mean, so $H(z)\le m(A\prod_i z_i)^{1/n}$. Apply \Cref{eq:product-ratio} to obtain the guarantee.

\subsection{Adding a single good}\label{sec:product-mixed}

Take the same graph, now with $m_b\ge K$ edges, one agent per vertex and one additional agent. Instances with fewer edges are trivial. Write $n=b+1$ and $m=m_b+1$. Keep the edge chores, replacing $\xi$ by a smaller inverse power of two to be chosen below. Add a good worth $K-1$ to the additional agent and $\xi^2$ to every vertex agent.

Choose any $K$ edges. Give weight $1/\xi$ to their endpoints and one to everyone else. Each chosen edge has price one and the good has signed earnings price $-(K-1)$, so $H(w)\ge1$. Hence the instance is negative. If the edges form a clique of size $t$, we obtain $W\le\xi^{-t}$.

Conversely, take any feasible $w$ and order the chore prices $p_1\ge\cdots\ge p_{m_b}$. The additional agent's weight is at least $p_1$, so the good contributes at most $-(K-1)p_1$. It follows that
\[
 1\le H(w)\le\sum_{j=1}^{m_b}p_j-(K-1)p_1\le (m_b-K+1)p_K .
\]
Since all chore costs are at most one, every weight is at least $1/m_b$. Every endpoint of the $K$ highest-priced edges has weight at least $1/(m_b\xi)$. Without a clique of size $t$, at least $t+1$ distinct endpoints are necessary. Thus $W\ge m_b^{-n}\xi^{-(t+1)}$ in a no instance. By \Cref{lem:product-identity}, the ratio of the yes lower bound to the no upper bound on $P^*$ is at least $1/(m_b^n\xi)$. Taking $1/\xi>m_b^n 2^{q(n+m)}$ requires polynomially many bits for each fixed polynomial $q$. This proves part~(ii) of \Cref{thm:product}.

\paragraph{Optimization versus total search.}
The threshold question is NP-complete both for chores and for negative mixed manna with one good. Computing an equilibrium selected by this rule would solve that question by a single comparison. If the selection problem belonged to CLS or PPAD, it would reduce in polynomial time to the canonical complete problem of that class. Every instance of the canonical problem has a polynomial-size solution, and solutions can be verified in polynomial time. A solution to the reduced instance yielding a product below the threshold would thus certify a no answer. Hence membership in either class would imply $\mathrm{NP}=\mathrm{coNP}$. In contrast, computing an arbitrary CEEI is in CLS by \Cref{thm:ceei}.

\section{Unequal Entitlements}\label{sec:weighted}
\subsection{Weighted envy-freeness and Pareto optimality}\label{sec:wef}

We prove \Cref{thm:weighted}. Throughout this section \(B_i>0\) is agent \(i\)'s entitlement. We use the cost convention \(c_{ij}=-v_{ij}\), so weighted envy-freeness (WEF) requires
\[
             \frac{c_i(x_i)}{B_i}\le \frac{c_i(x_k)}{B_k}
                         \qquad(i,k\in[n]).
\]
For chores, membership in CLS follows from the corresponding result for competitive equilibrium in Fisher markets~\citep{CGMM21,CGMM22}. Compute an equilibrium with earning requirements \(B_i\). At equilibrium prices \(p\), each agent earns \(B_i\) and performs only chores minimizing \(c_{ij}/p_j\). Thus
\[
  \frac{c_i(x_i)}{B_i}=\min_j\frac{c_{ij}}{p_j}
                    \le \frac{c_i(x_k)}{B_k}.
\]
The reciprocals of the minima are positive weights certifying PO. For arbitrary signs, we prove membership in \Cref{sec:mixed-cls}.

\paragraph{Hardness for chores.}
We reduce from the CLS-hard problem of computing an exact equilibrium in a Fisher market with strictly positive costs and earning requirements in \(\{1,2^k\}\) for a nonnegative integer \(k\) \citep{KMN26}. An ordinary WEF comparison concerns a whole bundle. To obtain a comparison for a single chore, we introduce an agent who, by PO, must perform only that chore whenever the original agent performs any of it.

Take a market with \(n\) agents, \(m\) chores, costs \(c_{ij}\) and earning requirements \(B_i\). Keep every original agent \(i\) with entitlement \(B_i\). For each pair \((i,j)\), add an agent \(a=(i,j)\) with entitlement \(\delta\) whose costs agree with \(i\)'s except that \(c_{aj}=(1-\delta)c_{ij}\). We choose the inverse power of two \(\delta\le 1/2\) below. Scaling all entitlements by \(1/\delta\) leaves WEF unchanged and gives at most three distinct entitlements, all nonnegative integer powers of two.

Let \(x\) be any WEF and PO allocation of this instance. Every bundle is nonempty, since an agent with positive cost would envy anyone with an empty bundle. Define
\[
 R_i=\frac{c_i(x_i)}{B_i},\qquad
 \beta_i=\frac{1}{R_i},\qquad
 p_j=\min_{i\in[n]}\beta_i c_{ij},
\]
where the indices in \([n]\) refer to the original agents.

\paragraph{Optimality on assigned chores.}
Suppose \(x_{ij}>0\) for an original agent \(i\). If \(a=(i,j)\) performed another chore, we could exchange a small amount of \(j\) from \(i\) for an amount of that other chore from \(a\) that leaves \(i\) indifferent. The discount on \(j\) would make \(a\) strictly better off, contradicting PO. Thus \(a\) performs only \(j\). Comparing each original agent \(k\) with \(a\), and \(a\) with \(i\), gives
\[
       R_k\le c_{kj}\frac{x_{aj}}{\delta},
       \qquad
       (1-\delta)c_{ij}\frac{x_{aj}}{\delta}
           \le \frac{c_a(x_i)}{B_i}\le R_i.
\]
Consequently \((1-\delta)\beta_i c_{ij}\le\delta/x_{aj}\le\beta_k c_{kj}\) for every \(k\), so
\begin{equation}\label{eq:weighted-near}
       (1-\delta)\beta_i c_{ij}\le p_j\le\beta_i c_{ij}
                  \qquad (i\in[n],\ x_{ij}>0).
\end{equation}

\paragraph{Earnings.}
Write \(p(y)=\sum_j p_jy_j\). By \Cref{eq:weighted-near}, each original agent earns between \((1-\delta)B_i\) and \(B_i\). For every additional agent \(a=(i,j)\), even if \(i\) performs none of \(j\), WEF against \(i\) gives
\[
  p(x_a)\le \beta_i c_i(x_a)
        \le \frac{\beta_i c_a(x_a)}{1-\delta}
        \le \frac{\delta}{1-\delta}\le 2\delta .
\]
Hence \(\sum_jp_j\le B+2nm\delta\), where \(B=\sum_{i=1}^n B_i\).

\paragraph{Exact recovery.}
Let \(E\) consist of every pair used by an original agent together with one pair per chore attaining the minimum defining \(p_j\). Discard the additional agents. Minimize \(s\) over nonnegative variables \(s,q_j,\lambda_i,f_{ij}\) subject to
\[
\begin{aligned}
 f_{ij}&=0 && ((i,j)\notin E),\\
 \left|\sum_j f_{ij}-B_i\right|&\le s &&(i\in[n]),\\
 \left|\sum_i f_{ij}-q_j\right|&\le s &&(j\in[m]),\\
 q_j&\le\lambda_i c_{ij} &&(i\in[n],\,j\in[m]),\\
 \lambda_i c_{ij}-q_j&\le s &&((i,j)\in E).
\end{aligned}
\]
Taking \(q=p\), \(\lambda=\beta\) and \(f_{ij}=p_jx_{ij}\) for the original agents makes \(s=2\delta(B+nm)\) feasible. Indeed, the row errors are at most \(\delta B_i\) and the column errors are at most \(2nm\delta\). On \(E\), \Cref{eq:weighted-near} or equality gives \(\beta_i c_{ij}-p_j\le\delta p_j/(1-\delta)\le2\delta(B+nm)\).

Only \(E\) depends on the enlarged instance. Let \(M\ge1\) bound the numerators and denominators of the original input and let \(N=nm+n+m+1\) be the number of variables. Each row contains at most one input coefficient, so clearing denominators gives integer coefficients of magnitude at most \(M\). The feasible polyhedron is pointed, and Cramer's rule at an optimal vertex shows that a positive optimum is at least \(1/(N!M^N)\). Choose the inverse power of two \(\delta\) so that
\[
            0<\delta<\frac{1}{2(B+nm)N!M^N}.
\]
The largest such inverse power of two has polynomial encoding length and works for every \(E\). The optimum is therefore zero.

Every agent earns \(B_i>0\) and thus has some \(f_{ij}>0\), implying \(\lambda_i c_{ij}=q_j>0\). Since every chore occurs in \(E\), all prices \(q_j\) are positive. The fractions \(f_{ij}/q_j\) clear the market, and each positive fraction satisfies \(c_{ij}/q_j=1/\lambda_i=\min_h c_{ih}/q_h\). This recovers an exact equilibrium in polynomial time and completes the hardness proof.

\subsection{The weighted core alone}\label{sec:weighted-core}

We prove \Cref{thm:weighted-core}. As in \Cref{sec:results}, we follow \citet{ABFSTZ26} and do not require solutions of problems in CLS to be verifiable in polynomial time. All reductions are polynomial-time many-one reductions between total search problems. For the upper bounds, it therefore suffices to convert a solution of a problem in CLS to a valid answer in polynomial time. In other words, we show that core search is equivalent under such reductions to a CLS-complete problem. We also identify a polynomially verifiable refinement, in which the output includes supporting weights and prices.

\paragraph{Membership.}
Write $b_i=B_i/\sum_k B_k$ and $b(S)=\sum_{i\in S}b_i$. As \citet{BMSY17} observe, their classification into positive, null and negative instances and their characterization of equilibria extend to unequal entitlements. In a negative instance, the reduction in \Cref{sec:mixed-cls} recovers positive weights $w_i$ and prices $p_j=\min_i w_i c_{ij}$ such that $w_i c_i(x_i)=p\cdot x_i=b_i$. Thus $\sum_jp_j=1$. Redistributing $b(S)$ of each item incurs weighted cost at least $b(S)$, exactly the current weighted cost of $S$. This proves the ordinary weighted core and covers chores after the removal of zero-cost items. In the zero-utility case the same argument applies with all net payments zero.

In a positive instance let $I$ again denote the agents who like some good. The construction in \Cref{sec:mixed-cls} assigns empty bundles to agents outside $I$ and gives each $i\in I$ weighted cost and net earnings $-b_i/b(I)$, with total price $-1$. For $S\subseteq I$, a redistribution incurs weighted cost at least $-b(S)\ge-b(S)/b(I)$. Thus no such $S$ blocks. An agent outside $I$ cannot strictly improve. This proves the weighted weak core, and the ordinary weighted core if $I=[n]$. The same outputs are WEF and PO by \Cref{prop:mixed-cls}. All supporting inequalities and payment equations can be checked directly. With these certificates as part of the output, the search problem belongs to CLS also under the convention requiring polynomial-time verification. Hardness below applies even when the certificate is discarded.

\paragraph{Two conventions for blocking.}
On strictly positive chores with at least one chore the weighted core and weighted weak core coincide. In a weak-core allocation every agent must have positive cost. Otherwise, the set $S$ of agents with positive cost holds all the work and each of its members can strictly improve by taking $b(S)<1$ times her bundle. If an ordinary block leaves some members indifferent, they therefore hold nonempty bundles in the deviation. Transfer a sufficiently small positive fraction of each such bundle to one member who strictly improves. The recipient still improves strictly, and every indifferent member now strictly improves. This contradicts the weak core.

\paragraph{Hardness by splitting entitlements.}
Our reduction is related to classical results on replica economies with at least two replicas. Under assumptions on preferences that include strict convexity, core allocations treat identical agents equally~\citep{DS63}, and core allocations from equal division are envy-free~\citep{Kol91}. Linear utilities over two or more items do not induce strictly convex preferences. Moreover, replicating agents in proportion to entitlements encoded in binary could require exponentially many copies. We instead divide each entitlement among polynomially many copies with geometrically decreasing shares.

Start from the hard family for \Cref{thm:weighted} in \Cref{sec:wef}. Costs are strictly positive, and after a common rescaling $B_i=2^{k_i}$ with $k_i$ a nonnegative integer. We construct a new instance in which protecting just the coalitions holding half the total entitlement against ordinary blocks forces WEF and PO in the original instance.

Let $L=1+\max_i k_i$. Replace each agent $i$ by two identical lists of copies with her costs. Each list has total entitlement $B_i/2$. Within each list the fractions of this amount are
\[
 2^{-1},2^{-2},\ldots,2^{-L},2^{-L}.
\]
Keep the supply fixed. In each list we can select any multiple of $2^{-(L+1)}$ of the original agent's entitlement up to one half, by binary expansion. The number of copies is polynomial in the encoding length of the original entitlements.

From a core allocation for the copies, aggregate all copies of type $i$ into a bundle $X_i$ and write $z_i=c_i(X_i)$. For any selected copies of a type, it suffices to give their type a bundle costing at most the sum of their current costs. Indeed, divide that bundle in proportion to these costs. A strict aggregate saving gives a strict gain to at least one copy. If the sum is zero, strict positivity of costs forces the bundle to be empty.

\begin{lemma}\label{lem:proportional-copies}
Each copy of type $i$ holding fraction $f$ of $B_i$ incurs cost $fz_i$.
\end{lemma}
\begin{proof}
Every subset of type $i$ holding half of $B_i$ incurs exactly $z_i/2$. Otherwise, for each type choose the costlier of a half-entitlement subset and its complement, choosing an imbalanced pair for at least one type. Together these copies have half the total entitlement. Giving each selected type $X_i/2$ yields an ordinary block.

Two subsets of the first list with equal entitlement can be completed to half of $B_i$ using the same subset of the second list. They therefore have equal cost. In particular, each entry except the last has the same cost as the entire tail following it, since their entitlements agree. Starting from total cost $z_i/2$ for the list and successively halving proves proportionality. Interchanging the lists proves the same claim for the second list.
\end{proof}

Choose one full list of each type. If $X$ admitted a Pareto improvement, these copies could take half of that improvement, contradicting the core. Thus $X$ is PO. Suppose now that $c_i(X_j)/B_j<z_i/B_i$ for some $i,j$. Select copies of the types in proportions
\[
 t_i=\frac12+\frac{1}{2B_i},\qquad
 t_j=\frac12-\frac{1}{2B_j},\qquad
 t_k=\frac12\quad(k\ne i,j).
\]
These proportions are representable, and $\sum_k t_kB_k=\frac12\sum_k B_k$. Starting with $X_k/2$ for each type, transfer $X_j/(2B_j)$ from $j$ to $i$. Type $j$ now holds $t_jX_j$, which is empty if no copy of $j$ participates. Type $i$ incurs
\[
 \frac{z_i}{2}+\frac{c_i(X_j)}{2B_j}
   <\frac{z_i}{2}+\frac{z_i}{2B_i}=t_i z_i .
\]
Every other type ties. By \Cref{lem:proportional-copies} this is a block. Hence $X$ is WEF as well as PO. This proves hardness for the weighted core. The equivalence of the two cores on the constructed instances proves hardness for the weighted weak core, completing the proof of \Cref{thm:weighted-core}.

\section{Open Question}\label{sec:open}

For mixed manna, \Cref{thm:mixed} settles the positive and null cases in strongly polynomial time. In negative instances the only dependence on the bit lengths in the operation count of our exact algorithm comes from finding the reference prices.

\begin{openquestion}[label={oq:mixed}]
Can an EF and PO allocation of a negative mixed manna with linear utilities be computed in strongly polynomial time? Can one simultaneously guarantee the core?
\end{openquestion}

\FloatBarrier
\IfFileExists{ef-po-divisible.bib}{\bibliography{ef-po-divisible}}{\bibliography{divisible/ef-po-divisible}}

\clearpage
\section*{\centering Appendix}
\appendix
\section{Finding the Reference Prices}\label{app:prices}

\begin{proof}[Proof of \Cref{lem:prices}]
For each $s\in\{\theta,\eta\}$, build a network with capacity one from the source to each agent, capacity $3n$ from agent $i$ to chore $j$ when $a_{ij}\le1+s$, and capacity $p_j$ from each chore $j$ to the sink. For each ordered pair of distinct agents, force the first onto the source side and the second onto the sink side by contraction. A cheapest cut with agent set $S$ on the source side has capacity $n-|S|+p(J_s(S))$. The minimum over the pairs therefore detects a violating nonempty proper set, if one exists. These minimum cuts take strongly polynomial time~\citep{EK72}.

Before normalization, initialize $w_i=1/c_{ij^*}$, where $j^*$ is the smallest index maximizing $\prod_i c_{ij}$. Whenever some $S$ violates a condition at scale $s$, divide $w_i$ by $1+s$ for $i\in S$ and renormalize, examining the scales and ordered pairs in a fixed order. We use the scale-invariant potential
\[
    \Phi(w)=n\log\left(\sum_j\min_i w_ic_{ij}\right)-\sum_i\log w_i,
\]
which agrees up to normalization with the objective of the dual Eisenberg--Gale program for chores of \citet{CKMN24} with equal incomes.

Let $k=|S|$ and $g=s/(1+s)$. Only prices of chores in $J_s(S)$ can decrease before renormalization, each by a fraction at most $g$. The gain in $\Phi$ is at least
\[
 n\log\left(1-\frac{g(k+s/32)}{n}\right)-k\log(1-g).
\]
Replacing $k+s/32$ by $k$ gives a quantity at least $g^2 k(1-k/n)/2$, by the power series for the logarithm. Indeed, the linear terms cancel and all subsequent terms are nonnegative. This is at least $s^2/16$, since $g\ge s/2$ and $k(1-k/n)\ge1/2$. Restoring the $s/32$ decreases it by at most $s^2/32$, as the derivative in magnitude is at most $g/(1-g)=s$. Thus every update gains at least $\theta^2/32$.

Put $A=(\prod_i c_{ij^*})^{1/n}$. Initially chore $j^*$ has price one before normalization, so $\Phi\ge n\log A$. For all $w$, the minimum weighted cost of each chore is at most its geometric mean, hence at most $A(\prod_i w_i)^{1/n}$. Thus $\Phi\le n\log(mA)$, and at most $32n\log(m)/\theta^2$ updates are needed. We store unnormalized weights as the initial weights times the update factors and compute the normalization afresh. Bit lengths stay polynomial, and the algorithm never evaluates logarithms or roots.
\end{proof}

\section{Solving the Transportation Problem Exactly}\label{app:flow}
We show how to solve \Cref{eq:transport} with the tie-breaking rule of \Cref{sec:transport} in strongly polynomial time despite the logarithmic costs. Start with the feasible transportation obtained by the northwest corner rule, which successively matches the remaining row and column totals in index order. Give each forward arc $i\to j$ capacity $n$ and ordered cost $(\log a_{ij},2^{r(i,j)})$, and give its reverse arc the negated cost. Apply the minimum-mean cycle-canceling algorithm of \citet{GT89}: at each step, cancel a negative residual cycle of least mean cost by sending the largest feasible amount around it, and stop when all residual cycles have nonnegative cost.

The strongly polynomial bound of \citet{GT89} for real arc costs applies. Indeed, a single sufficiently small positive real multiple of the second cost added to the first realizes every lexicographic comparison of simple cycle means, including comparisons with zero. There are only finitely many such comparisons over all possible residual graphs. Thus the sequence of cancellations is valid for one real cost vector. The output minimizes the ordered objective, since any improving difference of feasible flows would decompose into residual cycles including an improving one.

No perturbation or logarithm needs to be evaluated. From each vertex, compute minimum-cost walks with each number of arcs from one through $N$ by dynamic programming. Among closed walks, choose one of smallest mean, breaking ties in favor of fewer arcs. Such a walk is a simple cycle, since otherwise a constituent cycle would have a smaller mean, or the same mean and fewer arcs. Compare sums of logarithms by comparing products of rationals, using reciprocals on reverse arcs. Comparing means by cross multiplication requires products of at most $N^2$ factors. The secondary comparisons use integers of polynomial bit length. Finally, every cancellation changes flow amounts only by addition and subtraction of amounts with the same common denominator. This proves the claimed arithmetic and bit bounds.

\section{Weight Bounds for Approximate Efficiency}\label{app:mixed-bounds}

We prove the two lemmas used in \Cref{sec:mixed-apx}. A useful representation of the weights and prices has one vertex for each agent and item, with coordinates \(w_i\) and \(P_j=|p_j|\), respectively. For bads impose \(P_j\le c_{ij}w_i\) for every \(i\). For goods impose \((-c_{ij})w_i\le P_j\) for every \(i\) who likes \(j\). Each constraint has the form \(x_u\le g_{uv}x_v\) with \(g_{uv}>0\), represented by an arc \(u\to v\). Maximizing the sum of the bad prices minus the sum of the absolute good prices at fixed weights realizes \(H(w)\). At any optimum with \(H(w)>0\), all coordinates are strictly positive. The dual multipliers on the item constraints sum to one per item and give an allocation on tight pairs.

\subsection{Ensuring positive earnings}
\begin{proof}[Proof of \Cref{lem:mixed-prep}]
Put \(\kappa_a=\xi(16T)^{-a}\) for \(0\le a\le n\), so \(\kappa_n=\kappa\). At stage \(a=1,\ldots,n\), let \(\bar w,x\) be the current weights and tight allocation, \(D_i=c_i(x_i)\ge0\), and \(B=H(\bar w)=D\cdot \bar w\). Initially \(\bar w=w\). At the start of stage \(a\), the first \(a-1\) agents earn at least \(\kappa_{a-1}\).

Set \(\Delta=\kappa_{a-1}/(8T)\) and consider
\[
 V(t)=\max_{0\le y\le \bar w,\,y_a\le t}
               \left(H(y)-\tfrac12D\cdot y\right)
                       \qquad(0\le t\le \bar w_a).
\]
We have \(V(0)=0\) and \(V(\bar w_a)=B/2\), since \(H(y)\le D\cdot y\). For \(s=1,\ldots,T\) take the least \(t\) with \(V(t)\ge B/2-s\Delta\) by linear programming. This continuous nondecreasing function attains the target exactly at \(t\), with \(0<t<\bar w_a\). In this program the cap on \(a\) is \(t\) in place of \(\bar w_a\).

Use a dual optimal vertex and the coordinatewise least optimal primal vector of weights and absolute prices. The latter exists because the ratio constraints are preserved by coordinatewise minimum and maximum. For optimizers at \(t\le t'\), the minimum is feasible at \(t\) and the maximum at \(t'\). Their objective values sum to the sum of the two optima by linearity, so both are optimal. At a single cap this gives the least optimizer by taking the minimum of optimizers individually minimizing each coordinate, using \(N\) additional linear programs. For different caps it proves that the least optimizers are nondecreasing.

The cap binds at \(a\) by minimality of \(t\). By duality the new allocation has costs \(D'_i=D_i/2+\mu_i\), where the \(\mu_i\ge0\) are the cap multipliers, and
\[
              V(t)=\mu_at+\sum_{i\ne a}\mu_i \bar w_i .
\]
Since \(D\cdot y\ge2V(t)\), we have
\[
 B-\kappa_{a-1}/4\le H(y)\le B,\qquad
       \sum_iD_i(\bar w_i-y_i)\le\kappa_{a-1}/4 .
\]
Thus the first \(a-1\) agents retain at least three quarters of their old weights and at least three eighths of their earnings. Accept the trial when \(\mu_a t\ge\Delta/2=\kappa_a\) and replace the current pair by its primal weights and dual allocation. Over all stages \(H\) loses at most \(\sum_{a=1}^n\kappa_{a-1}/4<\xi\), so all targets are positive.

\paragraph{Bounding the number of trials.}
Suppose all \(T\) trials fail. In increasing order of \(t\), consecutive caps \(t<t'\) satisfy \(\Delta\le\mu_a(t'-t)<\Delta(t'-t)/(2t)\), by testing the dual optimum at \(t\) against the program at \(t'\). Thus \(t'>3t\).

A pair with absolute payment exceeding \(n\) stays tight at every later trial in this order. Indeed, let \(y,z\) and \(y',z'\) be an earlier and a later pair of weights and allocations, and put \(R_i=y'_i/y_i\ge1\). For \(S=\{i:R_i\le r\}\), every bad previously held in part by \(S\) now goes entirely to \(S\), and every good previously held in part by the complement now goes entirely to the complement. This follows by comparing weighted costs across the strict gap in the ratios. All changes across the cut therefore weakly increase the earnings of \(S\) at the earlier prices \(p\). With \(b,b'\) the earnings at the respective trials,
\[
 0\le\sum_{i\in S}b_i\le\sum_{i\in S,j}p_jz'_{ij}
       \le\sum_{i\in S} y_i c_i(z'_i)=\sum_{i\in S}b'_i/R_i\le n .
\]
If an earlier holder ceased to be tight on a bad, every new holder would have a strictly smaller ratio. On a good the ratios would be strictly larger. A cut separating these agents would gain at least the absolute payment of the lost pair, proving the assertion.

Identify the endpoints of each such pair as it arises, retaining their fixed ratio. At most \(N-1\) trials merge previously distinct components. Discard these trials and consider one of the at most \(N\) intervening blocks. Write each coordinate as a fixed positive multiple of its component representative \(y_C\), choosing \(y_a=t\) as representative in its component. The linear objective becomes \(\sum_C \sigma_C y_C\) with
\[
                          |\sigma_C|y_C\le n(1+nm).
\]
Indeed, its contribution from a component is the sum of the agents' earnings less their penalties in that component, up to payments on crossing pairs. The former sum lies in \([0,n]\), and every crossing payment has magnitude at most \(n\).

In the contracted constraints \(y_C\le g_{CE}y_E\), let \(L_C\) be the least product of factors along a directed path from \(C\) to the component of \(a\), or \(+\infty\) if there is no such path. Include the empty path. Positive feasibility precludes cycles of product less than one. Thus \(L_C\le g_{CE}L_E\) on every arc, and \(y_C\le L_Ct\). For consecutive trials in the block with representatives \(y,y'\) at \(t<t'\), truncating the later representatives to \(\min\{y'_C,L_Ct\}\) preserves all ratio constraints and fixed upper bounds and satisfies the earlier cap. Its objective is at least \(\Delta\) below that at \(y'\). Hence some \(\sigma_C>0\) satisfies \(\sigma_C y'_C\ge\Delta/N\) and \(L_C t<y'_C\). Either \(\sigma_Cy_C<\Delta/N\), which can happen once as a witness for this component by monotonicity, or
\[
               \Delta/N\le \sigma_C L_C t<n(1+nm).
\]
Since the caps grow by factors greater than three, the block has length at most \(1+N(2+\log_2(n(1+nm)N/\Delta))\). Substituting the definitions bounds the logarithm by \(1000N^2(1+\lceil\log_2(1/h)\rceil)\) for \(N\ge3\). Even with the discarded trials, the total is less than \(T\), a contradiction.

\paragraph{Bit lengths.}
Each dual vertex is an affine function of the current \(D\), with coefficients of polynomial bit length given by minors of the fixed input matrix. Its entries and the new costs therefore have a common denominator whose bit length grows additively over the \(n\) stages. The costs are bounded by the sums of the absolute input values. At a successful trial,
\[
    \mu_a t=B/2-s\Delta-\sum_{i\ne a}\mu_i \bar w_i,\qquad \mu_a>0.
\]
Hence the new cap is affine in the old weights with coefficients of polynomial bit length independent of the weights, given the initial costs of this preparation. The least primal optimum is a vertex because it uniquely minimizes the sum of coordinates on the optimal face. Its entries are linear combinations of the caps with coefficients given by minors of a fixed matrix. These two steps increase the length of a common denominator of the stored weights by at most a polynomial in the original data when the initial costs are obtained from a fresh dual vertex as in \Cref{sec:mixed-apx}. Failed trials do not change the stored weights, and all programs have polynomial size. This proves the lemma.
\end{proof}

\subsection{Bounding the range of weights by intervals}
\begin{proof}[Proof of \Cref{lem:mixed-intervals}]
Use the graph at the start of \Cref{app:mixed-bounds}, with \(N\) vertices and \(q\le nm\) arcs. Put \(\sigma_v=0\) on agents, \(\sigma_v=1\) on bads, and \(\sigma_v=-1\) on goods. For a vector \(x\) of weights and absolute prices with a tight allocation, let \(F_e^x\) be the absolute payment on the pair of arc \(e\). Let \(b_v^x\) be the earnings at agents and zero at items. The following conservation identities hold.
\begin{equation}\label{eq:mixed-conservation}
 \sigma_v x_v=b^x_v+\sum_{e\text{ leaving }v}F^x_e
                  -\sum_{e\text{ entering }v}F^x_e ,
 \qquad F^x_e>0\ \Longrightarrow\ x_u=g_e x_v\quad(e=(u,v)).
\end{equation}
Let \(U\) be the initial vector and fix its flow. Write \(r_v=x_v/U_v\), \(\Gamma_e=g_eU_v/U_u\) for \(e=(u,v)\), and \(K=ne^{R_*}\). Thus \(\Gamma_e\ge1\). A positive \(F^x_e\) implies \(r_u=\Gamma_e r_v\). A positive \(F^U_e\) implies \(\Gamma_e=1\) and \(r_u\le r_v\).

\paragraph{Comparing the flows.}
Send \(F^x_e\) forward on every arc \(e=(u,v)\) and \(\Pi_e=r_u F^U_e\) on a separate reverse arc \(v\to u\). Subtracting \(r_v\) times \Cref{eq:mixed-conservation} for \(U\) from that for \(x\) gives a flow with supply \(r_v b^U_v\) and demand
\[
                   b^x_v+\sum_{e=(u,v)}(r_v-r_u)F^U_e
\]
at \(v\). All these quantities are nonnegative. Total supply is at most \(K\), since only agent vertices have supply, their ratios are at most \(e^{R_*}\), and their initial earnings sum to \(n\). Every positive transfer is directed from a weakly larger ratio to a weakly smaller one.

For \(F^U_e>0\) with \(r_v>r_u\), the reverse flow \(\Pi_e\) crosses the cut from \(\{a:r_a>r_u\}\) to its complement, with no flow in the opposite direction. Thus \(\Pi_e\le K\). Also \((r_v-r_u)F^U_e\le K\) by the demand bound. In particular, on every arc with \(F^U_e>0\),
\begin{equation}\label{eq:mixed-reverse-bound}
                  r_v\le\max\{r_u,\,2K/F^U_e\}.
\end{equation}
If \(r_u>2K/F^U_e\), we must have \(r_v=r_u\).

Fix an agent \(i\) and put \(\delta=\kappa/(2(N+2q))\). There is a path of transfers, each of amount at least \(\delta\), from some vertex with supply at least \(\delta\) to \(i\). Indeed let \(S\) be the set of vertices that can reach \(i\) by such transfers, including \(i\). If each vertex of \(S\) had supply less than \(\delta\), the total supply in \(S\) and all transfers entering \(S\) together would be at most \((N+2q)\delta<\kappa\), contradicting demand at \(i\).

\paragraph{Bounds along paths.}
Use a fixed graph consisting of all the original arcs and the reverses of all arcs with \(F^U_e>0\). For an original arc use the function \(z\mapsto\Gamma_e z\), and for a reverse arc use \(z\mapsto\max\{z,2K/F^U_e\}\). Each function bounds the ratio at its tail in terms of the ratio at its head.

For \(t>0\), let \(d_v(t)\) be the minimum bound obtained along a directed path from \(v\) to \(i\), starting with \(t\) at \(i\) and applying the arc functions backwards. Include the empty path and use \(+\infty\) when no path exists. Simple paths suffice since all functions are nondecreasing and at least the identity. Consequently \(d_i(t)=t\), each \(d_v(t)\) is nondecreasing, and for any arc \(v\to u\) with function \(\varphi\),
\[
                         d_v(t)\le\varphi(d_u(t)).
\]
At \(t=r_i\), we have \(r_v\le d_v(t)\) for all \(v\).

Retain all original arcs, but retain a reverse arc \(v\to u\) of \(e=(u,v)\) only if \(d_u(t)>2K/F^U_e\). These sets of retained arcs are nested as \(t\) increases, so at most \(q+1\) distinct graphs occur. In each such graph assign the original arcs gains \(\Gamma_e\) and the retained reverse arcs gain one. Write \(a_v\) for the minimum product of gains on a path from \(v\) to \(i\), again allowing the value \(+\infty\). The retained arc inequalities for \(d\) are linear, so \(d_v(t)\le a_vt\).

\paragraph{Locating the ratio.}
At \(t=r_i\), trace the path of large transfers backwards from \(i\). Until we encounter a reverse arc that was not retained, every encountered vertex satisfies
\[
                         r_v=d_v(t)=a_vt .
\]
This is true at \(i\). For an original arc of the path, equality of the true ratios with the arc gain follows from tightness at \(x\). On a retained reverse arc \(v\to u\), the induction hypothesis gives \(r_u=d_u(t)>2K/F^U_e\), so \(r_v=r_u\) by \Cref{eq:mixed-reverse-bound}. In both cases the path already traced attains the true ratio by its gain product, and \(r_v\le d_v(t)\le a_v t\) proves the assertion.

If the first unretained reverse arc is \(v\to u\), its amount \(\Pi_e\ge\delta\) and the test for retention give
\[
                 \delta/F^U_e\le r_u=a_u t\le 2K/F^U_e .
\]
Otherwise the path reaches a source \(v\) with \(r_v b^U_v\ge\delta\), giving
\[
                         \delta\le a_v t b^U_v\le K .
\]
These are fixed intervals for \(t\) once the retained graph and the arc or source are specified. There are at most \((q+1)(N+q)\le L\) intervals, each of endpoint ratio at most \(2K/\delta=4(N+2q)K/\kappa\). Multiplying by \(U_i\) gives the claim for the weights themselves.
\end{proof}

\section{Membership in CLS for Mixed Manna}\label{sec:mixed-cls}

\begin{proposition}\label{prop:mixed-cls}
Computing a WEF and PO allocation of a divisible mixed manna belongs to \(\mathrm{CLS}\). The reduction also recovers the supporting weights and prices used in \Cref{sec:ceei,sec:weighted-core}. In negative instances, they satisfy \Cref{eq:mixed-cls-goal} with $s=1$.
\end{proposition}

\begin{proof}
As in \Cref{sec:model}, costs are negative utilities, so \(c_{ij}\) is the negative of agent \(i\)'s utility for item \(j\) and can have either sign. Write \(B_i>0\) for her entitlement. Our goal is to find prices and positive welfare weights supporting an allocation whose net payments are proportional to the entitlements. We first determine the sign of the payments. We then approximate a stationary point of a weighted logarithmic objective and use its tight constraints to recover exact payments by linear programming.

\paragraph{Choosing the sign.}
Minimize the sum of own costs over allocations with all own costs nonpositive. If this linear program is infeasible, put \(s=1\) and keep all agents. If the optimum is zero, return an optimal allocation. Indeed, all own costs are then zero, and LP duality gives positive supporting weights \(w_i\), equal to one plus the multipliers of the individual bounds. Minimization of weighted total cost gives \(w_i c_i(x_k)\ge w_k c_k(x_k)=0\) for every \(i,k\), and proves Pareto optimality. Return these weights and $p_j=\min_i w_i c_{ij}$ along with the allocation.

If the optimum is negative, put \(s=-1\) and keep only agents who like some good. Give all other agents empty bundles for now. There is an allocation with strictly negative costs for all retained agents. To see this, start with an optimum and give each good held by a nonliker to a liker. No agent's cost increases, and some agent has strictly negative cost. Transfer a small positive amount of a bad from each zero-cost holder of a bad to this agent, preserving her strict inequality. Every remaining agent with zero cost has an empty bundle and, if retained, can receive a sufficiently small share of a good she likes from a holder with strictly negative cost.

Use \(n,m\) for the remaining dimensions and normalize the retained entitlements to sum to one. We will obtain \(w_i>0\) and signed prices \(p_j\) with
\begin{equation}\label{eq:mixed-cls-goal}
 p_j\le w_i c_{ij},\qquad
 x_{ij}>0\ \Longrightarrow\ p_j=w_i c_{ij},\qquad
 \sum_j p_j x_{ij}=sB_i .
\end{equation}
These conditions imply weighted envy-freeness since \(w_i c_i(x_k)\ge s B_k\), with equality for \(k=i\). They also imply Pareto optimality by positive weighted minimization. When \(s=-1\), the retained agents strictly prefer their bundles to an empty one, and the omitted agents like no item. To extend the supporting weights to the omitted agents, give each a sufficiently large weight, since her cost is strictly positive on every bad and nonnegative on every good.

\paragraph{A bounded polytope.}
Consider the rational polyhedron
\[
 P_s=\left\{(w,p): w\ge0,\quad p_j\le w_i c_{ij}\ \text{for all }i,j,
                            \quad\sum_jp_j=s\right\}.
\]
Let \(M=\max\{1,\max_{ij}|c_{ij}|\}\), \(u=1/(mM)\), and \(b=\min_i B_i\). If \(s=1\), strict separation of the convex compact set of cost profiles from the nonpositive orthant gives \(w\ge0\) with \(\sum_j\min_i w_i c_{ij}>0\), proving nonemptiness after scaling. Here each feasible \(w_i\ge u\). If \(s=-1\), the point \(z^0\) with every weight \(u\) and every price \(-1/m\) is feasible. In this case \(P_s\) is bounded. Indeed, an allocation with all own costs at most \(-a<0\) gives \(-1\le -a\sum_i w_i\), and the prices are bounded by their upper bounds and their fixed sum.

In both cases \(P_s\) contains no line. Choose powers of two \(\ell,R\) with \(0<\ell\le bu/4\) and \(R>1\) strictly larger than all weight coordinates of all vertices of \(P_s\). We can compute such bounds of polynomial bit length by applying Cramer's rule to the possible vertex systems after clearing denominators. Let
\[
      P=P_s\cap\{(w,p):\ell\le w_i\le R\text{ for all }i\},
      \qquad Z=1+2mMR .
\]
For \(s=1\) the polytope \(P\) contains every vertex of \(P_s\), and for \(s=-1\) it contains \(z^0\). It is bounded, since \(p_j\le MR\) and the fixed sum imply \(\|p\|_1\le Z\).

\paragraph{The finite-precision problem.}
We use the Karush--Kuhn--Tucker (KKT) problem of \citet{FGHS23}. For a bounded nonempty rational polytope and well-behaved arithmetic circuits for a continuously differentiable objective and its gradient, with valid Lipschitz bounds for both, finding an \(\epsilon\)-KKT point belongs to \(\mathrm{CLS}\). The tolerance is encoded in binary. The returned point is feasible and the nonnegative multipliers satisfy exact complementary slackness, with Euclidean stationarity error at most \(\epsilon\). In particular the point minimizes a linear objective whose coefficient vector is within \(\epsilon\) of the gradient there. An equality is represented by its two inequalities.

We approximate \(s\sum_i B_i\log w_i\) by a differentiable function computed by a rational arithmetic circuit. It suffices to approximate the gradient, whose entries in the weight coordinates are \(sB_i/w_i\). On each dyadic interval \([a,2a]\) partitioning \([\ell,R]\), approximate \(1/t\) by
\[
 g_a(t)=\frac{1}{2a}\sum_{k=0}^{h-1}
            \left(1-\frac{t}{2a}\right)^k
                     +\frac{2^{-h}}{a}\left(2-\frac{t}{a}\right).
\]
The polynomial agrees with \(1/t\) at the endpoints. Its error is at most \(2^{-h}/a\), since the omitted geometric tail and the correction each lie in \([0,2^{-h}/a]\). Choose \(h\ge1\) with \(2^{-h}\le\ell\epsilon\). The pieces give a continuous \(g\). Extend \(g\) constantly outside the interval and let \(G\) be its antiderivative vanishing at \(\ell\). Use the objective \(s\sum_i B_i G(w_i)\) and its exact gradient.

Both circuits have polynomial size in the input length and \(\log(1/\epsilon)\). For \(G\), sum the polynomial integrals from \(a\) to \(\min\{2a,\max\{a,t\}\}\) and add the two linear extensions. For \(g\), sum the corresponding increments of the polynomials from their left endpoints and add \(1/\ell\). Balanced products for the powers use logarithmically many multiplications of nonconstant inputs on a path, as required by the well-behaved circuit convention (padding by dummy additions if needed). Direct differentiation gives \(|g_a'|\le 2/a^2\), and \(|g_a|\le 2/a\). Thus \(4n/\ell^2\) is a valid Lipschitz bound for both circuits on \(P\).

\paragraph{Removing the artificial bounds.}
Write \(D=nR+Z+1\). Take \(\epsilon<\min\{1/(16D),b/(8R(1+mM))\}\), to be reduced below. At a returned point \((w,p)\), the linear objective just described has coefficients \((\alpha,\gamma)\) satisfying
\[
       |\alpha_i-s B_i/w_i|\le2\epsilon,\qquad
       |\gamma_j|\le\epsilon .
\]
When \(s=-1\) the upper bounds are redundant. If a lower bound binds, moving to \(z^0\) changes this linear objective by at most
\[
    1-\sum_i B_i u/w_i+4D\epsilon\le 1-4+4D\epsilon<0,
\]
contradicting optimality.

When \(s=1\) the lower bounds are redundant. Every nonzero recession direction \((v,q)\) of \(P_s\) satisfies \(v\ge0\), \(\sum_j q_j=0\), and \(\|q\|_1\le2mM\sum_i v_i\). Thus \(\sum_i v_i>0\), and the linear objective has strictly positive cost on the direction, at least
\[
     (b/R-2\epsilon-2mM\epsilon)\sum_i v_i>0 .
\]
Its minimum over \(P_s\) is attained, and the optimal face is the convex hull of optimal vertices. All these vertices lie in \(P\) with weights strictly below \(R\). Hence the optimizer returned on \(P\) also has all weights strictly below \(R\).

\paragraph{From stationarity to payments.}
Apart from the price-sum equality, only price inequalities can now be active. Let \(\lambda_{ij}\ge0\) be their multipliers, zero unless \(p_j=w_i c_{ij}\). For some common scalar \(\nu\), stationarity gives
\[
    \sum_j c_{ij}\lambda_{ij}=\alpha_i,\qquad
    \sum_i \lambda_{ij}=\nu-\gamma_j .
\]
Put \(f_{ij}=p_j\lambda_{ij}\). By tightness, \(\sum_j f_{ij}=w_i\sum_j c_{ij}\lambda_{ij}=w_i\alpha_i\), which differs from \(sB_i\) by at most \(2R\epsilon\). Summing by columns yields \(\nu s-\sum_j p_j\gamma_j\), so
\[
       |\nu-1|\le(2nR+Z)\epsilon,\qquad
       \left|\sum_i f_{ij}-p_j\right|\le 3D^2\epsilon .
\]
In particular \(\sum_i\lambda_{ij}>0\) for every item. Thus each column has a tight pair and the price is positive on a bad and negative on a good.

\paragraph{Exact recovery.}
Read the set \(E=\{(i,j):p_j=w_i c_{ij}\}\) from the returned rational point. The multipliers above need not be computed. Solve a linear program on new variables \((w',p')\in P\), signed payments \(f'_{ij}\) and slack \(\delta\ge0\). Require equality on all pairs in \(E\), zero payments outside \(E\), nonnegative payments on bads and nonpositive payments on goods. Minimize \(\delta\) subject also to
\[
    \left|\sum_j f'_{ij}-sB_i\right|\le\delta,\qquad
    \left|\sum_i f'_{ij}-p'_j\right|\le\delta .
\]
The preceding witness shows that the optimum is at most \(3D^2\epsilon\). Before forming the circuits, choose a uniform determinant bound \(\Delta\) for this LP for all possible \(E\). For example take \(k!\,C^k\), where \(k\) is the number of variables and \(C\ge1\) bounds all absolute entries after clearing denominators row by row, including all possible tightness constraints. These numbers have polynomial bit length. The LP contains no line, so a positive optimum is at least \(1/\Delta\) by Cramer's rule. Choosing in addition \(3D^2\epsilon<1/\Delta\) forces optimum zero. Every column still has a tight pair, so \(p'_j\ne0\) with the prescribed sign. The allocation \(x_{ij}=f'_{ij}/p'_j\) satisfies \Cref{eq:mixed-cls-goal}.

Taking \(\epsilon\) to be the largest inverse power of two satisfying all the displayed strict upper bounds requires polynomially many bits. All reductions and the recovery use polynomial time and polynomial bit lengths. Taking a vertex in the last LP gives a polynomial-size rational answer. Weighted envy-freeness is directly verifiable and Pareto optimality is verifiable by linear programming. The recovered weights and prices satisfy \Cref{eq:mixed-cls-goal} and can be returned with the allocation. This proves membership for the usual search problem with polynomial-size outputs.
\end{proof}

\section{Verifying Core Membership}\label{app:verify}
\begin{proof}[Proof of \Cref{thm:verify}]
A certificate of nonmembership specifies a coalition $S$. For the core, minimize the sum of the members' costs by linear programming, assigning $|S|/n$ of each chore to the members of $S$ and bounding their individual costs by the incumbent ones. The coalition blocks if the program is feasible and the minimum is strictly below the incumbent sum. For the weak core, maximize the common improvement subject to the same supply constraints. A positive optimum witnesses a block. Both problems therefore belong to coNP.

\paragraph{A matching instance.}
\citet{MMT26} also reduce from three-dimensional matching to show that verifying membership in the weak core of linear production games is coNP-hard. As in their reduction, we introduce an agent for each triple, duplicate triples to adjust their number, and force the triples in a blocking coalition to form a perfect matching by controlling its size and the elements it covers. Our construction with chores is different, and it provides the additional guarantees on the given allocation.

Start from three-dimensional matching~\citep{Karp72} on three classes of size $q\ge1$. Assume each element occurs. An uncovered element gives a no-instance, which can be mapped to a fixed covered no-instance. For example, on three two-element classes take the four binary triples of even parity. No two are complements. Write $t$ for the number of listed triples.

We can arrange $t=2q+1$. If $t$ is too small, duplicate a triple as often as needed. Distinct copies cannot both be used in a matching. If $t$ is too large, add $t-2q-1$ disjoint forced triples, each on three fresh elements in the respective classes. Each addition increases the number of triples and the class size by one, decreasing the excess by one. These changes preserve the answer.

Create one agent for each listed triple and three more agents $A,H,R$. Thus $n=t+3=2(q+2)$. The coalition size that will encode a perfect matching is $n/2$.

\paragraph{The chores.}
Let $G\ge4n$ be an integer, and let $m=nG-1$. Every chore costs one to each agent in its designated set and two to every other agent. Write $T$ for the set of triple agents. Each row of the table denotes distinct unit chores.

\begin{center}
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}lll@{}}
\toprule
Chores & Count & Agents with cost one\\
\midrule
Exclusive to $A$ & $1$ & $A$\\
Shared with $R$ & $2G-4$ & $A,R$\\
Exclusive to $H$ & $1$ & $H$\\
Shared with $H$ and $R$ & $2$ & $H,R$\\
Elements & $3q$ & Triples containing that element\\
Common to the triples & $t$ & $T$\\
One label per triple $i$ & $t$ & $i,H$ for label $i$\\
Filler & $m-2G-3q-2t$ & $T\cup\{A,H\}$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{The proposed allocation.}
Give $A$ its exclusive chore and $G-1$ of the $A,R$ chores. Give $R$ the other $G-3$ and both $H,R$ chores. Give $H$ its exclusive chore. Give each triple agent her label and one common triple chore. Assign each element arbitrarily to an incident triple agent. No triple has more than three elements. Use the filler to bring $H$ and every triple agent to exactly $G$ chores. The counts sum to $m$ since only $R$ receives $G-1$.

Call an agent--chore pair cheap if its cost is one and expensive otherwise. Every assigned pair is cheap. Total cost equals the lower bound $m$, proving efficiency. Unit prices give each agent the minimum possible cost per unit earned. Scaling all prices by the reciprocal of the mean gives the normalization of \Cref{sec:model}. Before scaling, mean earnings are $G-1/n$ and the greatest relative error is $(1-1/n)/(G-1/n)<1/G$.

\paragraph{Strict envy-freeness.}
Agent $R$ has fewer chores than anyone else. Everyone else sees at least two expensive chores in $R$'s bundle. In particular $A$ sees both $H,R$ chores as expensive, while $H$ sees the $G-3$ chores shared with $A$ as expensive. Among bundles of size $G$, the exclusive chores distinguish $A$ and $H$ from all other agents. Every triple bundle has a common triple chore expensive to $A$ and $H$, and a label expensive to every other triple agent. Thus each agent strictly prefers her own bundle to every other.

\paragraph{Necessity.}
Let $S$ be a blocking coalition of size $s$. Its aggregate cost is at least $ms/n=sG-s/n$, the amount of work it must perform. If $R\in S$, the sum of its members' current costs is $sG-1\le sG-s/n$. A strict improvement is impossible. Hence $R\notin S$ and its aggregate cost must be strictly less than $sG$.

Since costs are one or two, the total quantity assigned on expensive edges must therefore be strictly less than $s/n$. In particular every chore must have a cheap agent in the coalition. This forces $A$ and $H$ to participate, and the chosen triples to cover all $3q$ elements. Thus $s\ge q+2=n/2$.

Only $A$ is cheap within $S$ on the first $2G-3$ chores. If $s\ge n/2+1$, then $A$ must perform more than
\[
       (2G-4)\frac{s}{n}\ \ge\ G-2+\frac{2G-4}{n}\ >\ G
\]
units of these chores, since less than $s/n$ can go to other members. This is impossible. Exactly $q$ triple agents participate. Their triples cover all $3q$ elements, so they form a perfect matching.

\paragraph{Sufficiency.}
Given a perfect matching, take $A,H$ and its $q$ triple agents. The group performs half of every chore. Give $A$ the first $2G-3$ half-chores, for cost $G-3/2$. Give $H$ its exclusive half-chore, both $H,R$ half-chores and all $t$ half-labels, for cost $(t+3)/2$. Give the three element halves of each matching triple to its agent and share the $t$ common half-chores equally among the $q$ triple agents. Each incurs $3/2+t/(2q)$.

Every individual cost so far is below $G-1/n$. All members accept filler at cost one, and the final aggregate must be $m/2=(n/2)(G-1/n)$. Divide the available half-supply of every filler chore to bring each participant to precisely $G-1/n$. Every member strictly gains $1/n$.

Thus even an ordinary block implies a perfect matching, and a perfect matching gives a block in which all members strictly improve. Take $G=\max\{4n,n^k\}$ for fixed $k\ge1$. The construction has polynomial size, all costs are one or two, and the relative earnings error is less than $1/G\le n^{-k}$. This proves both strong coNP-hardness claims.
\end{proof}

\end{document}